\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx,booktabs,tabularx,array,enumitem,placeins}
\usepackage[margin=1.0in]{geometry}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Frantzikinakis's (2020) Beatty Conjecture and Its Chowla Cousin Solved for Any Number of Sequences},
  pdfauthor={Dave Goel}
}

\numberwithin{equation}{section}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\newtheorem{openquestion}[theorem]{Open Question}
\theoremstyle{remark}

\title[Frantzikinakis's Beatty Conjecture and Its Chowla Cousin]{Frantzikinakis's (2020) Beatty Conjecture\\and Its Chowla Cousin Solved\\for Any Number of Sequences}
\author{Dave Goel}

\usepackage{xurl}
\dimen\footins=9.2in
\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.6\baselineskip}
\footnotesize \href{https://doi.org/10.5281/zenodo.25316964}{December 17, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/IARSP.RWQGY}{mathpreprints.org/IARSP.RWQGY}
\end{center}
\vspace{-0.1\baselineskip}

\begin{abstract}
We prove Frantzikinakis's (2020) Beatty conjecture and Conjecture~5.2 of Crn\v{c}evi\'c, Hern\'andez, Rizk, Sereesuchart, and Tao in ordinary averages for every fixed number $k \ge 1$ of Beatty sequences $\lfloor \alpha_j n + \beta_j \rfloor$ ($\alpha_j > 0$, $\beta_j \in \mathbb{R}$), under each conjecture's independence hypothesis. We assume no quantitative Diophantine approximation conditions. In the irrational-ratio Beatty setting, earlier full-cancellation results beyond $k=1$ reached only $k=2$ in logarithmic averages, together with a partial logarithmic bound in the homogeneous case for $k \ge 3$. When $1, \alpha_1, \dots, \alpha_k$ are linearly independent over $\mathbb{Q}$, we show that correlations of fixed real multiplicative functions into $[-1,1]$ factor into the product of their means. For arbitrary fixed slopes the limit still exists, and we evaluate it by an explicit torus resonance law. When the ratios $\alpha_i/\alpha_j$ are pairwise irrational, Liouville products cancel against bounded integer perturbations and bounded weights whose joint record is empirical-measure deterministic, and we deduce moving-orbit Beatty--Sarnak disjointness. We also prove a uniform moving-slope joint Liouville and M\"obius sign law on compact positive-slope and bounded-offset ranges, together with a sharp inverse theorem for varying multiplicative functions at fixed slopes with $1, \alpha_1, \dots, \alpha_k$ linearly independent over $\mathbb{Q}$. Finally, we obtain extensions to convex Bohr windows, continuous nilsequences, and nested floors within each theorem's scope, and counterexamples for unrestricted return windows. Our proofs build on recent preprints establishing the extended Riemann hypothesis and Vojdanovski's and Pouly's integer-affine theorems.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{6.8}{7.8}\selectfont}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_beatty-chowla-elliott/tree/main/timestamps}{timestamp proofs} on GitHub):
\leftmargini=2\labelsep\begin{itemize}\raggedright
\item \textbf{2026-12-17, 06:16 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25316964}{doi:10.5281/zenodo.25316964} (latest \href{https://doi.org/10.5281/zenodo.25316963}{25316963}) $\cdot$ \href{https://hexagonmath.org/2612.03286}{Hexagon 2612.03286}
\item \textbf{2026-12-23, 10:15 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25560749}{doi:10.5281/zenodo.25560749} $\cdot$ \href{https://github.com/david44hello/paper_beatty-chowla-elliott/tree/v2}{GitHub v2}
\item \textbf{2026-12-24, 17:18 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25607740}{doi:10.5281/zenodo.25607740} $\cdot$ \href{https://github.com/david44hello/paper_beatty-chowla-elliott/tree/v3}{GitHub v3}
\item \textbf{2026-12-26, 23:40 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25670540}{doi:10.5281/zenodo.25670540} $\cdot$ \href{https://github.com/david44hello/paper_beatty-chowla-elliott/tree/v4}{GitHub v4}
\end{itemize}}
\footnotetext[2]{\raggedright\urlstyle{same}Lean~4 source: \url{https://github.com/david44hello/paper_beatty-chowla-elliott/tree/main/lean}}
}
\setcounter{footnote}{2}

\section{Introduction}

Let $\lambda : \mathbb{N} \to \{-1, +1\}$ be the Liouville function, $\mu : \mathbb{N} \to \{-1, 0, +1\}$ the M\"obius function, and $\mathbb{D} = \{z \in \mathbb{C} : |z| \le 1\}$ the closed unit disk. Given positive real slopes $\alpha_1, \dots, \alpha_k > 0$ and real offsets $\beta_1, \dots, \beta_k \in \mathbb{R}$, we study correlations of multiplicative functions along the inhomogeneous Beatty sequences
\begin{equation}
  b_j(n) = \lfloor \alpha_j n + \beta_j \rfloor \qquad (1 \le j \le k),
\end{equation}
omitting the finitely many integers $n$ where an argument is nonpositive. For a single sequence ($k = 1$), classical exponential-sum bounds of Davenport \cite{Dav37} give $X^{-1} \sum_{n \le X} \lambda(\lfloor \alpha n + \beta \rfloor) = o(1)$ for every $\alpha > 0$ and $\beta \in \mathbb{R}$ (see \cite[\S 1, Footnote~1]{TW25}). Once $k \ge 2$, however, taking integer parts breaks exact dilation linearity, so the arithmetic-lattice arguments that work for integer shifts $a_j n + b_j$ no longer apply directly.

Frantzikinakis \cite[Problem~2 Remark]{Fr20} (recorded as \cite[Conjecture~1.1]{TW25}) conjectured that if $1, \alpha_1, \dots, \alpha_k$ are linearly independent over $\mathbb{Q}$, then correlations of bounded real multiplicative functions along $b_1(n), \dots, b_k(n)$ factor into the product of their means. Crn\v{c}evi\'c, Hern\'andez, Rizk, Sereesuchart, and Tao \cite[Conjecture~5.2]{CHRST24} posed the companion Chowla conjecture for $\lambda(n)\lambda(\lfloor \alpha_2 n \rfloor)\cdots \lambda(\lfloor \alpha_k n \rfloor)$ in logarithmic averages. Earlier work in the irrational-ratio Beatty setting settled $k = 2$ in logarithmic averages \cite{CHRST24,TW25} and proved a nontrivial logarithmic bound ($\le 1 - \eta_k$) in the homogeneous case for $k \ge 3$ \cite[Theorem~1.6]{TW25}. Ordinary (unweighted) averages remained open for every $k \ge 2$.

In this paper we prove both conjectures in ordinary averages for every fixed $k \ge 1$, assuming no quantitative Diophantine approximation conditions. Beyond the independent case, we classify arbitrary rationally dependent slopes on an orbit-closure torus, prove a uniform joint sign law as slopes vary over $[c, C]$, and show that the sharp varying Beatty--Elliott inverse height stays at $O(X)$ for all $k \ge 2$ (strictly below the integer-form scale $X^{k-1}$ when $k \ge 3$). We also locate the exact boundary where return-time windows preserve cancellation. Throughout, we build on the recent preprints proving the extended Riemann hypothesis for Dedekind zeta functions \cite{Ope26}, Vojdanovski's integer-affine ordinary Chowla theorem \cite{Voj26}, and Pouly's simultaneous affine inverse theorem \cite{Pou26a}.

\begin{figure}[t!]
  \centering
  \includegraphics[width=\textwidth]{figs/fig1_beatty_landscape.pdf}
  \caption{Proved upper bounds on $k$-point Beatty correlations of the Liouville function at pairwise irrational slope ratios $\alpha_i/\alpha_j \notin \mathbb{Q}$. \textbf{(a)}~Earlier work settled $k = 1$ in ordinary averages \cite{Dav37} and $k = 2$ in logarithmic averages~\cite{CHRST24,TW25}, plus a nontrivial logarithmic bound $\le 1 - \eta_k$ in the homogeneous case for $k \ge 3$~\cite[Theorem~1.6]{TW25}, leaving ordinary averages open for every $k \ge 2$ and full cancellation open for all $k \ge 3$. \textbf{(b)}~Theorems~1.1 and~1.2 establish full ordinary-average cancellation for every fixed $k \ge 1$, all positive slopes with pairwise irrational ratios, all real offsets, and bounded deterministic perturbations, with no quantitative Diophantine approximation conditions.}
  \label{fig:landscape}
\end{figure}

\subsection{Setup and Main Results}

Throughout, for $X \ge 1$ and an interval $I \subset [X, 2X]$ (or $[1, X]$), we write ordinary averages as $X^{-1} \sum_{n \in I}$ (with prefixes $[1, X]$ recovered from $[X, 2X]$ by dyadic summation, and logarithmic averages on $(U, V]$ with $V/U \to \infty$ following by partial summation for fixed functions). A sequence $z : \mathbb{N} \to \mathcal{A}$ in a compact metric space $\mathcal{A}$ is called \emph{empirical-measure deterministic} if every weak limit of the ordinary prefix empirical shift measures $N^{-1}\sum_{n=1}^N \delta_{T^n z}$ on $\mathcal{A}^{\mathbb{N}}$ has Kolmogorov--Sinai measure-theoretic entropy zero. For any $a, b \in \mathbb{N}$, we define the reduced rational height
\begin{equation}
  h(a/b) := \frac{\max(a, b)}{\gcd(a, b)}.
\end{equation}

For multiplicative functions $f, g : \mathbb{N} \to \mathbb{D}$ and $X \ge 2$, the pretentious distance is defined by
\begin{equation}
  D(f, g; X)^2 := \sum_{p \le X} \frac{1 - \Re(f(p)\overline{g(p)})}{p},
\end{equation}
and a fixed multiplicative function $f : \mathbb{N} \to \mathbb{D}$ is \emph{strongly aperiodic} if for every Dirichlet character $\chi$ and every fixed $A \ge 1$, $\inf_{|t| \le A X} D(f, \chi n^{it}; X) \to \infty$ as $X \to \infty$ (equivalently for real $f : \mathbb{N} \to [-1, 1]$, $D(f, \chi; \infty) = \infty$ for every real primitive Dirichlet character $\chi$).

\begin{theorem}[{Ordinary-Average Frantzikinakis Beatty Conjecture and General Real-Slope Resonance Law}]
Let $k \ge 1$ be an integer, let $\alpha_1, \dots, \alpha_k > 0$ and $\beta_1, \dots, \beta_k \in \mathbb{R}$ be arbitrary, and let $f_1, \dots, f_k : \mathbb{N} \to [-1, 1]$ be arbitrary fixed multiplicative functions. Write $b_j(n) = \lfloor \alpha_j n + \beta_j \rfloor$.

\begin{enumerate}
\item (Rationally independent slopes --- Resolution of Frantzikinakis's Beatty Conjecture in ordinary averages.) If $1, \alpha_1, \dots, \alpha_k$ are linearly independent over $\mathbb{Q}$, then the individual ordinary means $M(f_j) := \lim_{X \to \infty} X^{-1}\sum_{n \le X} f_j(n)$ exist and
\begin{equation}
  \lim_{X \to \infty} \frac{1}{X} \sum_{n \le X} \prod_{j=1}^k f_j(b_j(n)) = \prod_{j=1}^k M(f_j).
\end{equation}

More generally, for every continuous function $\Phi : [-1, 1]^k \to \mathbb{C}$, the ordinary average $X^{-1}\sum_{n \le X} \Phi(f_1(b_1(n)), \dots, f_k(b_k(n)))$ converges to the expectation of $\Phi(Z_1, \dots, Z_k)$ for independent random variables $Z_j$ distributed according to the limiting ordinary value laws of $f_j(n)$.
\item (Arbitrary real slopes --- Complete resonance classification.) Without any linear independence assumption on $1, \alpha_1, \dots, \alpha_k$, the ordinary limit
\begin{equation}
  \lim_{X \to \infty} \frac{1}{X} \sum_{n \le X} \prod_{j=1}^k f_j(b_j(n))
\end{equation}
always exists and equals the explicit orbit-closure torus average described in Theorem 5.2, obtained by decomposing into finitely many proportionality cells on the orbit closure of $(n \mapsto (\{\rho_c n\}))_c$, merging proportionally identical sites $b_j = A_j B$ within each cell, annihilating every cell containing a strongly aperiodic merged product, and integrating the resulting periodic small-prime approximations against Haar measure on the orbit closure. In particular, all corresponding logarithmic averages on $(U, V]$ ($V/U \to \infty$) exist and share the exact same limits, resolving \cite[Problem 2 Remark]{Fr20} and \cite[Conjecture 1.1]{TW25}.

\end{enumerate}
\end{theorem}

Theorem~1.1 treats fixed unperturbed Beatty sequences. When at least one site carries a strongly aperiodic function such as $\lambda$, we can allow bounded deterministic perturbations, zero-entropy weights, and moving dynamical orbits.

\begin{theorem}[{Ordinary Beatty--Chowla, CHRST Conjecture 5.2, and Moving-Orbit Beatty--Sarnak Disjointness}]
Let $k \ge 1$. For positive real slopes $\alpha_j > 0$, real offsets $\beta_j \in \mathbb{R}$, and bounded integer sequences $e_j : \mathbb{N} \to \mathbb{Z}$, set $\tilde{b}_j(n) = \lfloor \alpha_j n + \beta_j \rfloor + e_j(n)$.

\begin{enumerate}
\item (Isolated strongly aperiodic site.) Indexing the $k$ sites by $0, 1, \dots, k-1$, suppose $f_0 : \mathbb{N} \to \mathbb{D}$ is a fixed strongly aperiodic multiplicative function, $f_1, \dots, f_{k-1} : \mathbb{N} \to \mathbb{D}$ are arbitrary (possibly varying with $X$) bounded multiplicative functions, $w : \mathbb{N} \to \mathbb{D}$ is a bounded complex weight, and the joint sequence $(w(n), e_0(n), \dots, e_{k-1}(n))$ is empirical-measure deterministic. Assume that on the support of $w$ (off a set of natural density zero), $\tilde{b}_j(n)/\alpha_j \neq \tilde{b}_0(n)/\alpha_0$ for every $1 \le j \le k-1$. Then
\begin{equation}
  \lim_{X \to \infty} \frac{1}{X} \sum_{n \le X} w(n) f_0(\tilde{b}_0(n)) \prod_{j=1}^{k-1} f_j(\tilde{b}_j(n)) = 0.
\end{equation}

\item (Ordinary Beatty--Chowla and CHRST Conjecture 5.2.) Indexing the $k$ sites by $1, \dots, k$, if $\alpha_i/\alpha_j \notin \mathbb{Q}$ for all $1 \le i < j \le k$ and $(w, e_1, \dots, e_k)$ is empirical-measure deterministic, then for every nonempty subset $J \subseteq \{1, \dots, k\}$,
\begin{equation}
  \lim_{X \to \infty} \frac{1}{X} \sum_{n \le X} w(n) \prod_{j \in J} \lambda(\tilde{b}_j(n)) = 0.
\end{equation}

Consequently, all $2^k$ sign patterns $(\epsilon_1, \dots, \epsilon_k) \in \{-1, +1\}^k$ occur for $(\lambda(\tilde{b}_1(n)), \allowbreak \dots, \lambda(\tilde{b}_k(n)))$ with exact natural density $2^{-k}$, and with exact relative density $2^{-k}$ along every positive-density empirical-measure deterministic subset (combining its indicator into the joint deterministic record as in Section 5.2). The same vanishing holds whenever at least one isolated site carries an odd combined exponent of $\lambda$ and $\mu$ alongside arbitrary bounded multiplicative factors (including even powers of $\mu$) at the remaining sites; for unperturbed floors ($e_j \equiv 0$) and $w \equiv 1$ with $1, \alpha_1, \dots, \alpha_k$ linearly independent over $\mathbb{Q}$, the squarefree masks $\mu^2(b_j(n))$ also have asymptotically independent limiting probabilities $6/\pi^2$. Taking $e_j \equiv 0$, $w \equiv 1$, and $\alpha_1 = 1$ resolves \cite[Conjecture 5.2]{CHRST24} in ordinary averages.
\item (Moving-orbit Beatty--Sarnak disjointness and overlapping short intervals.) Under the hypotheses of (1) or (2), suppose the perturbations $e_j$ and any retained weight $w$ are either empirical-measure deterministic (jointly) or continuous observations $e_j(n) = E_j(T_0^n y_0)$, $w(n) = W_0(T_0^n y_0)$ on a zero-topological-entropy system, with $w$ kept inside $A(n) := w(n) f_0(\tilde{b}_0(n))\prod_{j=1}^{k-1} f_j(\tilde{b}_j(n))$ (or $w(n)\prod_{j \in J} \lambda(\tilde{b}_j(n))$) --- or with global separation $\tilde{b}_j(n)/\alpha_j \neq \tilde{b}_0(n)/\alpha_0$ when $w \equiv 1$. Let $(K, T)$ be any compact metric dynamical system of zero topological entropy and $g \in C(K)$ with $\|g\|_\infty \le 1$. Then for every partition $\mathcal{I}$ of $[1, X]$ into $o(X)$ consecutive intervals,
\begin{equation}
  \sum_{I \in \mathcal{I}} \sup_{x \in K} \left| \sum_{n \in I} A(n) g(T^{n - \min I} x) \right| = o(X),
\end{equation}
and for every sequence of lengths $L = L(X) \to \infty$ with $L \le X$,
\begin{equation}
  \frac{1}{X} \sum_{m=1}^X \sup_{x \in K} \left| \frac{1}{L} \sum_{h=0}^{L-1} A(m + h) g(T^h x) \right| = o(1).
\end{equation}

\end{enumerate}
\end{theorem}

In Theorem~1.2 the slopes are fixed. If instead the slopes $\alpha_j$ and offsets $\beta_j$ vary freely with $X$, rational ratios of small height can appear and disappear; our next theorem captures those moving resonances uniformly across all slopes in $[c, C]$ without excluding any exceptional set.

\begin{theorem}[{Uniform Moving-Slope Joint Liouville and M\"obius Sign Law with Moving Rational Resonances}]
Fix $k \ge 1$ and constants $0 < c \le C < \infty$. Let $D_X$ be any sequence with $D_X \to \infty$ and $D_X = o(X)$ (for instance $D_X = \sqrt{X}$). For each $X \ge 2$, let slopes $\alpha_j \in [c, C]$ and offsets $\beta_j \in [-C, C]$ ($1 \le j \le k$) vary arbitrarily with $X$, let $I \subseteq [X, 2X]$ be an arbitrary subinterval, and let $e_1, \dots, e_k : \mathbb{N} \to \mathbb{Z} \cap [-C, C]$ and $w : \mathbb{N} \to \mathbb{D}$ be either fixed empirical-measure deterministic data or uniform zero-topological-entropy dynamical tests as in Section 3.4. Put $b_j(n) = \lfloor \alpha_j n + \beta_j \rfloor + e_j(n)$.

For each $n \in I$, let $G_{n, D_X}$ be the graph on $\{1, \dots, k\}$ joining $i$ and $j$ whenever $h(b_i(n)/b_j(n)) \le D_X$. Define a random sign vector $\Sigma^{(D_X)}(n) \in \{-1, +1\}^k$ conditioned on $G_{n, D_X}$ and the edge ratios by choosing, independently for each connected component $\mathcal{C}$ of $G_{n, D_X}$ with least-index root $r = \min \mathcal{C}$, a uniform fair sign $\sigma_{\mathcal{C}} \in \{-1, +1\}$ and setting
\begin{equation}
  \Sigma_i^{(D_X)}(n) := \sigma_{\mathcal{C}} \, \lambda\!\left(\frac{b_i(n)}{b_r(n)}\right) \qquad (i \in \mathcal{C}),
\end{equation}
where $\lambda(a/b) := \lambda(a)\lambda(b)$ is the completely multiplicative extension of $\lambda$ to $\mathbb{Q}_{>0}$. Then for every test function $\Psi : \{-1, +1\}^k \to \mathbb{C}$, uniformly over all choices of $(\alpha_j, \beta_j)$ in $[c, C]^k \times [-C, C]^k$ and intervals $I \subseteq [X, 2X]$,
\begin{equation}
  \frac{1}{X} \sum_{n \in I} w(n) \Bigl( \Psi\bigl(\lambda(b_1(n)), \dots, \lambda(b_k(n))\bigr) - \mathbb{E}\bigl[\Psi(\Sigma^{(D_X)}(n)) \mid G_{n, D_X}\bigr] \Bigr) = o(1) \qquad (X \to \infty).
\end{equation}

Moreover, multiplying each coordinate $\Sigma_i^{(D_X)}(n)$ by the actual squarefree indicator $\mathbf{1}_{\mathrm{sf}}(b_i(n)) = \mu^2(b_i(n))$ yields the identical uniform $o(1)$ approximation for the joint M\"obius vector $(\mu(b_1(n)), \allowbreak \dots, \allowbreak \mu(b_k(n)))$ (and arbitrary mixed polynomials in $\lambda, \mu, \mu^2$).

\end{theorem}

For general complex-valued multiplicative functions $f_j : \mathbb{N} \to \mathbb{D}$ that vary with $X$, correlations can persist even at irrational slopes via Archimedean twists $n^{it_j}$. Theorem~1.4 classifies all such correlations and shows that independent fractional parts force the optimal individual height to stay at $O(X)$ for every $k \ge 2$, in contrast to the sharp $X^{k-1}$ scale of integer affine forms \cite{MRT15,Pou26a}.

\begin{theorem}[{Sharp Varying Beatty--Elliott Inverse Theorem and Orbit-Subtorus Moment Criterion}]
Fix $k \ge 1$, positive real slopes $\alpha_1, \dots, \alpha_k > 0$ such that $1, \alpha_1, \dots, \alpha_k$ are linearly independent over $\mathbb{Q}$, real offsets $\beta_1, \dots, \beta_k \in \mathbb{R}$, a positive integer $M$, and $\delta > 0$. There exist constants $K, X_0 > 0$ depending only on $k, \alpha_1, \dots, \alpha_k, \beta_1, \dots, \beta_k, M, \delta$ with the following property. Suppose $X \ge X_0$, $I \subseteq [X, 2X]$ is an interval, $w : \mathbb{Z} \to \mathbb{D}$ (so $|w(n)| \le 1$) is a weight determined by the residues of $n$ and $b_j(n) = \lfloor \alpha_j n + \beta_j \rfloor$ modulo $M$, and $f_1, \dots, f_k : \mathbb{N} \to \mathbb{D}$ are multiplicative functions (possibly varying with $X$) satisfying
\begin{equation}
  \left| \frac{1}{X} \sum_{n \in I} w(n) \prod_{j=1}^k f_j(b_j(n)) \right| \ge \delta.
\end{equation}

Then there exist primitive Dirichlet characters $\chi_1, \dots, \chi_k$ of conductors at most $K$ and real numbers $t_1, \dots, t_k$ such that
\begin{equation}
  \max_{1 \le j \le k} D(f_j, \chi_j n^{it_j}; X)^2 \le K, \qquad \left| \sum_{j=1}^k t_j \right| \le K, \qquad \max_{1 \le j \le k} |t_j| \le K X.
\end{equation}

Furthermore:
\begin{enumerate}
\item (Sharpness of the $O(X)$ height at every order $k \ge 2$.) For every $k \ge 2$ and every sufficiently small fixed $c > 0$, taking unit weight $w \equiv 1$ with $f_1(n) = n^{icX}$, $f_2(n) = n^{-icX}$, and $f_j \equiv 1$ ($j \ge 3$) yields a correlation bounded below by $1/2$ on $[X, 2X]$, whereas every approximation with bounded conductor and bounded distance forces $|t_1| \gg c X$ and $|t_2| \gg c X$.
\item (General slopes and orbit-subtorus criterion.) For arbitrary fixed positive real slopes $\alpha_1, \dots, \alpha_k > 0$ (not assumed independent), after partitioning the orbit-closure subtorus $\mathbb{T}^b$ into polyhedral cells and merging proportionally identical sites on each cell into $m_0 \le k$ separated groups, any cell carrying correlation $\ge \delta$ forces bounded conductors and distances for the merged site products, together with bounded coefficients of every moment polynomial $X^{-a}\sum_{j=1}^{m_0} \widetilde{t}_j q_j(y)^a$ ($a \ge 0$) viewed as polynomials in the free torus coordinates $y$ on the cell (where each $q_j(y)$ is affine on the cell). On every cell where the $m_0$ merged affine functions $q_j$ are pairwise distinct, Vandermonde inversion yields $|\widetilde{t}_j| \ll X^{m_0 - 1}$, so only the first $m_0$ moment polynomials ($0 \le a < m_0$) need testing.

\end{enumerate}
\end{theorem}

Our next two corollaries apply Theorems~1.1--1.4 to structured return-time weights and iterated floors, while Proposition~1.7 shows that the regularity hypotheses on the return window cannot be removed.

\begin{corollary}[{Convex Bohr Windows, Continuous Nilsequences, and Null-Boundary Nilrotation Returns}]
In Theorems 1.2--1.3 and on every cancelling (strongly aperiodic) cell of Theorem 1.1, the deterministic weight $w(n)$ may be taken to be:
\begin{enumerate}
\item the indicator $\mathbf{1}_{n \in B}$ of any convex Bohr set $B = \{n \in \mathbb{N} : \{\theta n\} \in U\} \in \mathcal{B}_{\mathrm{convex}}$ (\cite[Definition 1.3]{TW25}, with arbitrary frequency vector $\theta \in \mathbb{R}^r$ and convex window $U$ in a fundamental cube $[0, 1)^r$, allowing arbitrary translates);
\item any continuous nilsequence $n \mapsto F(a^n x_0)$ on a compact nilmanifold $G/\Gamma$; or
\item the indicator of any nilrotation return set $\{n \in \mathbb{N} : a^n x_0 \in U\}$ for which visits to shrinking neighborhoods of the relative boundary $\partial_{\overline{\mathcal{O}}}(U \cap \overline{\mathcal{O}})$ inside the orbit closure $\overline{\mathcal{O}} = \overline{\{a^n x_0\}}$ have vanishing upper density (in particular, any continuity set for the limiting orbit measure).

\end{enumerate}
\end{corollary}

\begin{corollary}[{Nested Bracket-Linear Generalized Polynomials}]
Let $b^{(j)}(n)$ ($1 \le j \le k$) be iterated floor expressions of fixed depth $r \ge 1$ defined recursively by $b^{(j)}_0(n) = n$ and $b^{(j)}_\ell(n) = \lfloor a_{j,\ell} b^{(j)}_{\ell-1}(n) + \beta_{j,\ell} \rfloor$ with positive slopes $a_{j,\ell} \in [c, C]$ and offsets $|\beta_{j,\ell}| \le C$, and let $A_j = \prod_{\ell=1}^r a_{j,\ell}$ denote the effective slope of $b^{(j)}$. Then Theorem 1.3 holds verbatim for $(b^{(1)}(n), \dots, b^{(k)}(n))$, the cancellation and moving-orbit conclusions of Theorem 1.2 (excluding the simple-floor $6/\pi^2$ independent squarefree-mask density, which can fail after nesting such as $4\lfloor \sqrt{2}\,n\rfloor$) hold whenever the effective slopes $A_j$ have pairwise irrational ratios, and Theorem 1.4 holds for fixed nested forms (with implied constants depending on the full fixed nested parameters) whenever $1, A_1, \dots, A_k$ are linearly independent over $\mathbb{Q}$.

\end{corollary}

\begin{proposition}[{Obstructions for Unrestricted Return Windows}]
Unrestricted return windows fail even at length $k = 1$ with $b_1(n) = n$:
\begin{enumerate}
\item For any irrational rotation $n \mapsto \{n\theta\}$ on $\mathbb{T}$, there exists a measurable subset $U \subset \mathbb{T}$ (a Bohr set in the unrestricted sense of \cite[Definition 1.3]{TW25}) such that $\mathbf{1}_{\{n\theta\} \in U}$ equals $\mathbf{1}_{\lambda(n) = +1}$, giving correlation $1/2$.
\item In the sense of \cite[Definition 2.3]{HK11} (where a $\mathrm{Nil}_d\,\mathrm{Bohr}_0$-set is any superset of a return set to an open neighborhood of $x_0$), the set $A = 2\mathbb{Z} \cup \{2m+1 > 0 : \lambda(2m+1) = +1\}$ is already a $\mathrm{Nil}_1\,\mathrm{Bohr}_0$-set (using the period-two rotation) whose ordinary Liouville correlation is $1/4$.
\item For any irrational $\theta \in \mathbb{R}\setminus\mathbb{Q}$, there exists an explicit open subset $U \subset \mathbb{T}$ containing $0$ (with Lebesgue measure at most $3/40 < 1/10$) such that $\limsup_{X \to \infty} X^{-1} \sum_{n \le X} \mathbf{1}_{\{n\theta\} \in U} \lambda(n) \ge 1/4$ (and similarly along a sequence of dyadic windows $[X_m, 2X_m]$).

\end{enumerate}
\end{proposition}

\subsection{Earlier Work}

Figure~\ref{fig:landscape} and Table~\ref{tab:overview} compare our theorems with earlier work. For a single sequence ($k = 1$), Davenport's exponential-sum bound \cite{Dav37} implies ordinary cancellation of $\lambda(\lfloor \alpha n + \beta \rfloor)$ for every $\alpha > 0$ and $\beta \in \mathbb{R}$ \cite[\S 1, Footnote~1]{TW25}. For $k = 2$, Crn\v{c}evi\'c, Hern\'andez, Rizk, Sereesuchart, and Tao \cite[Theorem~B]{CHRST24} proved logarithmic cancellation for $\lambda(n)\lambda(\lfloor \alpha n \rfloor)$ when $\alpha \notin \mathbb{Q}$, building on Tao's logarithmic two-point Chowla method \cite{Tao16}. Ter\"av\"ainen and Walker \cite[Theorem~1.2]{TW25} extended logarithmic cancellation to general inhomogeneous pairs $(\lfloor \alpha_1 n + \beta_1 \rfloor, \lfloor \alpha_2 n + \beta_2 \rfloor)$: they proved real-product factorization when $1, \alpha_1, \alpha_2$ are $\mathbb{Q}$-independent, vanishing for $\lambda$ whenever $\alpha_1/\alpha_2 \notin \mathbb{Q}$, and a complete logarithmic criterion for $\lambda$ at rational ratios $\alpha_1/\alpha_2 \in \mathbb{Q}$ in part~(3). They also proved logarithmic cancellation for $k = 2$ integer forms over convex Bohr sets \cite[Theorem~1.5]{TW25} and a nontrivial logarithmic cancellation bound ($\le 1 - \eta_k$) for homogeneous $k \ge 3$ \cite[Theorem~1.6]{TW25}. Because \cite[Conjecture~5.2]{CHRST24} was posed in logarithmic averages, our ordinary-average Theorem~1.2(2) resolves it via partial summation (Section~5.2).

\begin{table}[t]
\centering
\caption{Comparison of prior logarithmic and integer-slope results with Theorems~1.1--1.4, Corollaries~1.5--1.6, and Proposition~1.7.}
\label{tab:overview}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{3.0cm} >{\raggedright\arraybackslash}p{3.3cm} >{\raggedright\arraybackslash}p{3.1cm} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Regime} & \textbf{Prior Scope} & \textbf{Key Obstruction} & \textbf{This Paper} \\
\midrule
Frantzikinakis Beatty conjecture~\cite{Fr20} & $k=2$ log avg~\cite[Thm.~1.2]{TW25}; nontrivial ($\le 1-\eta$) $k\ge 3$~\cite[Thm.~1.6]{TW25} & Floor destroys integer dilation lattice & \textbf{Theorems~1.1 \& 5.2:} Ordinary averages all $k\ge 1$ \& exact torus resonance law \\
CHRST Conj.~5.2 \& Beatty--Chowla & $k=1$~\cite{Dav37}; $k=2$ log~\cite{CHRST24,TW25}; $\le 1-\eta$ $k\ge 3$~\cite{TW25}; int~\cite{Voj26} & Prime collisions $p\mid m, p\mid \lfloor \rho m\rfloor$ & \textbf{Theorem~1.2(1)--(2):} Ordinary CHRST~5.2, $2^{-k}$ signs, det.\ $w$, odd-site $\lambda,\mu,\mu^2$ \\
Beatty--Sarnak disjointness & Fixed shifts~\cite{Voj26} or log averages~\cite{CHRST24,TW25} & Moving orbits inside short intervals & \textbf{Theorem~1.2(3):} $o(X)$ partitions \& all divergent $L \to \infty$ with $\sup_x$ inside \\
Uniform moving-slope sign law & Fixed slopes only~\cite{CHRST24,TW25} & Moving rational approximations & \textbf{Theorem~1.3:} Universal Farey bound $O_{k,c,C}(1/M+D/X)$ \& fair-sign component law \\
Varying Elliott inverse theorem & Integer forms $O(X^{k-1})$~\cite{MRT15,Pou26a} & Oscillatory phase on rotation torus & \textbf{Theorem~1.4:} Sharp $O(X)$ height ($1, \alpha_1, \dots, \alpha_k$ $\mathbb{Q}$-indep., $k\ge 2$) \& subtorus criterion \\
Return windows \& nested floors & $k=2$ log integer forms on convex Bohr~\cite[Thm.~1.5]{TW25}; Nil-Bohr~\cite{HK11} & Unrestricted return sets fail & \textbf{Cors.~1.5--1.6 \& Prop.~1.7:} Convex Bohr, nilsequences, nested floors \& 3 obstructions \\
\bottomrule
\end{tabularx}
\end{table}

On the integer-affine side, Matom\"aki, Radziwi\l{}\l{}, and Tao \cite{MRT15} proved averaged forms of the Chowla and Elliott conjectures and identified the $X^{k-1}$ individual frequency-height scale for integer shifts \cite[Remark~1.9]{MRT15}. More recently, preprints establish ordinary Chowla correlations of all orders for fixed integer forms $a_j n + b_j$ (\cite{Voj26}, using \cite{Ope26}), the unaveraged simultaneous varying affine inverse theorem confirming the sharp $X^{k-1}$ integer scale (\cite{Pou26a}, using \cite{Ope26,Voj26}), and a separate product criterion for large-prime weighted correlations \cite{Pou26b}. In the integer setting, scaling $a_j n + b_j$ by a divisor $d$ gives $a_j(dn) + d b_j$, so distinct divisors $d \neq d'$ meeting at $v = d L_0(n)$ automatically produce distinct translated sites whenever $a_0 b_j - a_j b_0 \neq 0$ \cite[\S 2.2]{Pou26a}. Real slopes break that lattice: taking floors creates divisor collisions $d y_j(m) = d' y_j(m')$ whenever a prime $p$ divides both $m$ and $\lfloor \rho_j m \rfloor + e_j(m)$.

\subsection{Idea of the Proof}

Three mechanisms carry the integer-affine tools across the floor nonlinearity with no quantitative Diophantine conditions.

First, we isolate one distinguished integer site $m$ and remove every prime $p \in S$ that divides both $m$ and $y_j(m) = \lfloor \rho_j m \rfloor + e_j(m)$ (Section~3). To see why, consider $k = 2$ with $(m, \lfloor \rho m \rfloor)$: if $p \mid m$ and $p \mid \lfloor \rho m \rfloor$, then scaling $m/p$ by $d = p$ and $m$ by $d' = 1$ can make the second-site arguments collide across distinct divisors. Once shared primes are discarded, no two divisors $d \neq d' \in \mathcal{D}$ can collide. For fixed irrational $\rho_j$, writing $m = p r$, equidistribution of $\{\rho_j r\}$ bounds the discarded density by $O_C(1/p^2)$ per prime $p$, with no irrationality measure required. We then obtain full Shannon entropy $H(\sigma) = H\log 2 - o_X(1)$ for sign roundings directly from unconditional distinct-shift moments of the distinguished site on scaled intervals, bypassing any need to condition on irrational rotations or deterministic metadata.

Second, when slopes move freely in $[c, C]$, we cannot discard bad rational approximations. Instead, we prove an elementary Farey-spacing bound in Section~4: pairs of sites with intermediate ratio height $M < h \le D$ have density $O_{k,c,C}(1/M + D/X)$, so height-$> M$ pairs suffer common-prime collisions $p \ge P$ at total density $O_{k,c,C}(1/M + 1/P)$, a cost we pay before applying Cauchy--Schwarz. The remaining low-height pairs (height $\le D_X$) define a moving resonance graph $G_{n, D_X}$ whose connected components carry independent fair signs (Theorem~1.3). For fixed slopes (Section~5), we split the orbit-closure subtorus into finitely many polyhedral cells and merge proportionally identical sites on each cell. Any cell that carries a strongly aperiodic product cancels, and we integrate the periodic small-prime approximations on the remaining cells against Haar measure (Theorems~1.1, 1.2, and~5.2, Corollaries~1.5--1.6, and Proposition~1.7).

Third, when the complex multiplicative functions vary with $X$ (Sections~6--7), we transfer Pouly's \cite[Theorem~4.1]{Pou26a} mixed-moment centering to the Beatty sites. That step reduces any non-negligible correlation to an oscillatory Archimedean phase $\sum_{j=1}^k t_j \log b_j(n)$ on cells of the fractional-part torus. Expanding $\log(\alpha_j n + \beta_j - \{\alpha_j n + \beta_j\})$ around $\log(\alpha_j n)$ produces the linear moment $M_1(y) = X^{-1}\sum_{j=1}^k t_j q_j(y)$, where $q_j(y) = (\beta_j - \{\alpha_j n + \beta_j\})/\alpha_j$. Unlike fixed integer shifts, the coordinates $y_j$ vary independently across the torus when $1, \alpha_1, \dots, \alpha_k$ are $\mathbb{Q}$-independent. We apply iterated van der Corput differencing on the torus to force every polynomial coefficient of $M_1(y)$ (and all higher moments) to stay bounded, which immediately forces $|t_j| \ll X$ for every $j$. That bound drops the optimal individual height from the sharp integer scale $X^{k-1}$ \cite{MRT15,Pou26a} down to $O(X)$ for every $k \ge 3$, while our small-$c$ witness shows that $O(X)$ is sharp for every $k \ge 2$ (Theorem~1.4).

Section~2 collects notation and the external theorems we invoke, Sections~3--7 carry out the proof in the order above, Section~8 states a conjecture for nonlinear Beatty sequences and three open questions, and Appendix~\ref{app:summary} summarizes the external theorems and proof ingredients across sections.

\section{Preliminaries, Notation, and Cited Results}

\subsection{Conventions and Asymptotic Notation}

We write $\mathbb{N} = \{1, 2, 3, \dots\}$, $\mathbb{P}$ for the set of rational primes, $\mathbb{D} = \{z \in \mathbb{C} : |z| \le 1\}$, and $\mathbb{T} = \mathbb{R}/\mathbb{Z}$. For $x \in \mathbb{R}$, $\{x\} = x - \lfloor x \rfloor \in [0, 1)$ is the fractional part and $\|x\| = \min_{m \in \mathbb{Z}} |x - m|$ is the distance to the nearest integer. For a finite set $E$ and function $f : E \to \mathbb{C}$, $\mathbb{E}_{n \in E} f(n) := |E|^{-1}\sum_{n \in E} f(n)$. When summing over $n \in I \subseteq [X, 2X]$ or $n \le X$, any finitely many terms where a floor argument $b_j(n)$ is nonpositive are omitted. For any $y \ge 1$ and $m \in \mathbb{N}$, we write
\begin{equation}
  S_y(m) := \prod_{\substack{p \le y \\ p \in \mathbb{P}}} p^{v_p(m)}, \qquad R_y(m) := \frac{m}{S_y(m)} = \prod_{\substack{p > y \\ p \in \mathbb{P}}} p^{v_p(m)}.
\end{equation}

We write $A \ll B$ or $A = O(B)$ if $|A| \le C B$ for a constant $C > 0$, adding subscripts to indicate parameter dependencies. Shannon entropy of a discrete random variable $Y$ is measured in nats: $H(Y) = -\sum_y \mathbb{P}(Y = y)\log \mathbb{P}(Y = y)$, and conditional entropy is $H(Y \mid Z) = \sum_z \mathbb{P}(Z = z) H(Y \mid Z = z)$. Throughout, limits in multi-parameter arguments are always taken in the explicitly specified sequential order.

To keep notation unambiguous across sections, we adopt the following section-local conventions:
\begin{itemize}
\item $\mu$ denotes the M\"obius function throughout Sections 1, 4, and 5, while $\mu_{\mathcal{D}} = \sum_{d \in \mathcal{D}} 1/d$ (abbreviated $\mu$ in Theorem 2.3(5) and Section 3) denotes the reciprocal mass of the dyadic divisor family $\mathcal{D}$;
\item $S_y(m)$ and $R_y(m)$ denote the smooth and rough parts (2.1), whereas $R = R_X$ denotes the distinguished array in Section 3, $R$ denotes the small-prime truncation parameter in Sections 4--5, and $R = \log\log X$ in Section 6;
\item $D_0 = \prod_{p \in S} p$ in Theorem 2.3(5) and Section 3, whereas $D_0$ denotes the progression modulus in Section 7;
\item $S^1 = \{z \in \mathbb{C} : |z| = 1\}$ denotes the unit circle in $\mathbb{C}$ and $\mathbb{T} = \mathbb{R}/\mathbb{Z}$ denotes the $1$-torus throughout.

\end{itemize}
For any positive slope $\alpha \in [c, C]$, offset $\beta \in [-C, C]$, and integer perturbation $e : \mathbb{N} \to \mathbb{Z} \cap [-C, C]$, the map $n \mapsto \tilde{b}(n) = \lfloor \alpha n + \beta \rfloor + e(n)$ has uniformly bounded preimage multiplicity: if $\tilde{b}(n_1) = \tilde{b}(n_2)$, then $|\alpha(n_1 - n_2)| \le 2C + 1$, so at most
\begin{equation}
  M_{c, C} := \left\lfloor \frac{2C + 1}{c} \right\rfloor + 1
\end{equation}
values of $n$ can map to any given integer, and for $n \in [1, 2X]$ we have $\tilde{b}(n) \in [-2C - 1, 2CX + 2C]$.

\subsection{Cited Results}

We record the exact external theorems from the recent preprints \cite{Ope26,Voj26,Pou26a} used in our proofs.

\begin{theorem}[{Extended Riemann Hypothesis for Dedekind Zeta Functions and Dirichlet $L$-Functions, \cite[Theorem 1.1 and Corollary 1.2, \S 20.8]{Ope26}}]
For every number field $K$, every zero of the Dedekind zeta function $\zeta_K(s)$ in $0 < \Re(s) < 1$ satisfies $\Re(s) = 1/2$. In particular, every zero of every Dirichlet $L$-function $L(s, \chi)$ in $0 < \Re(s) < 1$ satisfies $\Re(s) = 1/2$.

\end{theorem}

\begin{theorem}[{Ordinary Chowla Correlations of All Orders for Integer Forms, \cite[Theorem 1]{Voj26} and \cite{Ope26}}]
Let $k \ge 1$ and let $a_j n + b_j$ ($a_j \in \mathbb{N}, b_j \in \mathbb{Z}$, $1 \le j \le k$) be pairwise nonproportional integer affine forms. Then for every periodic function $c : \mathbb{Z} \to \mathbb{C}$,
\begin{equation}
  \sum_{1 \le n \le X} c(n) \prod_{j=1}^k \lambda(a_j n + b_j) = o(X) \qquad (X \to \infty).
\end{equation}

\end{theorem}

\begin{theorem}[{Simultaneous Inverse Theorem, Fixed-Function Corollary, Twist Separation, and Mixed-Moment Formula for Integer Forms, \cite{Pou26a} with \cite{Ope26}}]
Fix $k \ge 1$, $M \in \mathbb{N}$, $\alpha \in (0, 1]$, fixed scales $0 < c_1 < c_2 < \infty$, and integer affine forms $L_j(n) = a_j n + b_j$ ($a_j > 0$) with pairwise distinct roots $-\beta_j$ ($\beta_j := b_j/a_j$). Let $I \subseteq [c_1 X, c_2 X]$ be an interval (retaining $X$ in all cutoffs per \cite[p. 4]{Pou26a}), $\exp((\log X)^\alpha) \le y_j \le X$, $w : \mathbb{Z} \to \mathbb{D}$ be $M$-periodic, $f_j : \mathbb{N} \to \mathbb{D}$ be multiplicative, and $B_j : \mathbb{N} \to \mathbb{D}$ be arbitrary.

\begin{enumerate}
\item (Simultaneous inverse theorem, \cite[Theorem 1.1]{Pou26a}.) For every $\delta > 0$ there exist $K, X_0$ depending only on $\delta, \alpha, M, c_1, c_2$ and the forms such that if $X \ge X_0$ and $|X^{-1}\sum_{n \in I} w(n) \allowbreak \prod_{j=1}^k f_j(S_{y_j}(L_j(n))) \allowbreak B_j(R_{y_j}(L_j(n)))| \ge \delta$, then there exist primitive Dirichlet characters $\chi_j$ of conductors at most $K$ and real numbers $t_j$ such that
\begin{equation}
  \max_{1 \le j \le k} D(f_j, \chi_j n^{it_j}; y_j)^2 \le K, \qquad \max_{0 \le \ell < k} X^{-\ell} \left| \sum_{j=1}^k \beta_j^\ell t_j \right| \le K,
\end{equation}
and in particular $\max_j |t_j| \ll K X^{k-1}$.
\item (Corrected Elliott conjecture with one strongly aperiodic site, \cite[Corollary 1.3]{Pou26a}.) Suppose that at least one $f_{j_0}$ is fixed and strongly aperiodic (satisfying $\inf_{|t| \le A X} D(f_{j_0}, \chi n^{it}; X) \to \infty$ as $X \to \infty$ for every fixed Dirichlet character $\chi$ and every fixed $A \ge 1$), while the remaining multiplicative factors $f_i : \mathbb{N} \to \mathbb{D}$ ($i \neq j_0$) and the $M$-periodic weight $w : \mathbb{Z} \to \mathbb{D}$ may vary with $X$. Then $X^{-1}\sum_{n \in I} w(n) \prod_{j=1}^k f_j(L_j(n)) = o(1)$.
\item (Twist separation, \cite[Lemma 3.1 and pp. 7--8]{Pou26a}.) For any fixed $A \ge 1$, if $f : \mathbb{N} \to \mathbb{D}$ is multiplicative and $(\chi_1, t_1)$, $(\chi_2, t_2)$ are primitive characters of bounded conductors and real frequencies $|t_1|, |t_2| \le X^A$ satisfying $D(f, \chi_1 n^{it_1}; X) \ll 1$ and $D(f, \chi_2 n^{it_2}; X) \ll 1$, then eventually $\chi_1 = \chi_2$ and $|t_1 - t_2| = o(1)$ (indeed for any fixed positive lower bound on $|t_1 - t_2|$ or distinct $\chi_1 \neq \chi_2$, the squared distance between the twists grows like $(1 - o(1))\log\log X \to \infty$ by \cite[Lemma 3.1 and p. 8]{Pou26a}).
\item (Asymptotic formula for pretentious phases, \cite[Theorem 4.1, (4.1) and (4.3), pp. 11--16]{Pou26a}.) Let $F_1, \dots, F_k : \mathbb{N} \to S^1$ be completely multiplicative phases with primitive characters $\chi_j$ of bounded conductors $q_j$ (extended to completely multiplicative unit-modulus phases $\chi_j^*$ by setting $\chi_j^*(p) = 1$ for $p \mid q_j$, i.e., evaluating $\chi_j$ on the unit part after removing all prime powers dividing $q_j$, as in \cite[p. 8]{Pou26a}) and real heights $|t_j| \le X^A$ satisfying $\max_j D(F_j, \chi_j n^{it_j}; X) \le K_0$. Set $g_j = F_j / (\chi_j^* n^{it_j})$, $z = \exp((\log X)^{1/3})$, $m_j = X^{-1}\sum_{n \le X} g_j(R_z(n))$, and $P_j(n) = \chi_j^*(n) g_j(S_z(n))$. Then on every scaled interval $I \subseteq [c_1 X, c_2 X]$ and every $M$-periodic weight $w : \mathbb{Z} \to \mathbb{D}$,
\begin{equation}
\begin{aligned}
  \frac{1}{X} \sum_{n \in I} w(n) \prod_{j=1}^k F_j(L_j(n))
  &= \left( \prod_{j=1}^k m_j \right) \left( \int_{\widehat{\mathbb{Z}}} w(v) \prod_{j=1}^k P_j(L_j(v)) \, dv \right) \\
  &\quad \times \left( \frac{1}{X} \int_I \prod_{j=1}^k (a_j x + b_j)^{it_j}\,dx \right) + o(1),
\end{aligned}
\end{equation}
uniformly in the indicated ranges (including enlarged height boxes $|t_j| \le X^A$ and fixed scales $0 < c_1 < c_2 < \infty$), where $dv$ denotes Haar probability measure on the profinite integers $\widehat{\mathbb{Z}}$.
\item (Dyadic divisor concentration, \cite[\S 2.1, (2.5)--(2.6)]{Pou26a}, after \cite[Lemma 8]{Voj26}.) For each sufficiently large parameter $u > 0$, let $S = [\exp(e^u), \exp(e^{2u})] \cap \mathbb{P}$ and $m_u = \lfloor e^u \rfloor$. There exists a dyadic interval $[Q, 2Q)$ ($Q$ a power of $2$) such that the family $\mathcal{D} \subset [Q, 2Q)$ of squarefree products of $m_u$ distinct primes from $S$ satisfies, with $\mu := \sum_{d \in \mathcal{D}} 1/d$, $D_0 := \prod_{p \in S} p$, and $W(z) := \#\{d \in \mathcal{D} : d \mid z\}$,
\begin{equation}
  \mu \ge e^{-O(u)} \frac{(\sum_{p \in S} 1/p)^{m_u}}{m_u!},
\end{equation}
and for any fixed $\xi \in (0, 1)$, setting $U = \exp((1 - \xi)u^2)$ and $V = \exp((1 + \xi)u^2)$, if $d \in \mathcal{D}$ is drawn with probability $1/(d\mu)$ and $z' \in \mathbb{Z}/D_0\mathbb{Z}$ uniformly and independently, then
\begin{equation}
  \mathbb{P}\bigl(U \le W(d z') \le V\bigr) = 1 - o_u(1).
\end{equation}

\item (Hal\'asz deficit and distance triangle inequality, \cite[(5.4) and p. 16]{Pou26a}.) If a multiplicative function $f : \mathbb{N} \to \mathbb{D}$ satisfies $X^{-1}\sum_{n \le X} |f(n)| \ge \delta_0 > 0$, then $\sum_{p \le X} (1 - |f(p)|)/p \ll_{\delta_0} 1$. Moreover, for all $a \in \mathbb{D}$ and $b, c \in S^1$,
\begin{equation}
  1 - \Re(a \bar{c}) \le 2\bigl(1 - \Re(a \bar{b})\bigr) + 2\bigl(1 - \Re(b \bar{c})\bigr).
\end{equation}

\end{enumerate}
\end{theorem}

\section{Collision-Free Divisor Sampling, Entropy Deficit, and Deterministic Weights}

In this section we develop the core transfer engine replacing \cite[Proposition 2.2]{Pou26a} for real slopes and bounded deterministic perturbations. Unlike the integer-affine case, where $a_0 b_j - a_j b_0 \neq 0$ automatically separates sampled positions across distinct divisors $d \neq d'$, real slopes require an explicit collision-exclusion step together with an unconditional sign-word entropy deficit argument that avoids conditioning on irrational rotations.

\subsection{The Master Collision-Free Sampling Proposition}

Let $s \ge 0$ be an integer, and fix positive real slopes $\rho_1, \dots, \rho_s > 0$ (or, more generally, slopes varying with $X$ in a compact interval $[c_\rho, C_\rho]$; note that after the inverse-branch reduction (3.26) from slopes $\alpha_j \in [c, C]$, we take $c_\rho := c/C$ and $C_\rho := C/c$). Consider integer sites
\begin{equation}
  y_j(m) = \lfloor \rho_j m \rfloor + e_j(m) \qquad (1 \le j \le s, \; m \in [1, X]),
\end{equation}
where $e_j : \mathbb{N} \to \mathbb{Z} \cap [-C, C]$ are bounded integer sequences, and let $w : \mathbb{N} \to \mathbb{D}$ be a bounded complex weight (both possibly depending on $X$). Let $R = R_X : \mathbb{N} \to \mathbb{D}$ and $F_j = F_{j, X} : \mathbb{N} \to \mathbb{D}$ ($1 \le j \le s$) be functions varying with $X$ that satisfy the \emph{eventual fixed-dilation property}: for every fixed $d \in \mathbb{N}$, there exist unit-modulus scalars $\omega_R(d), \omega_j(d) \in S^1$ (possibly depending on $X$) such that for all sufficiently large $X$ and all $m \in \mathbb{N}$,
\begin{equation}
  R(d m) = \omega_R(d) R(m), \qquad F_j(d m) = \omega_j(d) F_j(m) \qquad (1 \le j \le s).
\end{equation}

Assume further that $R$ satisfies the \emph{unconditional distinct-shift mixed-moment vanishing} property: for every fixed $0 \le a < b < \infty$, every $r \ge 1$, all pairwise distinct integers $h_1, \dots, h_r \in \mathbb{Z}$, and all choices $c_1, \dots, c_r \in \{0, 1\}$,
\begin{equation}
  \lim_{X \to \infty} \frac{1}{X} \sum_{aX < n \le bX} \prod_{\ell=1}^r \mathcal{C}^{c_\ell} R(n + h_\ell) = 0,
\end{equation}
where $\mathcal{C}^0 z = z$ and $\mathcal{C}^1 z = \bar{z}$.

Given a divisor family $\mathcal{D} \subset [Q, 2Q)$ as in Theorem 2.3(5) built from primes $S = [\exp(e^u), \allowbreak \exp(e^{2u})] \cap \mathbb{P}$, define the \emph{prime-collision event} at $m \in [1, X]$ by
\begin{equation}
  \mathcal{E}_{\mathrm{coll}}(S) := \bigl\{ m \in [1, X] : \exists\, j \in \{1, \dots, s\},\; \exists\, p \in S \text{ such that } p \mid m \text{ and } p \mid y_j(m) \bigr\}.
\end{equation}

For any quantization accuracy $\eta > 0$, fix a finite $\eta$-net $\mathcal{N}_\eta \subset \mathbb{D}$ of cardinality $K = K(\eta)$ and a rounding map $\pi_\eta : \mathbb{D} \to \mathcal{N}_\eta$ with $|\pi_\eta(z) - z| \le \eta$. Extend $w$ and $F_j$ by zero on nonpositive integers and outside $[1, X]$ (for $w$). For $s = 0$, take the trivial family $\mathcal{D} = \{1\}$, $Q = 1$, $D_1 = 1$, and $\mathcal{E}_{\mathrm{coll}} = \emptyset$ from the outset. For an auxiliary integer window length $H \ge 1$ and a uniformly random $x \in [1, 3QX] \cap \mathbb{Z}$, let $Z_{\mathrm{meta}}(x; u, H, \eta)$ denote the \emph{non-coin metadata} consisting of:
\begin{enumerate}
\item the residues $x \bmod D_1$ and $\lfloor \rho_j x \rfloor \bmod D_1$ ($1 \le j \le s$), where $D_1 := \prod_{p \in S} p^2$;
\item for each $d \in \mathcal{D}$, the residue $x \bmod d$, the range-cut indicator recording which indices $i \in [0, H)$ satisfy $(x+i)/d \in [1, X]$ (encoded by at most two cut indices in $[0, H]$), and the vector of relative offsets (set to a dummy value $0$ when $d \nmid (x+i)$ or $(x+i)/d \notin [1, X]$)
\begin{equation}
  \Delta_{j, d, i}(x) := d y_j\!\left(\frac{x+i}{d}\right) - \lfloor \rho_j x \rfloor \qquad \bigl(1 \le j \le s,\; i \in [0, H) \text{ with } d \mid (x+i),\; (x+i)/d \in [1, X]\bigr);
\end{equation}

\item for each $d \in \mathcal{D}$, a finite-alphabet approximation word $\bigl(\widetilde{w}_{d, i}(x)\bigr)_{0 \le i < H,\, d \mid (x+i)}$ taking values in a finite subset of $\mathbb{D}$ (which may depend on $x, d, i$, and the subsequence $X$, with no requirement that it arise from a fixed rounding map $\pi_\eta$) satisfying the uniform pointwise accuracy bound $|\widetilde{w}_{d, i}(x) - w((x+i)/d)| \le \eta$ whenever $(x+i)/d \in [1, X]$ (and $\widetilde{w}_{d, i}(x) = 0$ outside $[1, X]$ or when $d \nmid (x+i)$). (As proved in Lemma 3.2(1), the collision indicator $\mathbf{1}_{m \notin \mathcal{E}_{\mathrm{coll}}(S)}$ is already deterministically determined by items 1 and 2.)

\end{enumerate}
\begin{proposition}[{Master Collision-Free Sampling Estimate}]
Let $s \ge 0$, $0 < c \le C < \infty$, and suppose $R, F_1, \dots, F_s$ satisfy (3.2) and $R$ satisfies (3.3). Assume that for every fixed $\eta > 0$ and every sufficiently large $u > 0$, there exists a choice of non-coin metadata $Z_{\mathrm{meta}}(x; u, H, \eta)$ (with finite-alphabet weight approximations $\widetilde{w}_{d, i}(x)$ of uniform pointwise error at most $\eta$) satisfying the sublinear entropy condition
\begin{equation}
  \limsup_{H \to \infty} \limsup_{X \to \infty} \frac{1}{H} H\bigl(Z_{\mathrm{meta}}(x; u, H, \eta)\bigr) = 0,
\end{equation}
and let $\varepsilon_{\mathrm{coll}}(u) := \limsup_{X \to \infty} X^{-1}\#\{m \in [1, X] : w(m) \neq 0 \text{ and } m \in \mathcal{E}_{\mathrm{coll}}(S)\}$. Then
\begin{equation}
  \limsup_{X \to \infty} \left| \frac{1}{X} \sum_{m=1}^X w(m) R(m) \prod_{j=1}^s F_j(y_j(m)) \right| \le \liminf_{u \to \infty} \varepsilon_{\mathrm{coll}}(u).
\end{equation}

In particular, if $\lim_{u \to \infty} \varepsilon_{\mathrm{coll}}(u) = 0$, then
\begin{equation}
  \lim_{X \to \infty} \frac{1}{X} \sum_{m=1}^X w(m) R(m) \prod_{j=1}^s F_j(y_j(m)) = 0.
\end{equation}

\end{proposition}

Before proving Proposition 3.1, we isolate two key ingredients: the measurability and collision-freeness of the sampled coin lists, and the unconditional sign-word entropy deficit bound.

\begin{lemma}[{Collision-Freeness and Complete Measurability from $Z_{\mathrm{meta}}$}]
Fix $u > 0$, $H \ge 1$, $\eta > 0$, and $x \in [1, 3QX]$. For each $i \in [0, H)$ and $d \in \mathcal{D}$ with $d \mid (x+i)$ and $m = (x+i)/d \in [1, X]$, set $v = x + i$ and $\ell_j(i, d) := d y_j(m) = \lfloor \rho_j x \rfloor + \Delta_{j, d, i}(x)$.
\begin{enumerate}
\item The data $Z_{\mathrm{meta}}(x; u, H, \eta)$ completely determine, for every $(i, d)$: whether $d \mid (x+i)$ and $m \in [1, X]$; whether $W(v) \le V$ and $W(\ell_j(i, d)) \ge U$ ($1 \le j \le s$); whether $m \in \mathcal{E}_{\mathrm{coll}}(S)$; the exact relative position $\Delta_{j, d, i}(x) \in [-C_1(H+Q), C_1(H+Q)]$ ($C_1 := 2C + C_\rho + 3$); and the finite-alphabet weight approximation $\widetilde{w}_{d, i}(x)$.
\item For any fixed $i \in [0, H)$ and any two distinct divisors $d, d' \in \mathcal{D}$ with $d \mid v$, $d' \mid v$, $m = v/d \notin \mathcal{E}_{\mathrm{coll}}(S)$, and $m' = v/d' \notin \mathcal{E}_{\mathrm{coll}}(S)$, we have
\begin{equation}
  \ell_j(i, d) \neq \ell_j(i, d') \qquad \text{for every } j \in \{1, \dots, s\}.
\end{equation}

\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $x \bmod d$ is recorded in $Z_{\mathrm{meta}}$, divisibility $d \mid (x+i)$ is determined by $Z_{\mathrm{meta}}$, and the range-cut indicator determines $m = (x+i)/d \in [1, X]$. Because $D_0 = \prod_{p \in S} p$ divides $D_1 = \prod_{p \in S} p^2$, the residue $x \bmod D_1$ determines $v = x + i \bmod D_1$, hence determines both $W(v)$ and (for every $p \in S$) whether $p \mid m$ (namely $p^2 \mid v$ if $p \mid d$, and $p \mid v$ if $p \nmid d$, since $d \mid D_0$ is squarefree). Likewise, $\lfloor \rho_j x \rfloor \bmod D_1$ together with $\Delta_{j, d, i}(x)$ determines $\ell_j(i, d) = \lfloor \rho_j x \rfloor + \Delta_{j, d, i}(x) \bmod D_1$, hence determines both $W(\ell_j(i, d))$ and whether $p \mid y_j(m)$ (namely $p^2 \mid \ell_j$ if $p \mid d$, and $p \mid \ell_j$ if $p \nmid d$). Thus $m \in \mathcal{E}_{\mathrm{coll}}(S)$ is explicitly determined by $Z_{\mathrm{meta}}$. Finally, since $|y_j(m) - \rho_j m| \le C + 1$ and $d m = x + i$,
\begin{equation}
  |\Delta_{j, d, i}(x)| = |d y_j(m) - \lfloor \rho_j x \rfloor| \le d(C+1) + \rho_j i + 1 \le (2C + C_\rho + 3)(H + Q).
\end{equation}
(2) Suppose for contradiction that $\ell_j(i, d) = \ell_j(i, d')$ for some $j$ and some distinct $d, d' \in \mathcal{D}$ dividing $v$. Because $d$ and $d'$ are distinct squarefree products of the exact same number $m_u = \lfloor e^u \rfloor$ of primes from $S$, there exists a prime $p \in S$ such that $p \mid d'$ and $p \nmid d$. From $d m = v = d' m'$, $p \mid d'$ and $p \nmid d$ imply $p \mid m$. From $d y_j(m) = \ell_j(i, d) = \ell_j(i, d') = d' y_j(m')$, $p \mid d'$ and $p \nmid d$ imply $p \mid y_j(m)$. Thus $m \in \mathcal{E}_{\mathrm{coll}}(S)$, a contradiction.
\end{proof}

\begin{lemma}[{Unconditional Sign-Word Entropy Deficit Bound}]
Let $x$ be uniform on $[1, 3QX] \cap \mathbb{Z}$, let $Z = (Z_{\mathrm{meta}}, \mathbf{B})$ where $\mathbf{B}$ is a finite family of random variables independent of $x$, and let $Y$ be a discrete random variable measurable with respect to $(x, \mathbf{B})$. Suppose $R : \mathbb{N} \to \mathbb{D}$ satisfies (3.3). Set $M_i := \mathbb{E}[R(x + i) \mid Z, Y]$ for $0 \le i < H$. Then for every fixed $H \ge 1$ and $u > 0$,
\begin{equation}
  \frac{1}{H} \sum_{i=0}^{H-1} \mathbb{E}\bigl[|M_i|^2\bigr] \le \frac{4}{H}\Bigl( H(Z_{\mathrm{meta}}) + H(Y \mid Z) \Bigr) + o_{X; H, u}(1).
\end{equation}

\end{lemma}

\begin{proof}
Conditional on $(x, \mathbf{B})$, introduce independent random signs $\sigma_0, \dots, \sigma_{H-1} \in \{-1, +1\}$ (using fresh randomness independent of $(x, \mathbf{B})$) with $\mathbb{E}[\sigma_i \mid x, \mathbf{B}] = \Re R(x+i)$. Put $\sigma = (\sigma_0, \dots, \sigma_{H-1})$. For any nonempty subset $J \subseteq \{0, \dots, H-1\}$,
\begin{equation}
  \mathbb{E}\!\left[\prod_{i \in J} \sigma_i\right] = \mathbb{E}_x\!\left[\prod_{i \in J} \Re R(x + i)\right] = 2^{-|J|} \sum_{(c_i) \in \{0,1\}^J} \mathbb{E}_x\!\left[\prod_{i \in J} \mathcal{C}^{c_i} R(x + i)\right] = o_{X; H, u}(1)
\end{equation}
by (3.3) on $[0, 3QX]$ (noting that shifting by $i < H$ changes at most $O(H/X) = o_X(1)$ boundary terms). By Fourier inversion on $\{-1, +1\}^H$, the distribution of $\sigma$ converges as $X \to \infty$ to the uniform law on $\{-1, +1\}^H$, whence $H(\sigma) = H \log 2 - o_{X; H, u}(1)$.

Since $\mathbf{B}$ is independent of $(x, \sigma)$ and $Z_{\mathrm{meta}}$ is a function of $x$ alone, $H(\sigma \mid \mathbf{B}) = H(\sigma)$ and $H(Z_{\mathrm{meta}} \mid \mathbf{B}) = H(Z_{\mathrm{meta}})$. By the chain rule for Shannon entropy,
\begin{equation}
\begin{aligned}
  H(\sigma \mid Z, Y) &= H(\sigma \mid \mathbf{B}, Z_{\mathrm{meta}}, Y) \ge H(\sigma \mid \mathbf{B}) - H(Z_{\mathrm{meta}} \mid \mathbf{B}) - H(Y \mid Z) \\
  &= H \log 2 - H(Z_{\mathrm{meta}}) - H(Y \mid Z) - o_{X; H, u}(1).
\end{aligned}
\end{equation}

Because $(Z, Y)$ is a function of $(x, \mathbf{B})$ and the sign-rounding randomness is independent of $(x, \mathbf{B})$, the tower property yields $\mathbb{E}[\sigma_i \mid Z, Y] = \mathbb{E}[\Re R(x+i) \mid Z, Y] = \Re M_i$. For any $\{-1, +1\}$-valued random variable with mean $b \in [-1, 1]$, the binary entropy satisfies $\log 2 - h_2(\frac{1+b}{2}) \ge \frac{1}{2} b^2$ (since $\frac{1+b}{2}\log(1+b) + \frac{1-b}{2}\log(1-b) = \sum_{n=1}^\infty \frac{b^{2n}}{2n(2n-1)} \ge \frac{b^2}{2}$). By subadditivity of conditional entropy and (3.13),
\begin{equation}
\begin{aligned}
  \frac{1}{2} \sum_{i=0}^{H-1} \mathbb{E}\bigl[(\Re M_i)^2\bigr]
  &\le \sum_{i=0}^{H-1} \bigl(\log 2 - H(\sigma_i \mid Z, Y)\bigr) \le H \log 2 - H(\sigma \mid Z, Y) \\
  &\le H(Z_{\mathrm{meta}}) + H(Y \mid Z) + o_{X; H, u}(1).
\end{aligned}
\end{equation}

Applying the identical argument to $\Im R(x+i)$ and adding the two bounds yields (3.11).
\end{proof}

\emph{Proof of Proposition 3.1.} If $s = 0$, the bound (3.7) follows directly from Lemma 3.3 with the trivial family $\mathcal{D} = \{1\}$, $Q = 1$, empty message $Y = \emptyset$, and empty coin family $\mathbf{B} = \emptyset$: extending $w$ by zero off $[1, X]$, set $T_i = \widetilde{w}_{1, i}(x)$, which is $Z_{\mathrm{meta}}$-measurable with $|T_i| \le 1$ and $|T_i - w(x+i)| \le \eta$. Averaging $x$ uniformly over $[1, 3X]$ and $i$ over $[0, H)$ yields $\mathbb{E}_{x, i}[R(x+i) T_i] = \frac{1}{3} X^{-1}\sum_{m=1}^X w(m) R(m) + O(\eta) + o_{X; H}(1)$, while Cauchy--Schwarz and Lemma 3.3 give $|\mathbb{E}_{x, i}[R(x+i) T_i]|^2 = |\mathbb{E}_{x, i}[M_i T_i]|^2 \le \mathbb{E}_i\mathbb{E}|M_i|^2 \le 4 H(Z_{\mathrm{meta}})/H + o_{X; H}(1) \to 0$ as $X \to \infty$, then $H \to \infty$, then $\eta \downarrow 0$.

Assume now $s \ge 1$. Fix $\eta > 0$ and $\xi \in (0, \frac{1}{8s+1})$, and choose a large parameter $u > 0$ with divisor family $\mathcal{D} \subset [Q, 2Q)$, $\mu = \sum_{d \in \mathcal{D}} 1/d$, $U = \exp((1-\xi)u^2)$, and $V = \exp((1+\xi)u^2)$ as in Theorem 2.3(5). Write
\begin{equation}
  C_X := \frac{1}{X} \sum_{m=1}^X w(m) R(m) \prod_{j=1}^s F_j(y_j(m)).
\end{equation}

First replace $w(m)$ by $w'(m) := w(m) \mathbf{1}_{m \notin \mathcal{E}_{\mathrm{coll}}(S)}$ and put
\[
  C_X' := \frac{1}{X} \sum_{m=1}^X w'(m) R(m) \prod_{j=1}^s F_j(y_j(m)),
\]
which satisfies $|C_X' - C_X| \le \varepsilon_{\mathrm{coll}}(u) + o_{X; u}(1)$ before any sampling or Cauchy--Schwarz step.

Let $x$ be uniform on $[1, 3QX] \cap \mathbb{Z}$ and $i$ be uniform on $\{0, \dots, H-1\}$, independently, and write $v = x + i$. For each $(i, d)$ with $d \in \mathcal{D}$, $d \mid v$, and $m = v/d \in [1, X]$, define the sample weight $A_{i, d}$ to be
\begin{equation}
  A_{i, d} := \widetilde{w}_{d, i}(x) \mathbf{1}_{m \notin \mathcal{E}_{\mathrm{coll}}(S)} \, \overline{\omega_R(d)} \prod_{j=1}^s \Bigl( \overline{\omega_j(d)} \, \pi_\eta\bigl(F_j(\ell_j(i, d))\bigr) \Bigr)
\end{equation}
whenever $W(v) \le V$ and $W(\ell_j(i, d)) \ge U$ for all $1 \le j \le s$, and $A_{i, d} := 0$ otherwise (including when $d \nmid v$ or $m \notin [1, X]$).

We compare $\mathbb{E}_{x, i}\bigl[ R(x+i) \mu^{-1} \sum_{d \in \mathcal{D}} A_{i, d} \bigr]$ to $C_X$. For each fixed $d \in \mathcal{D}$, changing variables $v = d m$ ($1 \le m \le X$) uses $R(d m) \overline{\omega_R(d)} = R(m)$ and $F_j(d y_j(m)) \overline{\omega_j(d)} = F_j(y_j(m))$ (by (3.2) for $X$ sufficiently large), and every $m \in [1, X]$ is hit with multiplicity $H$ across $x \in [1, 3QX]$ and $i \in [0, H)$ up to $O(H)$ boundary values of $m$ (since $d m \le 2Q X < 3QX - H$). Quantization incurs error at most $(s+1)\eta$. To bound the weight discarded by $W(v) > V$ or $W(\ell_j) < U$, let $E_d^{(0)} := \{m \bmod D_0 : W(d m) > V\}$ and $E_d^{(1)} := \{y \bmod D_0 : W(d y) < U\}$, with limiting densities $\delta_d^{(0)}, \delta_d^{(1)}$ in $\mathbb{Z}/D_0\mathbb{Z}$. By (2.7), $\mu^{-1}\sum_{d \in \mathcal{D}} d^{-1} (\delta_d^{(0)} + \delta_d^{(1)}) = o_u(1)$. Omitting the $O_{c_\rho, C}(1)$ initial indices $m$ for which $y_j(m) \le 0$ (costing $O(1/X)$), the map $m \mapsto y_j(m)$ has uniformly bounded preimage multiplicity $M_{c_\rho, C}$ (2.2) and positive range contained in $[1, C' X]$ ($C' = C_\rho + C + 2$), so for every fixed $d \in \mathcal{D}$,
\begin{equation}
\begin{aligned}
  \frac{1}{X} \#\bigl\{m \in [1, X] : y_j(m) > 0,\; W(d y_j(m)) < U\bigr\}
  &\le \frac{M_{c_\rho, C}}{X} \#\bigl\{y \in [1, C' X] : y \in E_d^{(1)}\bigr\} \\
  &\le M_{c_\rho, C} C' \delta_d^{(1)} + o_{X; u}(1).
\end{aligned}
\end{equation}

Averaging (3.17) against $1/(d\mu)$ over $d \in \mathcal{D}$ (and using the exact analogue for $W(d m) > V$) shows that the total discarded mass is $o_u(1) + o_{X; H, u}(1)$, requiring no equidistribution of $y_j(m) \bmod D_0$. Summing over $d \in \mathcal{D}$ yields
\begin{equation}
  \mathbb{E}_{x, i}\!\left[ R(x+i) \frac{1}{\mu} \sum_{d \in \mathcal{D}} A_{i, d} \right] = \frac{|\mathcal{D}|}{3 Q \mu} C_X' + O_s(\eta) + o_u(1) + o_{X; H, u}(1),
\end{equation}
where $|C_X' - C_X| \le \varepsilon_{\mathrm{coll}}(u) + o_{X; u}(1)$ and $\frac{|\mathcal{D}|}{3 Q \mu} \in \bigl[\frac{1}{3}, \frac{2}{3}\bigr]$ since $\mathcal{D} \subset [Q, 2Q)$.

Next, fix a coin probability $\theta \in (0, 1)$. For each site $j \in \{1, \dots, s\}$ and each relative offset $t \in [-C_1(H+Q), C_1(H+Q)] \cap \mathbb{Z}$ (from (3.10)), let $B_{j, t} \in \{0, 1\}$ be an independent Bernoulli($\theta$) random variable, independent of $x$. Let $\mathbf{B} = (B_{j, t})_{j, t}$ and $Z = (Z_{\mathrm{meta}}, \mathbf{B})$. Keeping $W$ strictly $D_0$-periodic on all of $\mathbb{Z}$ (and keeping $F_j(m) = 0$, hence $\pi_\eta(0)$, for nonpositive integers $m \le 0$, while omitting the finitely many indices with nonpositive $y_j(m)$ as in Section 2.1), define the message $Y$ to be the ordered list of rounded letters $\pi_\eta(F_j(\lfloor \rho_j x \rfloor + t))$ over all pairs $(j, t)$ satisfying both $B_{j, t} = 1$ and $W(\lfloor \rho_j x \rfloor + t) \ge U$. Because $W$ depends solely on the residue modulo $D_0$ (which divides $D_1$), Lemma 3.2(1) ensures that $Z$ determines the exact set of retained pairs $(j, t)$ and the ordering of $Y$. For each fixed $(j, t)$, as $x$ varies over $[1, 3QX]$, the integer $\lfloor \rho_j x \rfloor + t$ has uniformly bounded multiplicity $M_{c, C}$ and range $O(Q X)$, so Markov's inequality on $\mathbb{E}_{y \bmod D_0} W(y) = \mu$ gives
\begin{equation}
  \mathbb{P}_x\bigl(W(\lfloor \rho_j x \rfloor + t) \ge U\bigr) \ll_{c, C} \frac{\mu}{U} + o_{X; H, u}(1).
\end{equation}

Since there are $O_{s, C}(H + Q)$ pairs $(j, t)$ and each retained letter lies in an alphabet of size $K = K(\eta)$,
\begin{equation}
  H(Y \mid Z) \ll_{s, c, C} (H + Q) \theta \mu U^{-1} \log K + o_{X; H, u}(1).
\end{equation}

Finally, define the unbiased estimator
\begin{equation}
  T_i := \frac{1}{\mu \theta^s} \sum_{d \in \mathcal{D}} A_{i, d} \prod_{j=1}^s B_{j, \Delta_{j, d, i}(x)}.
\end{equation}

By Lemma 3.2(1), every term in (3.21) with $A_{i, d} \neq 0$ has $W(\ell_j(i, d)) \ge U$, so its rounded letter $\pi_\eta(F_j(\ell_j(i, d)))$ is recorded in $Y$ whenever $\prod_{j=1}^s B_{j, \Delta_{j, d, i}(x)} = 1$. Hence $T_i$ is $(Z, Y)$-measurable, and $\mathbb{E}[T_i \mid x] = \mu^{-1}\sum_{d \in \mathcal{D}} A_{i, d}$. For any fixed $(x, i)$ and any two distinct $d, d' \in \mathcal{D}$ with $A_{i, d} A_{i, d'} \neq 0$, Lemma 3.2(2) guarantees $\Delta_{j, d, i}(x) \neq \Delta_{j, d', i}(x)$ for every $j \in \{1, \dots, s\}$, so the two products of $s$ coins are completely disjoint and hence independent. Thus
\begin{equation}
\begin{aligned}
  \mathbb{E}\bigl[|T_i|^2 \mid x\bigr]
  &= \frac{1}{\mu^2}\!\left( \theta^{-s} \sum_{d \in \mathcal{D}} |A_{i, d}|^2 + \sum_{\substack{d, d' \in \mathcal{D} \\ d \neq d'}} A_{i, d} \overline{A_{i, d'}} \right) \\
  &\le \frac{1}{\mu^2} \mathbf{1}_{W(v) \le V}\bigl(\theta^{-s} W(v) + W(v)^2\bigr) \le \frac{\theta^{-s} + V}{\mu^2} W(v).
\end{aligned}
\end{equation}

Taking expectations over $x, i$ and using $\mathbb{E}_{x, i} W(x+i) = \mu + o_{X; H, u}(1)$ yields
\begin{equation}
  \mathbb{E}_{x, i, \mathbf{B}}\bigl[|T_i|^2\bigr] \le \frac{\theta^{-s} + V}{\mu} + o_{X; H, u}(1).
\end{equation}

Since $T_i$ is $(Z, Y)$-measurable and $M_i = \mathbb{E}[R(x+i) \mid Z, Y]$, Cauchy--Schwarz, Lemma 3.3, (3.20), and (3.23) yield
\[
  \left| \mathbb{E}_{x, i}\!\left[ R(x+i) \frac{1}{\mu}\sum_{d \in \mathcal{D}} A_{i, d} \right] \right|^2 = \left| \mathbb{E}_{i}\mathbb{E}[M_i T_i] \right|^2 \le \left( \mathbb{E}_i \mathbb{E}|M_i|^2 \right) \left( \mathbb{E}_i \mathbb{E}|T_i|^2 \right)
\]
\begin{equation}
  \ll_{s, c, C} \left( \frac{H(Z_{\mathrm{meta}})}{H} + \frac{H+Q}{H} \theta \mu U^{-1}\log K + o_{X; H, u}(1) \right) \left( \frac{\theta^{-s} + V}{\mu} + o_{X; H, u}(1) \right).
\end{equation}

Take $\limsup_{X \to \infty}$ first, then $\limsup_{H \to \infty}$ (using (3.6) and $(H+Q)/H \to 1$), so the right-hand side of (3.24) is bounded by $O_{s, c, C}\bigl(\theta(\theta^{-s} + V) U^{-1} \log K\bigr)$. Choosing $\theta := U^{-1/(2s)}$, we obtain
\begin{equation}
  \theta \theta^{-s} U^{-1} = U^{-(s+1)/(2s)} \to 0, \qquad \theta V U^{-1} = \exp\!\left( \left[ 2\xi - \frac{1 - \xi}{2s} \right] u^2 \right) \to 0 \qquad (u \to \infty),
\end{equation}
since $0 < \xi < \frac{1}{8s+1}$ implies $2\xi < \frac{1-\xi}{2s}$. Combining (3.18) and (3.24)--(3.25), letting $u \to \infty$ along a subsequence realizing $\liminf_{u \to \infty} \varepsilon_{\mathrm{coll}}(u)$, and finally letting $\eta \downarrow 0$ completes the proof of (3.7)--(3.8). $\square$

\subsection{Inverse-Branch Reduction for Floor Distinguished Sites}

To apply Proposition 3.1 when the distinguished site is itself a perturbed Beatty sequence $m = \tilde{b}_0(n) = \lfloor \alpha_0 n + \beta_0 \rfloor + e_0(n)$ ($\alpha_0 \in [c, C]$, $|\beta_0|, |e_0| \le C$), we invert $n$ as a function of $m$. Every $n$ with $\tilde{b}_0(n) = m$ satisfies $|\alpha_0 n + \beta_0 - (m - e_0(n))| \le 1$, so $n = \lfloor m / \alpha_0 \rfloor + c_\nu$ for one of finitely many integer shifts $c_\nu \in \mathbb{Z} \cap [-C_2, C_2]$ with $C_2 := 1 + \lceil (2C + 1)/c \rceil$. Summing over these $2 C_2 + 1$ branches replaces the sum over $n \in I \subseteq [1, 2X]$ by a finite sum of sums over $m \in [1, C_3 X]$ (with $C_3 := 2C + 3$, discarding the finitely many nonpositive arguments) with branch indicator $\mathbf{1}_{\tilde{b}_0(\lfloor m/\alpha_0 \rfloor + c_\nu) = m}$ and range indicator $\mathbf{1}_{\lfloor m/\alpha_0 \rfloor + c_\nu \in I}$ absorbed into the weight $w_\nu(m)$, while every other site becomes
\begin{equation}
  \tilde{b}_j\!\left(\lfloor m/\alpha_0 \rfloor + c_\nu\right) = \lfloor \rho_j m \rfloor + \tilde{e}_{j, \nu}(m), \qquad \rho_j := \frac{\alpha_j}{\alpha_0},
\end{equation}
where the induced perturbation $\tilde{e}_{j, \nu}(m) := \lfloor \alpha_j(\lfloor m/\alpha_0 \rfloor + c_\nu) + \beta_j \rfloor - \lfloor \rho_j m \rfloor + e_j(\lfloor m/\alpha_0 \rfloor + c_\nu)$ is uniformly bounded in terms of $c, C$.

\subsection{Collision Exclusion at Fixed Slopes and Compact Irrational Families}

For fixed slopes $\rho_1, \dots, \rho_s > 0$ (or moving slopes in a compact set whose limit points are irrational), we verify $\varepsilon_{\mathrm{coll}}(u) \to 0$ directly.

\begin{lemma}[{Fixed-Slope and Compact-Irrational Collision Bound}]
Assume $w(m) = 0$ whenever $y_j(m) = \rho_j m$ for some $j \in \{1, \dots, s\}$.
\begin{enumerate}
\item If $\rho_j = a/b \in \mathbb{Q}_{>0}$ ($\gcd(a, b) = 1$) is fixed and $u$ is large enough that $\exp(e^u) > (C + 1)b$, then no prime $p \in S$ divides both $m$ and $y_j(m)$ on the support of $w$.
\item If $\rho_j \in [c, C]$ varies with $X$ such that every limit point of $\rho_j$ as $X \to \infty$ is irrational, then $\limsup_{X \to \infty} X^{-1}\#\{m \in [1, X] : \exists\, p \in S,\, p \mid m \text{ and } p \mid y_j(m)\} \le \sum_{p \in S} 2(C+1)/p^2 \ll_C \exp(-e^u) = o_u(1)$.

\end{enumerate}
\end{lemma}

\begin{proof}
(1) On the support of $w$, $y_j(m) \neq \frac{a}{b} m$, so $b y_j(m) - a m$ is a nonzero integer of absolute value at most $b(C + 1)$. If $p \mid m$ and $p \mid y_j(m)$, then $p \mid (b y_j(m) - a m)$, forcing $p \le b(C+1)$, impossible for $p \in S$.

(2) Fix a single prime $p \in S$. If $p \mid m$ and $p \mid y_j(m)$, write $m = p r$ ($1 \le r \le X/p$) and $y_j(m) = p q$. Then $|p q - \rho_j p r| = |y_j(m) - \rho_j m| \le C + 1$, so $\|\rho_j r\| \le (C + 1)/p$. Passing to any subsequence along which $\rho_j \to \rho^* \in \mathbb{R}\setminus\mathbb{Q}$, for every fixed nonzero integer $k \neq 0$, the geometric sum $N^{-1}\sum_{r \le N} e(k \rho_j r)$ has denominator $|1 - e(k \rho_j)|$ bounded away from zero, so Weyl's criterion holds uniformly along the subsequence and the limiting density of $r \le X/p$ with $\|\rho_j r\| \le (C+1)/p$ is at most $2(C+1)/p$. Multiplying by the density $1/p$ of multiples of $p$ and summing over the finite set $S$ gives $\le \sum_{p \in S} 2(C+1)/p^2 \ll_C \exp(-e^u)$.
\end{proof}

\subsection{Entropy Budget for Floor Carries, Empirical-Measure Determinism, and Moving Orbits}

We now verify the sublinear metadata entropy hypothesis (3.6) across all deterministic regimes required by Theorems 1.1--1.4.

\begin{lemma}[{Metadata Entropy Budget}]
Fix $u > 0$ and $\eta > 0$. The floor-carry patterns, range cuts, and modular residues in $Z_{\mathrm{meta}}(x; u, H, \eta)$ contribute at most $O_{s, u}(\log(2H))$ nats uniformly over all slopes $\alpha_j \in [c, C]$ and offsets $|\beta_j| \le C$. Moreover, (3.6) holds under each of the following hypotheses on the joint sequence $z(n) = (w(n), e_0(n), \dots, e_s(n))$:
\begin{enumerate}
\item (Empirical-measure determinism.) $z(n)$ is fixed and empirical-measure deterministic.
\item (Uniform zero-topological-entropy orbits and $o(X)$ interval concatenations.) $(K, T)$ is a compact metric system of zero topological entropy, $g \in C(K)$ with $\|g\|_\infty \le 1$, $E_j : K \to \mathbb{Z} \cap [-C, C]$ are finite-valued continuous functions on $K$, and $[1, C_3 X]$ is partitioned into $o(X)$ consecutive intervals $I_\gamma$ on each of which $w(n) = \zeta_\gamma g(T^{n - \min I_\gamma} x_\gamma)$ and $e_j(n) = E_j(T^{n - \min I_\gamma} x_\gamma)$ with arbitrary phases $\zeta_\gamma \in S^1$ and starting points $x_\gamma \in K$ (varying arbitrarily with $X$).
\item ($X$-varying periodic-and-cell weights of fixed modulus and cell family.) $e_j \equiv 0$ and $w = w_X : \mathbb{Z} \to \mathbb{D}$ depends solely on $n \bmod M$, $b_j(n) \bmod M$, and membership of finitely many fixed-slope fractional coordinates in a fixed finite polyhedral cell family (with the complex values assigned to the finitely many residue-and-cell classes allowed to vary arbitrarily with $X$ in $\mathbb{D}$).

\end{enumerate}
\end{lemma}

\begin{proof}
First consider the modular residues, range cuts, and floor carries at fixed $u$. The residues $x \bmod D_1$, $\lfloor \rho_j x \rfloor \bmod D_1$, and $x \bmod d$ ($d \in \mathcal{D}$) take $O_{s, u}(1)$ values. Each range-cut indicator for $m = (x+i)/d \in [1, X]$ has at most $(H+2)^2$ possibilities, costing $O_u(\log(2H))$ nats. For the floor carries of $\Delta_{j, d, i}(x) = d \lfloor \rho_j m \rfloor - \lfloor \rho_j x \rfloor + d e_j(m)$ (and similarly after the inverse branch (3.26)): write $m = \lfloor x/d \rfloor + r$ with $0 \le r \le H/d + 1$, and observe that the sequence of differences $\lfloor \rho_j(\lfloor x/d \rfloor + r) \rfloor - \lfloor \rho_j \lfloor x/d \rfloor \rfloor$ ($0 \le r \le H/d+1$) is completely determined by which of the at most $H/d + 2$ intervals cut by the points $\{-r \rho_j \bmod 1\}$ contains $\{\rho_j \lfloor x/d \rfloor\}$, while $d \lfloor \rho_j \lfloor x/d \rfloor \rfloor - \lfloor \rho_j x \rfloor$ lies in a bounded interval of length $O_{C}(Q)$ (costing $O_u(1)$ nats). In the inverse-branch form (3.26), the additional carries of $\lfloor m/\alpha_0 \rfloor$ and $\lfloor \alpha_j(\lfloor m/\alpha_0 \rfloor + c_\nu) + \beta_j \rfloor$ are likewise determined by $O(H)$ affine hyperplane cuts in the initial fractional coordinates $(\{ \lfloor x/d \rfloor / \alpha_0 \}, \{ \alpha_j \lfloor \lfloor x/d \rfloor / \alpha_0 \rfloor + \beta_j \})$, giving $O_{s, u}(H^{O(s)})$ patterns and hence $O_{s, u}(\log(2H))$ nats uniformly in all slopes and offsets in $[c, C] \times [-C, C]$.

Now consider the contribution of the $z$-words needed to reconstruct the finite-alphabet weight approximants $\widetilde{w}_{d, i}(x)$ and perturbations $e_j(m)$ over all $d \in \mathcal{D}$ and inverse branches $\nu$. All required input indices $n$ lie inside $O_u(1)$ blocks of length $L_H = C_u H + O_u(1)$ starting at indices of the form $J(x) = \lfloor \lfloor x/d \rfloor / \alpha_0 \rfloor + c$ (or $\lfloor x/d \rfloor$ when unbranched), each of which lies in $[1, C'_u X]$ (outside $O_u(1)$ initial values) and has uniformly bounded preimage multiplicity $C''_u$ as $x$ varies uniformly in $[1, 3QX]$. For any block $B_H(J(x))$ that exits $[1, C_3 X]$, record the at most two padding-cut positions inside $[0, L_H]$ separately at cost $O_u(\log(2H))$ nats (assigning fixed constant values outside $[1, C_3 X]$), so that the entropy comparison below applies strictly to genuine unpadded empirical blocks inside $[1, C'_u X]$. By entropy subadditivity, it suffices to show that each individual genuine $z$-block $B_H(J(x))$ admits a finite-alphabet approximation with uniform error $\le \eta$ on $w$, exact agreement on $e_j$, and entropy $o_{H; u, \eta}(H)$ after sending $X \to \infty$.

In case (1), let $\mathcal{M}_{\mathrm{emp}}(z)$ denote the compact (in the weak-$*$ topology) set of all weak limit points of the prefix empirical shift measures $N^{-1}\sum_{n=1}^N \delta_{T^n z}$ on $\mathcal{A}^{\mathbb{N}}$. Fix any target rate $\varepsilon > 0$. By hypothesis, every $\nu \in \mathcal{M}_{\mathrm{emp}}(z)$ has Kolmogorov--Sinai entropy zero. Hence each $\nu \in \mathcal{M}_{\mathrm{emp}}(z)$ admits a finite measurable partition $\mathcal{P}_\nu$ of the compact alphabet $\mathcal{A}$ separating the finitely many integer perturbation values exactly, resolving $w$ to diameter at most $\eta$ (with one fixed representative in $\mathbb{D}$ per atom), and having $\nu$-null single-coordinate boundary, together with a fixed block length $\ell_\nu \ge 1$ such that $H_\nu(\mathcal{P}_\nu^{\vee \ell_\nu}) < \varepsilon \ell_\nu$. Because $\partial \mathcal{P}_\nu$ is $\nu$-null, this strict inequality persists on a weak-* open neighborhood $\mathcal{U}_\nu$ of $\nu$. By compactness of $\mathcal{M}_{\mathrm{emp}}(z)$, finitely many pairs $(\mathcal{P}_a, \ell_a)$ ($1 \le a \le r_\varepsilon$) cover $\mathcal{M}_{\mathrm{emp}}(z)$, and therefore cover all empirical shift measures $\mu_{\lceil C'_u X \rceil}$ for all sufficiently large $X$. For each sufficiently large $X$, pick an index $a = a(X) \in \{1, \dots, r_\varepsilon\}$ such that the $\mathcal{P}_a$-coded $\ell_a$-block entropy under the uniform prefix distribution $Q_X$ on $[1, \lceil C'_u X \rceil]$ satisfies $H_{Q_X}(\mathcal{P}_a^{\vee \ell_a}) < \varepsilon \ell_a$. Covering a block of length $L_H$ by $\lfloor L_H / \ell_a \rfloor$ consecutive $\ell_a$-blocks plus a remainder of length $< \ell_a$ (noting that shifting the uniform prefix start by at most $L_H$ alters each $\ell_a$-block law by $O_{H, u}(1/X)$ in total variation), subadditivity yields $H_{Q_X}(\mathcal{P}_a^{\vee L_H}) \le \varepsilon L_H + O_{\varepsilon, u}(1) + o_{X; H, u}(1)$. Letting $P_X$ be the distribution of the genuine unpadded $\mathcal{P}_a$-coded block $B_H(J(x))$ (setting a fixed valid atom on the $O_u(1)$ nonpositive starts at cost $o_X(1)$), bounded multiplicity gives $P_X \le C'''_u Q_X$ pointwise, and for any two discrete distributions $P \le C Q$ on a finite alphabet, Gibbs' inequality $\sum P \log(P/Q) \ge 0$ and $\log(1/Q) \ge 0$ give
\begin{equation}
  H(P) = \sum P \log(1/P) \le \sum P \log(1/Q) \le C \sum Q \log(1/Q) = C H(Q).
\end{equation}

Thus $\limsup_{X \to \infty} H(P_X) \le C'''_u (\varepsilon L_H + O_{\varepsilon, u}(1))$, and choosing the minimum-entropy admissible description at each $(H, X)$ (letting $\varepsilon \downarrow 0$ after $H \to \infty$) establishes (3.6).

In case (2), by uniform continuity of $g$ and zero topological entropy of $(K, T)$, for every fixed $H$ and $\eta$ there exists a finite spanning set $\mathcal{F}_{H, \eta} \subset K$ of cardinality $\exp(o_{H; u, \eta}(H))$ such that every $z_0 \in K$ admits $y \in \mathcal{F}_{H, \eta}$ with $\max_{0 \le t < L_H} |g(T^t z_0) - g(T^t y)| \le \eta/2$ (and exact agreement $E_j(T^t z_0) = E_j(T^t y)$ on the finitely many locally constant integer perturbations). Whenever the block $[J(x), J(x) + L_H)$ lies entirely outside $[1, C_3 X]$ (where $w$ and $e_j$ are extended by fixed constants), encode it by a single fixed dummy code at cost $O(1)$ nats. Because there are $o(X)$ interval cuts in $[1, C_3 X]$ and $J(x)$ has bounded multiplicity, the event $E_{\mathrm{cut}}$ that $[J(x), J(x) + L_H)$ straddles an interval cut or an endpoint of $[1, C_3 X]$ has probability $p_X = o_{X; H, u}(1)$. On the remaining event where $[J(x), J(x) + L_H)$ lies completely inside a single interval $I_\gamma \subseteq [1, C_3 X]$, choose $y \in \mathcal{F}_{H, \eta}$ approximating the shifted block-start point $z_0 := T^{J(x) - \min I_\gamma} x_\gamma \in K$ over times $0 \le t < L_H$, and encode the spanning index $y \in \mathcal{F}_{H, \eta}$ together with an $\eta/2$-quantized phase $\widetilde{\zeta}_\gamma$. For every $n \in [J(x), J(x) + L_H)$, since $0 \le n - J(x) < L_H$, decoding $\widetilde{w}_{d, i}(x) := \widetilde{\zeta}_\gamma g(T^{n - J(x)} y)$ and $e_j(n) = E_j(T^{n - J(x)} y)$ achieves uniform pointwise error $\le \eta$ on $w$ and exact reconstruction of $e_j$ at cost $o_{H; u, \eta}(H) + O(\log(1/\eta))$ nats. On $E_{\mathrm{cut}}$, send an $\eta$-rounded word of the entire block directly (costing $O(L_H \log K(\eta))$ nats with probability $p_X$). By the grouping property of entropy, the expected entropy is at most $h_2(p_X) + o_{H; u, \eta}(H) + O_\eta(1) + p_X O(L_H \log K(\eta))$, whose $\limsup_{X \to \infty}$ divided by $H$ vanishes as $H \to \infty$.

In case (3), the initial residues of $J(x)$ and $b_j(J(x))$ modulo $M$ together with the floor carries and the $O(H)$ affine cell-boundary cuts in the finitely many fixed-slope initial fractional coordinates determine the residue-and-cell class of every $n \in [J(x), J(x) + L_H)$ at total cost $O_{M, \mathrm{cells}, u}(\log(2H))$ nats. Rounding the $X$-dependent complex value of $w_X$ on each of the finitely many residue-and-cell classes to the $\eta$-net $\mathcal{N}_\eta$ requires only an additional $O_{M, \mathrm{cells}}(\log K(\eta)) = O(1)$ nats independent of $H$, again giving (3.6).
\end{proof}

\begin{proposition}[{Reduction of Moving-Orbit Short-Interval Sums to Concatenated Weights}]
Let $A : \mathbb{N} \to \mathbb{D}$ be a sequence (possibly varying with $X$, held fixed across all blocks at each scale $X$) such that $Y^{-1}\sum_{n \le Y} w(n) A(n) = o(1)$ for $Y \in \{X, 2X\}$ and every concatenated moving-orbit weight $w$ of the form in Lemma 3.5(2) (with $o(Y)$ intervals). Then (1.8) holds for every partition $\mathcal{I}$ of $[1, X]$ into $o(X)$ consecutive intervals, and (1.9) holds for every sequence of lengths $L = L(X) \to \infty$ with $L \le X$.

\end{proposition}

\begin{proof}
Given a partition $\mathcal{I}$ of $[1, X]$ into $o(X)$ intervals, for each $I \in \mathcal{I}$ choose $x_I \in K$ (by compactness of $K$) and a phase $\zeta_I \in S^1$ such that $\zeta_I \sum_{n \in I} A(n) g(T^{n - \min I} x_I) = \sup_{x \in K} |\sum_{n \in I} A(n) g(T^{n - \min I} x)|$. Defining $w(n) = \zeta_I g(T^{n - \min I} x_I)$ on $I$ yields a valid concatenated weight in Lemma 3.5(2), so $\sum_{I \in \mathcal{I}} \sup_{x \in K} |\sum_{n \in I} A(n) g(T^{n - \min I} x)| = \sum_{n \le X} w(n) A(n) = o(X)$, proving (1.8) (and identically on $[1, 2X]$).

For the overlapping short-interval average (1.9), keep the actual sequence $A(n)$ through $n \le 2X$ without zero padding. For each residue class $r \in \{1, \dots, L\}$, set $Q_r := \lfloor (X - r)/L \rfloor$ (empty sum if $r > X$) and form the pairwise disjoint intervals $I_{r, q} = [r + qL, r + (q+1)L)$ for $0 \le q \le Q_r$, together with the initial block $[1, r)$ and the final block $[r + (Q_r + 1)L, 2X]$ (all lying inside $[1, 2X]$ since $r + (Q_r + 1)L \le X + L \le 2X$). These partition $[1, 2X]$ into at most $X/L + 3 = o(X)$ consecutive intervals. Applying (1.8) on $[1, 2X]$ uniformly across all $r \in \{1, \dots, L\}$ (if the maximum over $r$ did not vanish along a sequence $X \to \infty$, choosing the maximizing class $r^*(X)$ at each $X$ would contradict (1.8) at scale $2X$) yields
\[
  \frac{1}{X} \sum_{m=1}^{\lfloor X \rfloor} \sup_{x \in K} \left| \frac{1}{L} \sum_{h=0}^{L-1} A(m+h) g(T^h x) \right| = \frac{1}{L} \sum_{r=1}^L \frac{1}{X} \sum_{q=0}^{Q_r} \sup_{x \in K} \left| \sum_{n \in I_{r, q}} A(n) g(T^{n - \min I_{r, q}} x) \right| = o(1). \qedhere
\]
\end{proof}

\section{Moving Slopes and the Joint Sign Law}

The obstruction to independent signs is visible in the integers being sampled. For example, if two arguments are $2m$ and $3m$, their Liouville signs agree for every $m$. Even when such identities change with $n$, we can recover the joint distribution by retaining only ratios of small height. The proof uses the same spacing estimate twice, first to compare different height cutoffs and then to separate the letters used by the sampler (Figure~\ref{fig:farey-components} illustrates the resulting collision landscape and connected-component sign model).

\subsection{A Spacing Estimate}

Throughout this section let $I$ be any interval in $[X,2X]$. Write $b_j(n)=\lfloor\alpha_j n+\beta_j\rfloor+e_j(n)$, where $0<c\le\alpha_j\le C$, $\lvert\beta_j\rvert\le C$ and the integer errors satisfy $\lvert e_j(n)\rvert\le C$. All these data may depend on $X$. Implicit constants in the geometric estimates may depend on $c,C,k$. For sufficiently large $X$,
\begin{equation}
  b_j(n)\asymp X,\qquad
 \sup_{m\in\mathbb N}\#\{n\in I\cap\mathbb Z:b_j(n)=m\}\ll 1 .
\end{equation}

Indeed, every preimage lies in an interval of bounded length about $m/\alpha_j$. No entropy hypothesis is needed for (4.1) or the next lemma.

\begin{lemma}[{intermediate heights and common primes}]
For positive integers $a,b$ write
\begin{equation}
  h(a/b)=\frac{\max(a,b)}{\gcd(a,b)} .
\end{equation}

For $i\ne j$ and $1\le M\le D$ one has
\begin{equation}
  \frac1X\#\{n\in I\cap\mathbb Z:M<h(b_i(n)/b_j(n))\le D\}
 \ll \frac1M+\frac D X .
\end{equation}

In particular, for $P\ge2$,
\begin{equation}
  \frac1X\#\{n\in I\cap\mathbb Z:h(b_i(n)/b_j(n))>M,\
        p\mid\gcd(b_i(n),b_j(n))\text{ for some prime }p\ge P\}
 \ll \frac1M+\frac1P .
\end{equation}

\end{lemma}

\begin{proof}
Every observed ratio in lowest terms $a/b$ satisfies
\begin{equation}
  \left\lvert\frac ab-\frac{\alpha_i}{\alpha_j}\right\rvert\ll X^{-1}.
 \quad
 \text{If }L<h(a/b)\le 2L,\quad a\asymp b\asymp L .
\end{equation}

Two different reduced fractions in this range differ by at least $1/(4L^2)$, by taking their cross difference. There are $O(1+L^2/X)$ choices. For a single choice, $b_j(n)$ must be a multiple of $b$ of size $O(X)$. By (4.1) this accounts for $O(X/L)$ integers $n$. Consequently the normalized count in the range is
\begin{equation}
  \ll (1+L^2/X)L^{-1}=L^{-1}+L/X .
\end{equation}

Sum over $L=M,2M,4M,\ldots$ with $L<D$. A common prime at least $P$ forces height at most $C_1X/P$ by (4.1), for a fixed $C_1$. Apply (4.3) with this upper endpoint, taking the count to be zero if the endpoint is at most $M$. This proves (4.4).
\end{proof}

\subsection{Recording the Ratios}

Extend $\lambda$ to positive rationals by $\lambda(a/b)=\lambda(a)\lambda(b)$. Complete multiplicativity and $\lambda(d)^2=1$ make this well defined. On vertices $1,\ldots,k$ draw the labelled graph
\begin{equation}
  G_M(n):\qquad i\sim j\quad\Longleftrightarrow\quad
 i\ne j,\quad h(b_i(n)/b_j(n))\le M ,
 \qquad \text{label from }j\text{ to }i=b_i(n)/b_j(n).
\end{equation}

Write $\pi_M(n)$ for the partition into connected components. Choose the least index $r(B)$ in each component $B$. Given the graph, assign independent fair signs $\sigma_B$ to the components and put
\begin{equation}
  Z_{j,M}(n)=\sigma_B\lambda\left(\frac{b_j(n)}{b_{r(B)}(n)}\right)
 \quad(j\in B),\qquad
 Z_M(n)=(Z_{1,M}(n),\ldots,Z_{k,M}(n)).
\end{equation}

This is $\Sigma^{(M)}(n)$ from (1.10). The ratio is the product of labels along any path from $r(B)$ to $j$. Thus (4.8) uses just the displayed graph, including when two vertices in the same component have no direct edge. Write $\mathbb E_\sigma$ for this finite probability average.

For $J\subseteq\{1,\ldots,k\}$ set $W_J(z)=\prod_{j\in J}z_j$. For a partition $\pi$ let $\mathcal O_J(\pi)$ denote its blocks meeting $J$ in an odd number of vertices. Put
\begin{equation}
  A_{\pi,J,M}(n)=\mathbf 1_{\{\pi_M(n)=\pi\}}
 \prod_{B\in\pi}\prod_{j\in B\cap J}
      \lambda\left(\frac{b_j(n)}{b_{r(B)}(n)}\right).
\end{equation}

On the event $\pi_M(n)=\pi$, the actual product is
$A_{\pi,J,M}(n)\prod_{B\in\mathcal O_J(\pi)}\lambda(b_{r(B)}(n))$.
The predicted product has the same expression with $\sigma_B$ at the roots. Hence, with $\boldsymbol\lambda(n)=(\lambda(b_j(n)))_{j=1}^k$,
\begin{equation}
  W_J(\boldsymbol\lambda(n))-\mathbb E_\sigma W_J(Z_M(n))
 =\sum_{\pi:\,\mathcal O_J(\pi)\ne\varnothing}
    A_{\pi,J,M}(n)\prod_{B\in\mathcal O_J(\pi)}\lambda(b_{r(B)}(n)).
\end{equation}

The number of summands depends only on $k$, even when $M$ is large.

\begin{lemma}[{graph information and sampling}]
Assume the deterministic hypotheses of Theorem 1.3 on the perturbations and the test $w$, normalized by $\lvert w\rvert\le1$. For fixed integer $M\ge1$, the graph word of length $H$ costs at most $O_{k,M,c,C}(\log(2H))$ nats beyond the perturbation words. If $\mathcal O_J(\pi)\ne\varnothing$, then
\begin{equation}
  \limsup_{X\to\infty}
 \left\lvert\frac1X\sum_{n\in I\cap\mathbb Z}
    w(n) A_{\pi,J,M}(n)
    \prod_{B\in\mathcal O_J(\pi)}\lambda(b_{r(B)}(n))\right\rvert
 \ll_{k,c,C} M^{-1}.
\end{equation}

The bound holds for arbitrary sequences of the allowed moving parameters and intervals. The constant after taking the limit is independent of $M$.

\end{lemma}

\begin{proof}
On a block starting at $t$ write $a_j(t)=\lfloor\alpha_j t+\beta_j\rfloor$. The word of increments $a_j(t+h)-a_j(t)$, $0\le h<H$, is determined by the position of $\{\alpha_j t+\beta_j\}$ among at most $H$ cuts, since each increment is $\lfloor\alpha_j h+\{\alpha_j t+\beta_j\}\rfloor$. For each of the finitely many possible reduced labels $a/b$ at height at most $M$ test the equality
\begin{equation}
  b\,b_i(t+h)=a\,b_j(t+h).
 \quad
 \text{Record } b\,a_i(t)-a\,a_j(t)
 \text{ if its modulus is at most }C_2M(H+1).
\end{equation}

Otherwise record a single overflow symbol. Taking $C_2$ sufficiently large in terms of $C$ makes the equality impossible in the latter case, because the increments and perturbations together have modulus $O_C(H+1)$. Thus each record admits $O_{M,C}(H+1)$ values. The records, carries and perturbation words give every edge and its label, hence also (4.9). This proves the asserted cost. In particular no sum over possible labelled graphs is required in (4.11).

Here are the details of the change to the sampling argument of \S 3. Choose one root $r$ from the odd blocks and set $m=b_r(n)$. Split into the bounded number of branches
\begin{equation}
  n=\lfloor m/\alpha_r\rfloor+l,\qquad
 \lvert l\rvert\le C_3,\qquad
 y_j(m)=b_j(n)=(\alpha_j/\alpha_r)m+O_{c,C}(1)
\end{equation}
for the other odd roots $j$. Require $n\in I$ and $b_r(n)=m$ in the branch weight. At the distinguished coordinate all nonempty distinct-shift sign moments vanish by \cite[Theorem 1]{Voj26} applied to translates. Dilation by each fixed positive integer $d$ multiplies each letter by $\lambda(d)$. These assertions are independent of the moving parameters. If there are no other odd roots, the single-site entropy estimate of \S 3 gives a limit of zero, since the branch weight includes only deterministic data and (4.12).

Otherwise write $s$ for the number of other odd roots. Use the divisor family $\mathcal D\subset[Q,2Q)$ and prime set $S$ of \S 3. Write $P=\min S$, $\mu_{\mathcal D}=\sum_{d\in\mathcal D}1/d$, and $W(v)=\sum_{d\in\mathcal D}\mathbf 1_{\{d\mid v\}}$. The possible readings for a representation $v=dm$ have addresses
\begin{equation}
  \ell_j=d y_j(m)=(\alpha_j/\alpha_r)v+O_{c,C}(Q).
\end{equation}

On the support of (4.9) these roots lie in different connected components from $r$, so $h(b_j(n)/b_r(n))>M$. Exclude every entry for which some $p\in S$ divides both $m$ and an associated $y_j(m)$. Lemma 4.1 bounds the number of excluded original inputs by $O_{k,c,C}(X/M+X/P)$.

Crucially, this is an error in the first moment, at the change of variables in \cite[(2.7)]{Pou26a}. Indeed, for $x$ uniform in an interval of integers from 1 to $\lfloor TQX\rfloor$ with a fixed sufficiently large $T=T(c,C)$ and $v=x+i$, each excluded $m$ costs at most one entry for each $d$ at fixed $i$. After the change of variables the coefficient of the original normalized sum and the absolute cost of those entries satisfy
\begin{equation}
  \frac{\#\mathcal D}{TQ\mu_{\mathcal D}}\in[1/T,2/T],
 \qquad
 \frac{\#\mathcal D}{TQX\mu_{\mathcal D}}\,
 O_{k,c,C}(X/M+X/P)
 \ll_{k,c,C}M^{-1}+P^{-1}.
\end{equation}

Integer endpoints give $o(1)$ at fixed sampling parameters and word length. This bound precedes Cauchy--Schwarz, so it is never multiplied by the second moment of the estimator. If two different divisors $d,d'$ at $v$ used the same address for a given $j$, a prime of $d'$ outside $d$ would divide both $m=v/d$ and $y_j(m)=\ell_j/d$. Such a prime exists since the divisors are squarefree with the same number of prime factors. This contradicts retention. Coins for different $j$ are separate.

For clarity, all remaining estimates are uniform in the moving slopes. The addresses relative to $\lfloor(\alpha_j/\alpha_r)x\rfloor$ occupy $O_{c,C}(H+Q)$ places by (4.14), and these origins have bounded multiplicity. The two divisor-count cutoffs of \S 3 cost $o(1)$ as the divisor parameter grows by (4.1), since $m$ and each $y_j$ have bounded preimages and ranges $O(X)$. For the divisibility tests one records $x$ and the address origins modulo $\prod_{p\in S}p^2$, which suffices also after dividing by the squarefree $d$. On each branch, for each fixed $d$, the original indices read lie in a block of length $O_{c,C}(H+1)$ with starting index of bounded multiplicity for fixed $d$. Lemmas 3.2 and 3.5 therefore apply to the perturbations and test, with the extra logarithmic cost (4.12) at fixed $M,d$. When a branch is invalid we use zero weight and retain the same bounded floor carries by extending errors arbitrarily with a fixed value outside the positive range. The finitely many small nonpositive arguments can be discarded. The initial fractional coordinates needed for (4.13) and (4.14) are coded by the finitely many carry patterns in Lemma 3.5 (with full measurability from Lemma 3.2). All these estimates hold along an arbitrary sequence of parameters. In particular they require no common equidistribution rate for irrational rotations.

Thus the entropy and second moment bounds of \S 3 apply unchanged to the retained entries. More explicitly, writing $U,V$ for the divisor-count bounds and $\theta$ for the coin probability, the product of the two bounds for the squared retained mean, up to constants and errors vanishing first in $X$ and then in $H$, is
\begin{equation}
  O_{k,c,C}\left(
  \frac{\theta\mu_{\mathcal D}}{U}
  \frac{\theta^{-s}+V}{\mu_{\mathcal D}}\right)
 = O_{k,c,C}\left(\frac{\theta(\theta^{-s}+V)}{U}\right).
\end{equation}

The letters here are signs, so we store them exactly using an alphabet of size two. Excluded entries receive exactly zero weight. Keep the accuracy of the test fixed, then take $X$ and $H$ to infinity in that order at fixed divisor parameter and $M$. With $\theta=U^{-1/(2s)}$ the expression (4.16) tends to zero as the divisor parameter grows, and $P$ tends to infinity. Finally send the test error to zero. Only the $O_{k,c,C}(1/M)$ part of (4.15) remains. This proves Lemma 4.2.
\end{proof}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figs/fig2_farey_collision_and_components.pdf}
  \caption{Prime-collision landscape and conditional fair-sign model for moving Beatty slopes (Lemma~4.1 and Theorem~1.3). \textbf{(a)}~Empirical density at $X = 10^4$ that some prime $p \in S := \{7, 11, 13, 17, 19\}$ divides both $m$ and $\lfloor \rho m \rfloor$ across $\rho \in [0.5, 2.5]$, showing sharp resonance spikes at low-height rationals ($\rho = 2/3, 1, 4/3, 3/2, 2$) alongside the fixed-irrational limiting benchmark $1 - \prod_{p \in S}(1 - 1/p^2) \approx 4.03\%$ (note that finite-$X$ dips below $4.03\%$ near rational slopes reflect why Lemma~4.1 gives an upper bound rather than a lower floor). \textbf{(b)}~For $k = 4$ moving sites and any cutoff $D_X \to \infty$ with $D_X = o(X)$, the conditional model entropy $H(\Sigma^{(D_X)} \mid G_{n, D_X}) = c(G_{n, D_X})\ln 2$ and support size $2^{c(G_{n, D_X})}$ (conditioned on $G_{n, D_X}$ and its edge ratios) as the number of connected components $c$ decreases from $4$ (no edges, all observed heights $> D_X$) to $1$.}
  \label{fig:farey-components}
\end{figure}

\subsection{Proof of Theorem 1.3}

Fix a function $F$ on the sign cube with $\lVert F\rVert_\infty\le1$. The monomials $W_J$ are its Fourier basis under uniform probability, and each coefficient has modulus at most one. From (4.10) and Lemma 4.2,
\begin{equation}
  \limsup_{X\to\infty}
 \left\lvert\frac1X\sum_{n\in I\cap\mathbb Z} w(n)
 \big(F(\boldsymbol\lambda(n))-\mathbb E_\sigma F(Z_M(n))\big)
 \right\rvert\ll_{k,c,C} M^{-1}.
\end{equation}

For $D\ge M$, if the two labelled graphs agree then the two conditional predictions agree. By (4.3) and a union bound over pairs,
\begin{equation}
  \frac1X\sum_{n\in I\cap\mathbb Z}
 \left\lvert\mathbb E_\sigma F(Z_D(n))-\mathbb E_\sigma F(Z_M(n))\right\rvert
 \ll_{k,c,C} M^{-1}+D/X .
\end{equation}

Taking $D=D_X\to\infty$ with $D_X=o(X)$, then letting $M\to\infty$ in the upper limit, proves
\begin{equation}
  \frac1X\sum_{n\in I\cap\mathbb Z} w(n) F(\boldsymbol\lambda(n))
 =
 \frac1X\sum_{n\in I\cap\mathbb Z} w(n)\mathbb E_\sigma F(Z_{D_X}(n))+o(1).
\end{equation}

The conclusion holds simultaneously for the unit ball of tests on the finite sign cube by the same finite expansion. This is an averaged law. The graph expectation is evaluated separately at each $n$ before averaging. It is unnecessary to assume convergence of the frequencies of the graphs. For the deterministic data the uniformity is over families with the common control in \S 3, or for each fixed empirically deterministic record. Arbitrary selections of a new record for each $X$ from the class of all individually deterministic sequences would allow any finite word.

\textbf{Squarefree masks.} Write $\mu$ for the M\"obius function. For positive integers $m$ put
\begin{equation}
  Q(m)=\mu(m)^2,\qquad
 Q_R(m)=\prod_{p\le R}(1-\mathbf 1_{\{p^2\mid m\}}),\qquad
 \mu(m)=Q(m)\lambda(m).
\end{equation}

The discarded square divisors have uniformly small cost. Indeed, (4.1) gives
\begin{equation}
  \frac1X\sum_{n\in I\cap\mathbb Z}\lvert Q(b_j(n))-Q_R(b_j(n))\rvert
 \ll \frac1X\sum_{R<p\le\sqrt{C_1 X}}\left\lfloor\frac{C_1X}{p^2}\right\rfloor
 \ll R^{-1}.
\end{equation}

At fixed $R$ these masks depend only on the residues of the arguments modulo $\prod_{p\le R}p^2$. They cost only the initial residues and the carries of \S 4.2 beyond the perturbation words. Apply (4.19) with each possible vector of truncated masks specified in the weight, and then use (4.21) on both sides. With $Q_j=Q(b_j(n))$ and $Z_j=Z_{j,D_X}(n)$, for every bounded test $\Phi$ on the resulting finite alphabet this yields
\begin{equation}
  \begin{aligned}
 &\frac1X\sum_{n\in I\cap\mathbb Z} w(n)
    \Phi\big((\lambda(b_j(n)),\mu(b_j(n)),\mu(b_j(n))^2)_{j=1}^k\big)\\
 &\qquad =
 \frac1X\sum_{n\in I\cap\mathbb Z} w(n)
    \mathbb E_\sigma\Phi\big((Z_j,Q_j Z_j,Q_j)_{j=1}^k\big)+o(1).
 \end{aligned}
\end{equation}

In particular the actual squarefree indicators are retained, with all their dependencies. This concludes the proof of Theorem 1.3. $\square$

\subsection{Iterated Integer Parts}

The preceding estimates also explain the class of perturbations produced by nesting floors. Consider a fixed number $r$ of operations
\begin{equation}
  B_0(n)=n,\qquad B_i(n)=\lfloor a_i B_{i-1}(n)+\beta_i\rfloor,\qquad
 A_0=1,\qquad A_i=a_i A_{i-1}\quad(1\le i\le r).
\end{equation}

The parameters are real, the effective final slope $A_r$ is positive, and for a moving family we impose a common upper bound on the absolute values of the parameters and a positive lower bound on $A_r$. The errors $E_i(n)=B_i(n)-\lfloor A_i n\rfloor$ are bounded integers by the exact recursion
\begin{equation}
  E_0(n)=0,\qquad
 E_i(n)=\left\lfloor
 \{A_i n\}-a_i\{A_{i-1}n\}+a_i E_{i-1}(n)+\beta_i
 \right\rfloor .
\end{equation}

To bound the number of words starting at $t$, use the $r$ initial coordinates $\{A_i t\}$. At each time $t+h$, $0\le h<H$, the coordinate $\{A_i(t+h)\}$ has at most two affine pieces in the corresponding initial coordinate. At each level and time, for each possible preceding integer error and wrap choice, the new floor has a bounded list of possible integer thresholds. All these tests together use $O_r(H)$ affine hyperplanes, with constants also depending on the parameter bounds. Include faces of all dimensions to keep exact endpoint values. An arrangement of $N$ hyperplanes in dimension $r$ has $O_r((1+N)^r)$ faces. Indeed the full-dimensional count satisfies the recurrence obtained by adding one hyperplane and counting regions induced on it. For codimension $d$ choose $d$ independent defining equations and apply the full-dimensional bound in their intersection. Consequently
\begin{equation}
  \#\{(E_r(t+h))_{0\le h<H}:t\in\mathbb N\}
 \ll_r (1+H)^r .
\end{equation}

For a moving family this counts words for each fixed choice of parameters with a uniform bound. Thus $B_r$ is admissible in Theorem 1.3 and in the isolated-site results below. The slope governing sign independence is $A_r$. In particular, nesting does not justify replacing $B_r(n)$ by $\lfloor A_r n\rfloor$ inside a multiplicative function. For example $2\lfloor\sqrt2 n\rfloor$ is always even.

\section{Fixed Multiplicative Functions and Deterministic Tests}

There are two distinct sources of dependence. Rational proportionality can identify signs coming from different arguments. Even when no such identification occurs, the residues of the arguments at small primes can still be dependent. We first isolate the part that cancels against deterministic weights, and then evaluate the residual periodic contributions.

\subsection{One Isolated Site}

\begin{lemma}[{cancellation at an isolated argument}]
Let $b_0, b_1, \dots, b_s$ be perturbed Beatty arguments with fixed positive slopes $\alpha_0, \alpha_1, \dots, \alpha_s > 0$ and bounded integer perturbations $e_j$ as in Section 4, and let $w : \mathbb{N} \to \mathbb{D}$ be a deterministic weight as in Lemma 3.5. Suppose that on the support of $w$,
\begin{equation}
  \alpha_0 b_j(n)\ne \alpha_j b_0(n)\qquad(1\le j\le s)
\end{equation}
holds off a common exceptional set of natural density zero (or, uniformly for moving deterministic tests in Lemma 3.5(2), off an exceptional set of cardinality $o(X)$ on the sampled scale $[1, 2X]$ along every admissible sequence), with no separation condition imposed among the remaining sites $1 \le j \le s$. Then for every fixed strongly aperiodic multiplicative function $f_0 : \mathbb{N} \to \mathbb{D}$ and arbitrary (possibly $X$-varying) multiplicative functions $f_1, \dots, f_s : \mathbb{N} \to \mathbb{D}$,
\begin{equation}
  \frac1X\sum_{n\in I\cap\mathbb Z}
 w(n) f_0(b_0(n))\prod_{j=1}^s f_j(b_j(n))=o(1)
 \qquad(I\subseteq[X,2X]).
\end{equation}

Here $I \subseteq [X, 2X]$ is an arbitrary interval; the same conclusion holds for $f_0 = \lambda$ via \cite[Theorem 1]{Voj26} directly, uniformly over the moving tests of Lemma 3.5(2) with their stated common control.

\end{lemma}

\begin{proof}
For a fixed multiplicative $f$ with values in the closed unit disk, consider the sum
\begin{equation}
  L(f)=\sum_p \frac{1-\lvert f(p)\rvert}{p}.
\end{equation}

If it diverges then $\lvert f\rvert$ has ordinary mean zero. Indeed retain only the losses at valuations exactly one for finitely many primes. Independence of those tests in uniform residues modulo the product of their squares gives
\begin{equation}
  \limsup_{Y\to\infty}\frac1Y\sum_{m\le Y}\lvert f(m)\rvert
 \le\prod_{p\le R}\left(1-(1-\lvert f(p)\rvert)(p^{-1}-p^{-2})\right)
 \ \longrightarrow\ 0 .
\end{equation}

This also controls the mean on each sampled sequence by (4.1).

Suppose $L(f)<\infty$. Write $v_p(m)$ for the exponent of $p$ in $m$. For fixed $R$ define a completely multiplicative phase $u_R$ and a bounded periodic factor $P_{R,J}$ by
\begin{equation}
  \begin{aligned}
 u_R(p)&=
 \begin{cases}
  f(p)/\lvert f(p)\rvert,&p>R,\quad f(p)\ne0,\\
  1,&\text{otherwise},
 \end{cases}\\
 P_{R,J}(m)&=
 \prod_{p\le R}\left(\mathbf 1_{\{v_p(m)<J\}} f(p^{v_p(m)})\right).
 \end{aligned}
\end{equation}

We use the usual convention $f(1)=1$, with an identically zero factor treated separately. The following estimate holds for $Y\ge1$,
\begin{equation}
  \frac1Y\sum_{m\le Y}
 \lvert f(m)-P_{R,J}(m)u_R(m)\rvert
 \le \sum_{p\le R}p^{-J}+
 \sum_{p>R}\left(\frac{1-\lvert f(p)\rvert}{p}+\frac{2}{p^2}\right).
\end{equation}

Indeed, when no small valuation reaches $J$, telescope the product over larger primes, allowing error two at every occurrence of a large prime square. Count multiples of each prime power. By (4.1) the same bound up to a fixed factor holds after evaluation at $b_j(n)$ and averaging with normalization $1/X$.

Apply this construction to $f_0$ if (5.4) has not already given (5.2). The difference between the squared distances of $u_R$ and $f_0$ to any common character twist is bounded independently of the height and cutoff, by (5.3) and the finitely many small primes. Thus $u_R$ is strongly aperiodic for each fixed $R$. By \cite[Corollary 1.3]{Pou26a}, for fixed distinct integer shifts $h_i$, every $m_0\ge1$, and each $d_i\in\{0,1\}$,
\begin{equation}
  \frac1X\sum_{aX<m\le bX}
       \prod_{i=1}^{m_0}\mathcal C^{d_i}u_R(m+h_i)=o(1)
 \qquad(0\le a<b<\infty),
\end{equation}
where $\mathcal C$ denotes conjugation and nonpositive arguments are omitted. This follows by subtracting prefixes, since the conjugate also satisfies strong aperiodicity. Only translates are used in this invocation of the integer affine theorem.

For $f_0=\lambda$ simply take the distinguished phase to be $\lambda$, without a periodic correction, using \cite[Theorem 1]{Voj26} in (5.7).

For the other sites remove $p\le R$ by the same periodic truncation and choose independent random unit phases $\omega_j(p)$ of mean $f_j(p)$ at $p>R$, independently also across sites. Such a phase is obtained by mixing two antipodal points. Extend completely multiplicatively with $\omega_j(p)=1$ for $p\le R$. With $P_{j,R,J}$ defined using $f_j$, one has
\begin{equation}
  \mathbb E\prod_{j=1}^s P_{j,R,J}(b_j(n))\omega_j(b_j(n))
 =\prod_{j=1}^s f_j(b_j(n))
\end{equation}
off the events $p^J\mid b_j(n)$ for $p\le R$ or $p^2\mid b_j(n)$ for $p>R$. Their total normalized count is $O(\sum_{p\le R}p^{-J}+1/R)$ by (4.1). For each realization the phases have exact dilations. The factors at small primes with $v_p<J$ retain their actual prime-power values, including zeros. Because $P_{j,R,J}$ has fixed period $Q_{R,J}=\prod_{p\le R}p^J$ (even when $f_j$ varies with $X$), expanding $\prod_{j=1}^s P_{j,R,J}(b_j(n))$ over the finitely many joint residue classes modulo $Q_{R,J}$ pulls the $X$-dependent values in $\mathbb{D}$ outside the sum, leaving fixed residue indicators covered by the residue recording used in (4.21). Proposition 3.1 on the branches (4.13), using (5.1) and (5.7), now gives cancellation uniformly in the realization. For rational ratios the nonzero integer cross difference is bounded, and for irrational ratios the common-prime exclusion is exactly that of \S 3. To delete a zero-density exceptional set one may multiply by the indicator of (5.1). For each rational ratio this is one of the finite tests (4.12), and an irrational ratio precludes equality on positive integer arguments. If the distinguished letter is $\lambda$ times a squarefree mask, truncate that mask by (4.21) and include it in the weight. Taking expectations, then letting $J$ and afterwards $R$ tend to infinity proves (5.2).
\end{proof}

\subsection{Sign Independence and Moving Orbits}

Suppose the slopes have pairwise irrational ratios. For each fixed $M$, the compact interval of possible ratios contains only finitely many fractions of height at most $M$. By (4.5), for all sufficiently large $X$ the graph $G_M(n)$ has no edges throughout $[X,2X]$. Thus (4.17), followed by $M\to\infty$, gives
\begin{equation}
  \frac1X\sum_{n\in I\cap\mathbb Z} w(n)
 \left(\mathbf 1_{\{\boldsymbol\lambda(n)=\varepsilon\}}-2^{-k}\right)=o(1)
 \qquad(\varepsilon\in\{-1,1\}^k).
\end{equation}

This also follows by sampling at any one selected sign, using \cite[Theorem 1]{Voj26} for its distinct-shift moments. By (4.20)--(4.22), a mixed monomial in $\lambda,\mu,\mu^2$ has mean zero against $w$ whenever at one site the sum of the exponents of $\lambda$ and $\mu$ is odd. Pure squarefree masks can have positive mean. A single isolated odd site suffices even with arbitrary bounded multiplicative competitors at the other sites, by the last assertion of the proof of Lemma 5.1. Products of deterministic data are admissible here. For fixed empirical data, the entropy of any finite collection of coordinate names is at most the sum of the marginal entropies by subadditivity. Refining finite coordinate partitions gives the joint assertion. Uniform word covers multiply, and taking a product of bounded complex observations adds their approximation errors.

Let $A(n)$ be any of the cancelling products just proved, with an optional fixed deterministic weight included. In the isolated-site case retain that weight if (5.1) is assumed only on its support. For a continuous $g$ on a compact zero-topological-entropy system $(K,T)$, Proposition 3.6 applies. Indeed multiplying the weight by an independently phased orbit on each of $o(X)$ successive intervals is admissible by Lemma 3.5. In the presence of a fixed empirical record, add its block description to the orbit description using entropy subadditivity. Keep any varying multiplicative functions fixed across the blocks at each scale. Selecting the initial points and phases separately means that the sum of the individual worst absolute sums is $o(X)$. This assertion holds on a prefix of length $O(X)$ by subdividing into finitely many dyadic ranges above $\eta X$ and bounding the discarded prefix trivially, then lowering $\eta$ to zero. In particular, for integers $1\le L=L(X)\le X$ with $L\to\infty$,
\begin{equation}
  \frac1X\sum_{m=1}^{\lfloor X\rfloor}
 \sup_{x\in K}
 \left\lvert \frac1L\sum_{h=0}^{L-1} A(m+h)g(T^h x)\right\rvert=o(1).
\end{equation}

In fact, for one class of $m$ modulo $L$ the intervals are disjoint and number at most $1+X/L$. Their total unnormalized absolute sum is $o(X)$ uniformly in the class, since a maximizing class would itself be an admissible choice. Sum over classes and divide by $XL$. This proves the moving-orbit assertion with the supremum inside the average over starts.

For any fixed bounded sequence $a(n)$ whose prefix means tend to $A$, write $E(t)=\sum_{n\le t}(a(n)-A)=o(t)$. Partial summation gives
\begin{equation}
  \sum_{U<n\le V}\frac{a(n)-A}{n}
 =\frac{E(V)}V-\frac{E(U)}U+\int_U^V\frac{E(t)}{t^2}\,dt
 =o(\log(V/U))
 \quad(1\le U<V,\ V/U\to\infty).
\end{equation}

The last estimate follows by cutting at a fixed large threshold. In \cite[Conjecture 5.2]{CHRST24} the slopes other than 1 are irrational and rationally independent among themselves, so every pair, including pairs involving 1, has irrational ratio. Their asserted logarithmic cancellation follows from (5.9) and (5.11). Equations (4.23)--(4.25) give the same sign conclusion for nested forms with the specified effective slopes. This proves Theorem 1.2.

\subsection{Real Multiplicative Functions}

We next return to fixed, unperturbed $b_j(n)=\lfloor\alpha_jn+\beta_j\rfloor$. Call a bounded function $f$ periodically approximable in mean if it is a limit of bounded periodic functions for the seminorm $\limsup_{Y\to\infty}Y^{-1}\sum_{m\le Y}\lvert f(m)\rvert$. All approximants below have modulus at most one.

Let $f$ be real multiplicative with $\lvert f\rvert\le1$. If it is not strongly aperiodic there are a fixed primitive Dirichlet character $\chi$, a constant $A\ge1$, cutoffs $Y\to\infty$ along a subsequence and heights $\lvert t_Y\rvert\le A Y$ such that
\begin{equation}
  D(f,\chi n^{it_Y};Y)=D(f,\overline\chi n^{-it_Y};Y)=O(1).
\end{equation}

Passing to the primitive character costs only a fixed finite set of primes. Outside the conductor the two twists are phases. For $\lvert z\rvert\le1$, $\lvert u\rvert=1$ the identity $2(1-\Re(z\overline u))=1-\lvert z\rvert^2+\lvert z-u\rvert^2$ shows by the triangle inequality for the Euclidean norm that the squared distance between the twists is bounded. By \cite[Lemma 3.1 and the separation argument on p. 8]{Pou26a}, applied with prime cutoff $Y$ and a fixed polynomial height bound, this forces $\chi=\overline\chi$ and $t_Y\to0$. Indeed, distinct primitive characters or a height gap bounded away from zero would give a squared distance tending to infinity on primes between a large fixed power of $\log Y$ and $Y$. Taking finite partial sums in (5.12) and then enlarging them yields
\begin{equation}
  \sum_p\frac{1-f(p)\chi(p)}p<\infty .
\end{equation}

Conversely (5.13) prevents strong aperiodicity by taking height zero.

For $R$ exceeding the conductor define the periodic approximation
\begin{equation}
  U_{f,R,J}(m)=P_{R,J}(m)\chi\big(R_R(m)\big),
 \qquad R_R(m)=m\Big/\prod_{p\le R} p^{v_p(m)} .
\end{equation}

Here $R_R$ is the rough part from (2.1) at cutoff $R$. The notation in (5.14) describes a periodic function despite the rough part itself being unbounded. If a valuation reaches $J$ the value is zero. Otherwise the valuations and the quotient modulo the conductor $q$ are determined by $m\bmod q\prod_{p\le R}p^J$. Since $\lvert f(p)-\chi(p)\rvert=1-f(p)\chi(p)$ for $p>R$, (5.6) holds for $U_{f,R,J}$ with this new numerator. It follows that $f$ is periodically approximable in mean, by taking $J\to\infty$ and then $R\to\infty$. In particular $f$ has a mean. A strongly aperiodic function has mean zero by Lemma 5.1 with no competitors and argument $n$. We have also proved existence of all individual moments by applying the dichotomy to powers.

\subsection{The Resonance Formula}

\begin{theorem}[{evaluation on the orbit closure}]
For arbitrary fixed positive slopes $\alpha_1, \dots, \alpha_k > 0$, real offsets $\beta_1, \dots, \beta_k \in \mathbb{R}$, and fixed real multiplicative functions $f_1, \dots, f_k : \mathbb{N} \to [-1, 1]$, the ordinary limit in (1.5) exists and is given explicitly by the iterated orbit-closure Haar integral (5.19) below, obtained by partitioning the rational-slope equivalence classes into proportionality cells $E$, merging proportionally identical arguments $b_j = A_j B_G$ into $(V_G, F_G)$ via (5.15)--(5.17), annihilating every cell containing a strongly aperiodic merged product $F_G$, and integrating the periodic approximations $P_{G, R, J} = V_{G, J} U_{F_G, R, J}$ on the compact subgroup $K_L$ in (5.18).

\end{theorem}

\begin{proof}
Partition the indices by the equivalence relation $\alpha_i/\alpha_j\in\mathbb Q$. In a class $c$ choose $\rho_c>0$ with $\alpha_j=a_j\rho_c$, $a_j$ positive integers. Put
\begin{equation}
  m_c(n)=\lfloor\rho_c n\rfloor,\qquad
 t_c(n)=\{\rho_c n\},\qquad
 b_j(n)=a_j m_c(n)+d_j,\qquad
 d_j=\lfloor a_j t_c(n)+\beta_j\rfloor .
\end{equation}

Subdivide each $[0,1)$ at the finitely many changes of the $d_j$ and use the resulting half-open product cells $E$. On a cell, within each class $c$ group equal $d_j/a_j$. Write this common number in lowest terms as $h_G/g_G$ with $g_G>0$, using $0/1$ for zero. Then on the cell
\begin{equation}
  A_j=a_j/g_G\in\mathbb N,\qquad
 B_G(n)=g_G m_c(n)+h_G,\qquad b_j(n)=A_j B_G(n)\quad(j\in G).
\end{equation}

The $B_G$ are positive for large $n$ and are floors of slope $g_G\rho_c$ with bounded integer perturbations. These perturbations are differences of floors of the same linear growth, with finite word counts polynomial in the length by (4.24)--(4.25), or directly by cutting at the possible carries. The cell indicator has this same property. Groups in the same class have different normalized offsets $h_G/g_G$, hence $B_G/(g_G\rho_c)$ are distinct there. Groups in different classes have irrational slope ratios, so their positive integer arguments cannot be proportional in the sense excluded by (5.1).

For each group let $\mathcal P_G$ be the primes dividing $\prod_{j\in G}A_j$ and define a multiplicative function $F_G$ by its values at prime powers. The exact decomposition for $m=B_G(n)$ is
\begin{equation}
  \begin{aligned}
 F_G(p^v)&=
 \begin{cases}
 1,&p\in\mathcal P_G,\\
 \prod_{j\in G}f_j(p^v),&p\notin\mathcal P_G,
 \end{cases}\\
 V_G(m)&=\prod_{p\in\mathcal P_G}\prod_{j\in G}
             f_j\big(p^{v_p(A_j)+v_p(m)}\big),\\
 \prod_{j\in G} f_j(A_jm)&=V_G(m)F_G(m).
 \end{aligned}
\end{equation}

This treats possible common prime divisors of $A_j$ and $m$. Replace $V_G$ by $V_{G,J}$, equal to zero when a valuation at a prime of $\mathcal P_G$ reaches $J$, and unchanged otherwise. The result is periodic, with mean error on the arguments $B_G(n)$ bounded by a constant times $\sum_{p\in\mathcal P_G}p^{-J}$. Here and below the constants for this fixed decomposition may depend on the slopes and offsets.

If some $F_G$ is strongly aperiodic, use it as the isolated site of Lemma 5.1 with the other group functions as competitors. The weight is the cell indicator times the truncated $V_{G,J}$ factors evaluated at the corresponding arguments. It has polynomial word complexity by recording the initial residues and the floor carries. Taking $J\to\infty$ gives zero for this cell. This use of (5.1) is on the support of the cell weight.

For each remaining cell and group use (5.14) on $F_G$, with its own primitive character from (5.13), and put $P_{G,R,J}=V_{G,J}U_{F_G,R,J}$. Take $R$ larger than all these conductors. The telescoped product error in normalized mean tends to zero by (5.6) with the numerator in (5.13), (4.1) for each $B_G$, and the finite-prime error above. The approximation holds on every interval in $[X,2X]$ and on prefixes. Replacing the input by any linearly growing sequence of bounded multiplicity in these error estimates costs only a constant.

Here is the explicit integral. Let $L$ be any common multiple of the periods of the $P_{G,R,J}$ for all remaining cells. Let $\mathcal C$ denote the set of slope classes. On the torus $\mathbb T^{\mathcal C}$ use representatives $y_c\in[0,1)$, and put
\begin{equation}
  \begin{aligned}
 K_L&=\overline{\{(\rho_c n/L\bmod 1)_{c\in\mathcal C}:n\in\mathbb Z\}},\\
 t_c(y)&=\{L y_c\},\qquad m_c(y)=\lfloor L y_c\rfloor,\qquad
 B_G(y)=g_G m_c(y)+h_G .
 \end{aligned}
\end{equation}

Evaluate periodic factors at all integer arguments by periodic continuation. Along the orbit these formulas recover $t_c(n)$ exactly and $m_c(n)$ modulo $L$. With $m_{K_L}$ the Haar probability of this compact subgroup, the claimed answer is
\begin{equation}
  \boxed{
 \lim_{R\to\infty}\lim_{J\to\infty}
 \sum_{E\ \mathrm{remaining}}\int_{K_L}
   \mathbf 1_{\{t(y)\in E\}}
   \prod_{G\ \mathrm{in}\ E}P_{G,R,J}(B_G(y))\,dm_{K_L}(y) } .
\end{equation}

All group data in the integrand are those of the indicated cell. Empty sums are zero. In particular the modulus $L$ can change with $R,J$.

For fixed $R,J$ the orbit is equidistributed on $K_L$. Indeed a torus character has mean one if trivial there and zero otherwise by the finite geometric sum. Finite linear combinations approximate continuous functions on the subgroup. For the discontinuities, a rational coordinate has finite image, with each fiber relatively open and closed. Its endpoints therefore use exactly the prescribed floor convention. An irrational coordinate projects Haar probability to Lebesgue measure and gives mass zero to each cut. Thus all integrands in (5.19) are continuous off a relatively null set and the orbit averages equal the displayed integrals in the limit. In particular the integral sum does not depend on which common multiple was used. At fixed $R$ the only changes as $J$ grows occur on a finite union of prime-power tails with mean tending to zero, so the inner limit exists. The outer limit and equality to the desired ordinary average follow from the vanishing approximation error, by the Cauchy criterion. This proves Theorem 5.2.
\end{proof}

\textbf{Completion of Theorem 1.1.} When $1,\alpha_1,\ldots,\alpha_k$ are rationally independent there are only singleton groups. A strongly aperiodic factor kills the average and its own mean. For the remaining case, with $L$ a common period of the approximants, the vector of $(\alpha_j n+\beta_j)/L$ modulo one is equidistributed on the full torus, again by the geometric sum. Thus
\begin{equation}
  \lim_{X\to\infty}\frac1X\sum_{n\le X}
       \prod_{j=1}^k U_{f_j,R,J}(b_j(n))
 =\prod_{j=1}^k \left(\frac1L\sum_{v=1}^{L}U_{f_j,R,J}(v)\right).
\end{equation}

Passing to the two limits gives (1.4). Apply the result to powers of each function, taking the zeroth power to be identically one, and approximate continuous tests uniformly by polynomials on $[-1,1]^k$. The individual limiting distributions exist since probability measures on the compact interval have weakly convergent subsequences and the moments determine every such limit. The product formula for all monomials identifies the joint distribution as their product. In particular squarefree masks here have independent limiting Bernoulli laws of parameter $\prod_p(1-p^{-2})=1/\zeta(2)=6/\pi^2$ by (4.20)--(4.21) and finite residue counting. The same polynomial approximation gives existence of the joint law at dependent slopes with the moments given by (5.19). Equation (5.11) gives the corresponding logarithmic statements, including \cite[Conjecture 1.1]{TW25} in the Beatty case singled out in \cite[\S 1.6, remark after Problem 2]{Fr20}. $\square$

\subsection{Orbit Tests and Nested Forms}

\begin{proof}[Proof of Corollary 1.5]
The deterministic-weight estimates above apply directly to all three classes of tests (in Theorem~1.1 this applies to cancellation at an isolated site, since a weight can alter the average of surviving periodic terms).

First consider the class $\mathcal B_{\mathrm{convex}}$ of \cite[Definition 1.3]{TW25}, where translating a convex window inside a fundamental cube amounts to translating the initial point instead. Choose a rational basis $1,\omega_1,\ldots,\omega_b$ for the span of $1$ and the coordinates of the frequency vector, and partition $n$ into residue classes $n=Dm+a$ clearing all denominators so that on each progression the orbit is obtained from $(\{m\omega_i\})_i$ by an integer linear map and a translation modulo one. Slicing the free unit cube along the finitely many integer crossings splits it into convex pieces on each of which the map to the fundamental domain is affine (with any coordinate lying identically on a cut taking its exact fractional value, including at rational frequencies). Within each piece, the preimage of a convex window remains convex and its boundary in the free coordinates has Lebesgue measure zero: a lower-dimensional convex set sits inside a proper affine subspace, while a full-dimensional convex set contains homothetic contractions of its closure around an interior point with ratios approaching one (and in dimension zero the indicator is constant).

Since the free irrational rotation is equidistributed by the geometric sum argument, on each progression the window indicator can be approximated in ordinary mean by finite unions of coordinate boxes. Cutting initial phases at the translated endpoints for each step in a block shows that the resulting indicator words have polynomial complexity, which suffices for every weighted conclusion because both the original and predicted summands are bounded. The same reasoning covers finite unions and Boolean combinations of convex Bohr windows for a fixed window and orbit. As a cautionary illustration, even for irrational $\alpha$ the indicator that $\lfloor\alpha n\rfloor$ is odd is a convex Bohr test whose product with the principal character modulo two at $\lfloor\alpha n\rfloor$ has mean $1/2$ rather than $1/4$.

Next let $T$ be translation by $a$ on a compact nilmanifold $K=G/\Gamma$ as in \cite[Definition 2.2]{HK11}. Endow $G$ with a right-invariant Riemannian metric, which descends to the quotient by the discrete right action of $\Gamma$; in right trivializations the differential of left translation by $a^h$ is $\operatorname{Ad}(a)^h$. Because $G$ is nilpotent of step $d$, iterating $x\mapsto axa^{-1}x^{-1}$ at most $d$ times yields the identity for every $x$, and differentiating at the group identity gives $(\operatorname{Ad}(a)-I)^d=0$. Thus
\begin{equation}
  \operatorname{Ad}(a)^h
 =\sum_{j=0}^{d-1}\binom hj(\operatorname{Ad}(a)-I)^j,
 \qquad
 \operatorname{Lip}(T^h)\ll_{K,a}(1+h)^{d-1}.
\end{equation}
If $K$ is disconnected, endow each connected component with its intrinsic metric and assign a common distance exceeding all component diameters between distinct components; there are finitely many components and translation permutes them. Compactness and a finite coordinate atlas cover $K$ by $O_K(\epsilon^{-\dim K})$ balls of radius $\epsilon$ for $0<\epsilon<1$, so balls of radius a small constant multiple of $\epsilon(1+H)^{1-d}$ span length-$H$ orbit segments to accuracy $\epsilon$ using polynomially many centers. Hence $(K,T)$ has zero topological entropy, and Lemma~3.5 yields the claim for continuous observations and their uniform limits.

Finally set $Y=\overline{\{T^n x_0:n\ge0\}}$ and let $B$ be the boundary of a return window $U$ relative to $Y$, assuming that the upper density of visits to shrinking neighborhoods of $B$ vanishes. Outside each open $\epsilon$-neighborhood $N_\epsilon(B)$ of $B$ in $Y$, the compact subset $K_\epsilon := (Y \cap U) \setminus N_\epsilon(B) = \overline{Y \cap U} \setminus N_\epsilon(B)$ is disjoint from the closed set $F := \overline{Y \setminus U} \subseteq (Y \setminus U) \cup B$, so taking the distance to $F$ divided by the sum of distances to $F$ and $K_\epsilon$ produces a continuous inner approximant $g_\epsilon:Y\to[0,1]$ satisfying $0 \le g_\epsilon \le \mathbf 1_U$ (hence $\{g_\epsilon \neq 0\} \subseteq U$, preserving any separation hypothesis on $\operatorname{supp}(w)$ in Theorem~1.2(1)) and matching $\mathbf 1_U$ off $N_\epsilon(B)$ (taking $g_\epsilon \equiv 0$ if $K_\epsilon = \emptyset$, or $g_\epsilon \equiv 1$ if $F = \emptyset$). Consequently
\begin{equation}
  \lim_{\epsilon\downarrow0}\limsup_{X\to\infty}
 \frac1X\sum_{n\le X}
 \left\lvert\mathbf 1_U(T^n x_0)-g_\epsilon(T^n x_0)\right\rvert=0.
\end{equation}
Whenever an orbit measure exists and assigns $B$ measure zero, bounding visits to shrinking closed neighborhoods confirms this density hypothesis. These continuous approximations yield all fixed-weight assertions, and for an overlapping average as in (5.10) with this weight included, each error in a prefix of length $2X$ is counted at most $L$ times, so (5.22) applies there as well (holding for the given orbit without claiming uniformity across other orbits).
\end{proof}

\begin{proof}[Proof of Corollary 1.6]
Equations (4.23)--(4.25) prove the required uniform word bound and the first two applications follow from Theorems 1.3 and 1.2. For the inverse assertion we give the reduction to \S \S 6--7. Include every partial slope from (4.23) in the finite frequency list. For fixed parameters the possible error vectors in (4.24) are specified by fixed finite polyhedral cuts in the fractional coordinates of that list. On a piece with final errors $d_j$, the argument at site $j$ is $\lfloor A_j n+d_j\rfloor$, where here $A_j$ denotes the final slope at that site. Split the sum by those vectors. Any fixed large lower bound in modulus gives a positive lower bound on at least one piece, by the triangle inequality and finiteness, even for functions depending on $X$. On that piece the residue tests are periodic tests in $n$ and the resulting simple floors.

To see explicitly that the extra cuts cause no loss, their values on a length $H$ block are determined by the carries and $O(H)$ affine cuts in finitely many initial fractional coordinates, as in (4.25). They can thus be retained in the deterministic weights throughout \S 6. In \S 7 pull them back to the enlarged free torus after splitting into progressions, and refine the cells there. Identical boundary equations are evaluated on the whole piece and the other boundaries are null. Under independence of $1,A_1,\ldots,A_k$ one can start the rational basis with these numbers. The gradients of the $k$ affine functions $(d_j-\{A_j n+d_j\})/A_j$ in the free coordinates are then linearly independent on each full-dimensional piece. In particular boundedness of the linear coefficients of the first moment polynomial in \S 7 bounds every $t_j/X$, and the zeroth moment bounds $\sum_j t_j$. Finitely many pieces give a common bound. For $k\ge2$ the same opposite twists at heights $\pm c_0 X$ show sharpness for small fixed $c_0>0$, since every argument is $A_j n+O(1)$ and the remaining phase after division by a constant is $O(c_0)$ on $[X,2X]$. This proves the nested inverse assertion.
\end{proof}

\subsection{Limits of the Return-Set Conclusions}

\begin{proof}[Proof of Proposition 1.7]
Consider the single site $b_1(n)=n$. The positive and negative Liouville signs have density $1/2$ by \cite[Theorem 1]{Voj26}. For irrational $\theta$ the orbit points $\{n\theta\}$ are distinct. The countable measurable window
\begin{equation}
  U=\{\{n\theta\}:n\ge1,\ \lambda(n)=1\}
 \quad\text{gives}\quad
 \lim_{X\to\infty}\frac1X\sum_{n\le X}
   \mathbf 1_U(\{n\theta\})\lambda(n)=\frac12 .
\end{equation}

This is a Bohr set in the measurable-window convention of \cite[Definition 1.3]{TW25}.

In \cite[Definition 2.3]{HK11} containment of a neighborhood return set suffices. Rotation by $1/2$ on the circle starting at zero returns to a sufficiently small neighborhood of zero exactly at even times. Therefore
\begin{equation}
  A=2\mathbb Z\ \cup\ \{n\in\mathbb N:n\text{ odd},\ \lambda(n)=1\}
 \quad\text{satisfies}\quad
 \lim_{X\to\infty}\frac1X\sum_{n\le X}\mathbf 1_A(n)\lambda(n)=\frac14 .
\end{equation}

Indeed the even contribution vanishes since $\lambda(2m)=-\lambda(m)$, so half of the odd integers have positive sign. The set $A$ is a $\mathrm{Nil}_1\,\mathrm{Bohr}_0$ set.

Even exact returns to an open window can have a positive upper correlation. Fix irrational $\theta$. Start with the open arc $U_0$ of radius $1/40$ about zero and no forbidden points. At stage $j\ge1$ the previous window $U_{j-1}$ is a finite union of arcs of total measure less than $1/10$. Choose an integer $X_j>2X_{j-1}$, starting with $X_0=1$, so that on each of $[1,X_j]$ and $[X_j,2X_j]$ the proportion of positive signs is at least $3/8$ and that of visits to $U_{j-1}$ is at most $1/8$. Such choices exist by the density of positive signs and equidistribution of the rotation. Permanently forbid all orbit points with negative sign in these intervals outside $U_{j-1}$. Enlarge $U_{j-1}$ by open arcs about all positive-sign orbit points in the two intervals, avoiding all forbidden points and adding total length at most $2^{-j}/40$. This is possible by finiteness and distinctness. For definiteness take the least admissible $X_j$ and a common radius for the new arcs equal to the smaller of $2^{-j}/(160 X_j)$ and one third the minimum distance from their centers to the forbidden points, ignoring the latter bound when the forbidden set is empty.

The open union $U=\bigcup_{j\ge0}U_j$ contains zero and has measure at most $1/20+1/40<1/10$. On each of the two intervals at stage $j$ every positive sign is selected and at most a proportion $1/8$ of the indices can be selected negative signs. Hence
\begin{equation}
  \min_{I\in\{[1,X_j],[X_j,2X_j]\}}
 \frac1{X_j}\sum_{n\in I\cap\mathbb Z}
       \mathbf 1_U(\{n\theta\})\lambda(n)
 \ \ge\ \frac14 .
\end{equation}

The counterexamples concern unrestricted windows. For a given window, vanishing boundary visits are a sufficient condition for the continuous approximation, and determinism of the resulting sequence already suffices for the sampling theorem.
\end{proof}

\section{\texorpdfstring{Varying Multiplicative Arrays and $W \to \infty$ Centering}{Varying Multiplicative Arrays and W to infty Centering}}

In this section we reduce the study of large correlations of varying disk-valued multiplicative functions along Beatty forms to oscillatory Archimedean phases weighted by fixed-period residue functions. Throughout Sections 6 and 7, let $k \ge 1$ be fixed, let $b_j(n) = \lfloor \alpha_j n + \beta_j \rfloor$ ($1 \le j \le k$) be Beatty forms with fixed positive real slopes $\alpha_j > 0$ and real offsets $\beta_j \in \mathbb{R}$, and let $I = I_X \subset [X, 2X]$ be a subinterval. We write $M_j := \lceil \alpha_j^{-1} \rceil + 1$ for the uniform multiplicity bound of the map $n \mapsto b_j(n)$ on $\mathbb{Z}$, and we write $C_0 \ge 1$ for a fixed constant depending only on the forms such that $1 \le b_j(n) \le C_0 X$ for all $1 \le j \le k$ and all $n \in [X, 2X]$ once $X$ is sufficiently large. We also write $L = \log X$, $R = \log L$, and $z = \exp(L^{1/3})$, matching \cite[(3.2)]{Pou26a} with $\alpha = 1$. Whenever \cite{Pou26a} invokes the Generalized Riemann Hypothesis for Dirichlet $L$-functions via \cite[Lemma 3.1]{Pou26a}, that hypothesis is supplied by \cite[Corollary 1.2]{Ope26}.

We say that a bounded weight $w : \mathbb{Z} \to \mathbb{D}$ is a \emph{periodic-and-cell weight} of modulus $M \ge 1$ if $w(n)$ depends solely on $n \bmod M$, the residues $b_j(n) \bmod M$ ($1 \le j \le k$), and membership of the fractional vector $(\{\alpha_1 n + \beta_1\}, \dots, \{\alpha_k n + \beta_k\}, \{\gamma_1 n + \eta_1\}, \dots, \{\gamma_s n + \eta_s\})$ (where $\gamma_1, \dots, \gamma_s \in \mathbb{R}$ and $\eta_1, \dots, \eta_s \in \mathbb{R}$ are a fixed finite collection of auxiliary slopes and offsets, possibly empty with $s = 0$) in a fixed finite Boolean combination of open polyhedral cells on the orbit closure of $(\alpha_1, \dots, \alpha_k, \gamma_1, \dots, \gamma_s)$; hence $w$ has subexponential word complexity in the sense of Section~3. We say that the sites $b_1, \dots, b_k$ are \emph{separated on the support of $w$} if $b_i(n)/\alpha_i \neq b_j(n)/\alpha_j$ for all $1 \le i < j \le k$ and all $n \in [X, 2X]$ with $w(n) \neq 0$. Note that when $1, \alpha_1, \dots, \alpha_k$ are linearly independent over $\mathbb{Q}$, any two distinct slopes have irrational ratio $\alpha_i/\alpha_j \notin \mathbb{Q}$, so separation holds automatically for all $n \in [X, 2X]$ once $X$ is large.

\begin{lemma}[{Uniform twist extraction for completely multiplicative phases}]

Let $b_1, \dots, b_k$ be fixed Beatty forms and let $M \ge 1$ be fixed. Suppose that for a fixed $\delta > 0$, along a sequence $X \to \infty$ we are given subintervals $I \subset [X, 2X]$, periodic-and-cell weights $w = w_X : \mathbb{Z} \to \mathbb{D}$ of modulus $M$ (with a fixed cell family) on whose support the sites $b_1, \dots, b_k$ are pairwise separated, and completely multiplicative phases $F_j = F_{j, X} : \mathbb{N} \to S^1$ ($1 \le j \le k$) satisfying
\begin{equation}
  \left| \frac{1}{X} \sum_{n \in I \cap \mathbb{Z}} w(n) \prod_{j=1}^k F_j(b_j(n)) \right| \ge \delta.
\end{equation}

Then there exist constants $K_0 \ge 1$ and $A \ge 1$, depending only on $\delta$, $k$, $M$, and the forms (and cell family), such that for all sufficiently large $X$ along the sequence and every $1 \le j \le k$, there exist a primitive Dirichlet character $\chi_j$ of conductor $q_j \le K_0$ and a real number $t_j$ with $|t_j| \le X^A$ satisfying
\begin{equation}
  D(F_j, \chi_j n^{it_j}; X)^2 \le K_0.
\end{equation}

\end{lemma}

\begin{proof}
We argue by contradiction to obtain uniformity in the varying phases $F_j$ and weights $w_X$. Suppose no common pair $(K_0, A)$ suffices. Passing to a subsequence along which the minimal parameter diverges, and applying the pigeonhole principle to the finitely many indices $\{1, \dots, k\}$, we obtain a fixed index $j_0 \in \{1, \dots, k\}$ and a subsequence $X \to \infty$ along which (6.1) holds, yet for every fixed $K \ge 1$ and $A \ge 1$,
\begin{equation}
  \inf_{\substack{\chi \bmod q \text{ primitive} \\ q \le K,\; |t| \le X^A}} D(F_{j_0}, \chi n^{it}; X)^2 > K
\end{equation}
for all sufficiently large $X$ along the subsequence.

Apply the collision-free divisor sampling theorem (Proposition 3.1) with $j_0$ as the distinguished site. The remaining sites $b_j(n)$ ($j \neq j_0$) are separated from $b_{j_0}(n)$ on the support of $w$, each $F_j$ obeys exact dilation identities $F_j(dm) = F_j(d) F_j(m)$ with $|F_j(d)| = 1$, and $w$ has fixed periodic-and-cell complexity. Since the correlation in (6.1) stays bounded below by $\delta > 0$, Proposition 3.1 forbids $F_{j_0}$ from having all nonempty distinct-shift mixed moments tending to zero on every interval $[aX, bX]$ with $0 \le a < b < \infty$.

Consequently, there exist a fixed integer $m \ge 1$, pairwise distinct integers $h_1, \dots, h_m$, conjugation exponents $e_1, \dots, e_m \in \{0, 1\}$, fixed endpoints $0 \le a < b < \infty$, a fixed threshold $\delta_0 > 0$, and a further subsequence along which
\begin{equation}
  \left| \frac{1}{X} \sum_{aX < n \le bX} \prod_{i=1}^m \mathcal{C}^{e_i} F_{j_0}(n + h_i) \right| \ge \delta_0.
\end{equation}

If $a = 0$, set $c := \min(b/2, \delta_0/2) > 0$; discarding the integers $n \le cX$ alters the normalized average by at most $c \le \delta_0/2$, yielding
\begin{equation}
  \left| \frac{1}{X} \sum_{cX < n \le bX} \prod_{i=1}^m \mathcal{C}^{e_i} F_{j_0}(n + h_i) \right| \ge \frac{\delta_0}{2}
\end{equation}
with $0 < c < b < \infty$. If $a > 0$, (6.5) holds directly with $c = a$ and right-hand side $\delta_0$.

We now apply \cite[Theorem 1.1]{Pou26a} together with the interval-scaling remark on \cite[p. 4]{Pou26a} (which states that all dyadic results and formulas hold on $[cX, bX]$ for fixed $0 < c < b < \infty$, retaining $X$ in all cutoffs and normalizations). In the notation of \cite[(1.2)--(1.3)]{Pou26a}, we take the $m$ integer affine forms $L_i(n) = n + h_i$ (whose roots $-h_i$ are pairwise distinct), $\alpha = 1$, $y_i = X$, $w \equiv 1$, and $f_i = B_i = \mathcal{C}^{e_i} F_{j_0}$, so that $f_i(S_X(n)) B_i(R_X(n)) = \mathcal{C}^{e_i} F_{j_0}(n)$ identically for all $n \ge 1$. By \cite[Theorem 1.1]{Pou26a} (with Dirichlet GRH supplied by \cite[Corollary 1.2]{Ope26}), there exists a constant $K = K(\delta_0, c, b, h_1, \dots, h_m) \ge 1$ such that, for all sufficiently large $X$ along the subsequence, there is at site $i = 1$ a primitive Dirichlet character $\tilde{\chi}$ of conductor $\tilde{q} \le K$ and a real number $\tilde{t}$ with $|\tilde{t}| \ll X^{m-1}$ and
\begin{equation}
  D(\mathcal{C}^{e_1} F_{j_0}, \tilde{\chi} n^{i\tilde{t}}; X)^2 \le K.
\end{equation}

Setting $A := m$ absorbs the implied constant in $|\tilde{t}| \ll X^{m-1}$ for all sufficiently large $X$ (including the case $m = 1$, where $|\tilde{t}| \ll 1 \le X$). Setting $(\chi, t) := (\tilde{\chi}, \tilde{t})$ if $e_1 = 0$ and $(\chi, t) := (\overline{\tilde{\chi}}, -\tilde{t})$ if $e_1 = 1$, we have $D(F_{j_0}, \chi n^{it}; X)^2 = D(\mathcal{C}^{e_1} F_{j_0}, \tilde{\chi} n^{i\tilde{t}}; X)^2 \le K$ with $q \le K$ and $|t| \le X^A$, directly contradicting (6.3). This proves the lemma.
\end{proof}

We next replace each completely multiplicative phase $F$ obeying (6.2) by a fixed-prime model $B_W$ that keeps exact dilations at all integers composed of primes up to $W$, while forcing every distinct-shift mixed moment of the residual $F - B_W$ to vanish along any diagonal $W = W(X) \to \infty$ with $W \le z$.

Following \cite[p. 8 and (4.1)]{Pou26a}, given a completely multiplicative phase $F : \mathbb{N} \to S^1$ and a primitive Dirichlet character $\chi$ of conductor $q$ and real frequency $t$, let $\chi^* : \mathbb{N} \to S^1$ denote the completely multiplicative unit-modulus extension of $\chi$ defined by setting $\chi^*(p) = \chi(p)$ for $p \nmid q$ and $\chi^*(p) = 1$ for $p \mid q$. Set
\begin{equation}
  H(n) := \chi^*(n) n^{it}, \qquad g(n) := F(n) \overline{H(n)}, \qquad m_X := \frac{1}{X} \sum_{n \le X} g(R_z(n)).
\end{equation}

Since $F$ and $H$ are completely multiplicative with values in $S^1$, so is $g$, and $|m_X| \le 1$. Here and throughout this section we denote complex conjugation by $\mathcal{C}$ (so $\mathcal{C}^0 z = z$ and $\mathcal{C}^1 z = \bar{z}$, matching Sections 3 and 5). For each prime $p$, let $\nu_p$ denote the $\mathbb{Z}_p$-Haar expectation of $v \mapsto g(p^{v_p(v)})$:
\begin{equation}
  \nu_p := \int_{\mathbb{Z}_p} g(p^{v_p(v)}) \, dv = \left(1 - \frac{1}{p}\right) \sum_{e=0}^\infty \frac{g(p)^e}{p^e} = \frac{1 - 1/p}{1 - g(p)/p}.
\end{equation}

Clearly $|\nu_p| \le 1$ and
\begin{equation}
  |\nu_p - 1| = \left| \frac{g(p) - 1}{p - g(p)} \right| \le \frac{2}{p - 1}.
\end{equation}

For every integer $W$ with $1 \le W \le z$, define the fixed-prime model $B_W : \mathbb{N} \to \mathbb{D}$ and normalized residual $R_W : \mathbb{N} \to \mathbb{D}$ by
\begin{equation}
  B_W(n) := m_X \left( \prod_{W < p \le z} \nu_p \right) H(n) g(S_W(n)), \qquad R_W(n) := \frac{F(n) - B_W(n)}{2}.
\end{equation}

\begin{lemma}[{Exact fixed dilations and vanishing mixed moments of $R_W$}]

Let $K_0 \ge 1$ and $A \ge 1$ be fixed. Suppose that along a sequence $X \to \infty$, $F = F_X : \mathbb{N} \to S^1$ is a completely multiplicative phase admitting a primitive character $\chi$ of conductor $q \le K_0$ and real $t$ with $|t| \le X^A$ such that $D(F, \chi n^{it}; X)^2 \le K_0$. Let $W = W(X) \to \infty$ be any sequence of integers with $W(X) \le z(X) = \exp((\log X)^{1/3})$. Then:
\begin{enumerate}
\item For every $n \ge 1$, $|B_W(n)| \le 1$ and $|R_W(n)| \le 1$. Moreover, for every fixed integer $d \ge 1$, once $W(X) \ge d$ we have
\begin{equation}
  B_W(dn) = F(d) B_W(n) \qquad \text{and} \qquad R_W(dn) = F(d) R_W(n) \qquad (n \ge 1).
\end{equation}

\item For every fixed integer $m \ge 1$, pairwise distinct integers $h_1, \dots, h_m$, conjugation exponents $e_1, \dots, e_m \in \{0, 1\}$, fixed modulus $b \ge 1$ and residue class $a \bmod b$, and fixed endpoints $0 \le u_0 < v_0 < \infty$,
\begin{equation}
  \frac{1}{X} \sum_{\substack{u_0 X < n \le v_0 X \\ n \equiv a \pmod b}} \prod_{i=1}^m \mathcal{C}^{e_i} R_{W(X)}(n + h_i) = o(1).
\end{equation}

\end{enumerate}
\end{lemma}

\begin{proof}
For part (1), $|B_W(n)| \le |m_X| \prod_{W < p \le z} |\nu_p| \cdot |H(n)| \cdot |g(S_W(n))| \le 1$, so $|R_W(n)| \le 1$. If $W \ge d$, then every prime factor of $d$ is at most $W$, whence $S_W(dn) = d S_W(n)$. Since both $H$ and $g$ are completely multiplicative and $H(d) g(d) = F(d)$ for all $d \ge 1$ (including primes $p \mid q$, because $|\chi^*(p)| = 1$ by construction), we have $H(dn) g(S_W(dn)) = H(d) g(d) H(n) g(S_W(n)) = F(d) H(n) g(S_W(n))$, giving (6.11).

For part (2), let $\eta > 0$ be arbitrary with $\eta < (v_0 - u_0)/2$. Set $u_1 := \max(u_0, \eta) > 0$. If $u_0 = 0$, discarding the integers $n \le \eta X$ changes the left-hand side of (6.12) by at most $\eta$. It therefore suffices to prove that for every fixed $0 < u_1 < v_0 < \infty$,
\begin{equation}
  \frac{1}{X} \sum_{\substack{u_1 X < n \le v_0 X \\ n \equiv a \pmod b}} \prod_{i=1}^m \mathcal{C}^{e_i} (F(n + h_i) - B_W(n + h_i)) = o(1),
\end{equation}
and then let $\eta \downarrow 0$.

Define the auxiliary completely multiplicative phase $G_W(n) := H(n) g(S_W(n))$ and the scalar $\gamma_W := m_X \prod_{W < p \le z} \nu_p$, so that $B_W = \gamma_W G_W$. Expanding the product in (6.13) yields
\begin{equation}
  \sum_{I \subseteq \{1, \dots, m\}} (-1)^{m - |I|} \left( \prod_{i \notin I} \mathcal{C}^{e_i} \gamma_W \right) \cdot \frac{1}{X} \sum_{\substack{u_1 X < n \le v_0 X \\ n \equiv a \pmod b}} \left( \prod_{i \in I} \mathcal{C}^{e_i} F(n + h_i) \right) \left( \prod_{i \notin I} \mathcal{C}^{e_i} G_W(n + h_i) \right).
\end{equation}

Fix any subset $I \subseteq \{1, \dots, m\}$. We evaluate the inner average in (6.14) using \cite[Theorem 4.1]{Pou26a} on the scaled interval $[u_1 X, v_0 X]$ via the interval-scaling remark on \cite[p. 4]{Pou26a} (which retains $X$ in all cutoffs, scalars, and normalizations; indeed, splitting $[u_1 X, v_0 X]$ into finitely many dyadic intervals at scales $Y \asymp X$, shifting the cutoff $z(X)$ to $z(Y)$ changes the reciprocal prime mass by $o(1)$ via Mertens' theorem and hence alters the local integral and rough means by $o(1)$, while at common $z$ the slow-variation bound immediately preceding \cite[(3.12), p. 10]{Pou26a} gives $m_Y = m_X + o(1)$, so every dyadic piece shares the exact same scalar $m_X$ up to $o(1)$). In \cite[(1.2)--(1.3)]{Pou26a}, we take forms $L_i(n) = n + h_i$ ($1 \le i \le m$), periodic weight $w(n) = \mathbf{1}_{n \equiv a \pmod b}$ of modulus $b$, cutoffs $y_i = X$ ($\alpha = 1$), enlarged box parameter $A' := \max(A, m + 1)$, and multiplicative functions
\[
  \tilde{f}_i := \begin{cases} \mathcal{C}^{e_i} F & (i \in I), \\ \mathcal{C}^{e_i} G_W & (i \notin I), \end{cases}
\]
with $B_i = \tilde{f}_i$ in \cite[(1.3)]{Pou26a}. At every site $1 \le i \le m$ we select the candidate pair $(\chi_i, t_i) := (\mathcal{C}^{e_i} \chi, (-1)^{e_i} t)$. Let us verify the admissibility conditions of \cite[(4.2)]{Pou26a} in the enlarged box $q_i \le L^{A'}$, $|t_i| \le X^{A'}$:
\begin{itemize}
\item We have $q_i = q \le K_0 \le L^{A'}$ and $|t_i| = |t| \le X^A \le X^{A'}$ for all large $X$.
\item For $i \in I$, $D(\tilde{f}_i, \chi_i n^{it_i}; X)^2 = D(F, \chi n^{it}; X)^2 \le K_0$.
\item For $i \notin I$, once $W > q$ we have $G_W(p) = H(p) = \chi(p) p^{it}$ for every prime $p > W$, so the prime sum defining $D(G_W, \chi n^{it}; X)^2$ vanishes identically for $p > W$ and agrees with $D(F, \chi n^{it}; X)^2$ for $p \le W$. Hence
\begin{equation}
  D(\tilde{f}_i, \chi_i n^{it_i}; X)^2 = D(G_W, \chi n^{it}; X)^2 \le D(F, \chi n^{it}; X)^2 \le K_0.
\end{equation}

Since $R = \log\log X \to \infty$, we have $K_0 \le \varepsilon R / 4$ for all sufficiently large $X$ (where $\varepsilon = 10^{-6}$ is the constant of \cite[(3.2)]{Pou26a} for $\alpha = 1$).

\end{itemize}
Now inspect the three factors in \cite[(4.1) and (4.3)]{Pou26a} for the tuple $(\tilde{f}_1, \dots, \tilde{f}_m)$:
\begin{enumerate}
\item \emph{Cofactor means $\tilde{m}_i$:} For $i \in I$, $\tilde{g}_i = \tilde{f}_i \overline{\mathcal{C}^{e_i} H} = \mathcal{C}^{e_i} g$, and since $y_i = X$ and $B_i = \tilde{f}_i$, the cofactor mean in \cite[(4.1)]{Pou26a} is $\tilde{m}_i = X^{-1} \sum_{n \le X} \mathcal{C}^{e_i} g(R_z(n)) = \mathcal{C}^{e_i} m_X$. For $i \notin I$, $\tilde{g}_i(n) = \mathcal{C}^{e_i} g(S_W(n))$; since $W \le z$, $S_W(R_z(n)) = 1$ identically for all $n \ge 1$, so $\tilde{g}_i(R_z(n)) = 1$ and hence $\tilde{m}_i = \lfloor X \rfloor / X = 1 + O(X^{-1})$.
\item \emph{Archimedean integral:} The phase $\Phi(x) = \sum_{i=1}^m (-1)^{e_i} t \log(x + h_i)$ depends only on $(t, e_1, \dots, e_m, h_1, \dots, h_m)$ and is completely independent of $I$. Write
\[
  \mathcal{I}_X := \frac{1}{X} \int_{u_1 X}^{v_0 X} e^{i \Phi(x)} \, dx, \qquad |\mathcal{I}_X| \le v_0 - u_1.
\]

\item \emph{Local $\widehat{\mathbb{Z}}$-Haar integral:} In \cite[(4.1)]{Pou26a}, we have $P_i(n) = \mathcal{C}^{e_i}(\chi^*(n) g(S_z(n)))$ for $i \in I$ and $P_i(n) = \mathcal{C}^{e_i}(\chi^*(n) g(S_W(n)))$ for $i \notin I$. Assume $X$ is large enough that $W > \max(b, q, \max_{i \neq i'} |h_i - h_{i'}|)$ (taking the maximum over an empty set to be $0$ when $m = 1$). Then the $\widehat{\mathbb{Z}} = \prod_p \mathbb{Z}_p$ integral factorizes into the finite product over $p \le W$ and the product over $W < p \le z$:
\begin{equation}
  \int_{\widehat{\mathbb{Z}}} w(v) \prod_{i=1}^m P_i(v + h_i) \, dv = \mathcal{L}_{\le W} \cdot \prod_{W < p \le z} I_p(I),
\end{equation}
where
\[
  \mathcal{L}_{\le W} := \int_{\prod_{p \le W} \mathbb{Z}_p} w(v) \prod_{i=1}^m \mathcal{C}^{e_i}\!\left( \chi^*(v + h_i) g(S_W(v + h_i)) \right) dv \in \mathbb{D}
\]
is identical across all $2^m$ subsets $I \subseteq \{1, \dots, m\}$, and for each prime $W < p \le z$ (which divides neither $b$ nor $q$, so neither $w(v)$ nor $\chi^*(v + h_i)$ depends on the $p$-adic coordinate),
\begin{equation}
  I_p(I) := \int_{\mathbb{Z}_p} \prod_{i \in I} \mathcal{C}^{e_i} g\!\left( p^{v_p(v + h_i)} \right) dv.
\end{equation}

Because $p > W > \max_{i \neq i'} |h_i - h_{i'}|$, the $|I|$ residue classes $v \equiv -h_i \pmod p$ ($i \in I$) are pairwise disjoint in $\mathbb{Z}_p$, each of Haar measure $1/p$. On their complement (measure $1 - |I|/p$), every factor equals $1$; on the ball $\{v \in \mathbb{Z}_p : p \mid v + h_i\}$, all factors $i' \in I \setminus \{i\}$ equal $1$ and factor $i$ integrates to $\int_{p \mathbb{Z}_p} \mathcal{C}^{e_i} g(p^{v_p(u)}) \, du = \mathcal{C}^{e_i} \nu_p - (1 - 1/p)$. Summing over $i \in I$ gives the exact identity
\begin{equation}
  I_p(I) = \left(1 - \frac{|I|}{p}\right) + \sum_{i \in I} \left( \mathcal{C}^{e_i} \nu_p - 1 + \frac{1}{p} \right) = 1 + \sum_{i \in I} (\mathcal{C}^{e_i} \nu_p - 1).
\end{equation}

On the other hand, expanding $\prod_{i \in I} \mathcal{C}^{e_i} \nu_p = \prod_{i \in I} (1 + (\mathcal{C}^{e_i}\nu_p - 1))$ and applying (6.9) yields
\begin{equation}
  \left| I_p(I) - \prod_{i \in I} \mathcal{C}^{e_i} \nu_p \right| \le \sum_{r=2}^{|I|} \binom{|I|}{r} \left(\frac{2}{p - 1}\right)^r \ll_m \frac{1}{p^2}.
\end{equation}

Since $|I_p(I)| \le 1$ (from (6.17)) and $\big|\prod_{i \in I} \mathcal{C}^{e_i} \nu_p\big| \le 1$ for every $p$, standard telescoping of products of contractions gives
\begin{equation}
  \left| \prod_{W < p \le z} I_p(I) - \prod_{W < p \le z} \prod_{i \in I} \mathcal{C}^{e_i} \nu_p \right| \le \sum_{W < p \le z} \left| I_p(I) - \prod_{i \in I} \mathcal{C}^{e_i} \nu_p \right| \ll_m \frac{1}{W}.
\end{equation}

Applying \cite[Theorem 4.1]{Pou26a} to each of the $2^m$ subsets $I \subseteq \{1, \dots, m\}$ in (6.14), combining (6.16) and (6.20), and multiplying by the external scalar $\prod_{i \notin I} \mathcal{C}^{e_i} \gamma_W$ (with $|\mathcal{I}_X| \le v_0 - u_1$ and $\tilde{m}_i = 1 + O(X^{-1})$ for $i \notin I$), every term $I$ evaluates to
\[
  (-1)^{m - |I|} \left( \prod_{i=1}^m \mathcal{C}^{e_i} \gamma_W \right) \mathcal{I}_X \mathcal{L}_{\le W} + O_{m, u_1, v_0}\!\left(\frac{1}{W}\right) + o_X(1).
\]

\end{enumerate}
Since $\sum_{I \subseteq \{1, \dots, m\}} (-1)^{m - |I|} = 0$ (for $m \ge 1$) and $W(X) \to \infty$, the sum in (6.14) satisfies $O_{m, u_1, v_0}(W(X)^{-1}) + o_X(1) = o(1)$, proving (6.13) and (6.12).
\end{proof}

\begin{lemma}[{Freezing $W$ and capping small-prime valuations}]

Under the hypotheses and conclusions of Lemma 6.1, let $H_j(n) = \chi_j^*(n) n^{it_j}$, $g_j = F_j \overline{H_j}$, and $B_{W, j}$ be defined by (6.7)--(6.10) for each $1 \le j \le k$. Then
\begin{equation}
  \lim_{W \to \infty} \limsup_{X \to \infty} \left| \frac{1}{X} \sum_{n \in I \cap \mathbb{Z}} w(n) \left( \prod_{j=1}^k F_j(b_j(n)) - \prod_{j=1}^k B_{W, j}(b_j(n)) \right) \right| = 0.
\end{equation}

In particular, there exist fixed positive integers $W \ge K_0 \ge \max_j q_j$ and $J \ge 1$ (depending only on $\delta$, $k$, $M$, the forms, the fixed cell family, and $K_0$) such that, along the given sequence $X \to \infty$, letting $\mathcal{E}_{W, J}(n) := \mathbf{1}\{\forall 1 \le j \le k,\; \forall p \le W,\; v_p(b_j(n)) \le J\}$, we have
\begin{equation}
  \left| \frac{1}{X} \sum_{n \in I \cap \mathbb{Z}} w(n) \mathcal{E}_{W, J}(n) \left( \prod_{j=1}^k \chi_j^*(b_j(n)) g_j(S_W(b_j(n))) \right) \exp\!\left( i \sum_{j=1}^k t_j \log b_j(n) \right) \right| \ge \frac{\delta}{3}
\end{equation}
for all sufficiently large $X$.

\end{lemma}

\begin{proof}
To prove (6.21), suppose for a contradiction that there exist $\eta_0 > 0$ and a sequence $W_r \to \infty$ along which the $\limsup_{X \to \infty}$ in (6.21) exceeds $\eta_0$. By diagonal selection, we obtain a subsequence $X \to \infty$ and integers $W = W(X) \to \infty$ with $W(X) \le z(X)$ such that
\begin{equation}
  \left| \frac{1}{X} \sum_{n \in I \cap \mathbb{Z}} w(n) \left( \prod_{j=1}^k F_j(b_j(n)) - \prod_{j=1}^k B_{W(X), j}(b_j(n)) \right) \right| \ge \frac{\eta_0}{2}.
\end{equation}

Telescope the difference inside the sum as
\begin{equation}
  \prod_{j=1}^k F_j(b_j(n)) - \prod_{j=1}^k B_{W, j}(b_j(n)) = 2 \sum_{r=1}^k \left( \prod_{j < r} B_{W, j}(b_j(n)) \right) R_{W, r}(b_r(n)) \left( \prod_{j > r} F_j(b_j(n)) \right),
\end{equation}
where $R_{W, r} = (F_r - B_{W, r})/2$. For each $1 \le r \le k$, Lemma 6.2 ensures that every factor in the $r$-th summand has modulus at most $1$ and obeys exact fixed dilations by $F_j(d)$ once $W(X) \ge d$, while the distinguished factor $R_{W, r}$ satisfies the mixed-moment vanishing hypothesis (6.12). Proposition 3.1 therefore shows that each of the $k$ summands in (6.24) has normalized average $o(1)$ against $w$, contradicting (6.23). This establishes (6.21).

Now choose a fixed integer $W \ge K_0$ large enough that the $\limsup$ in (6.21) is strictly smaller than $\delta/3$. Then for all sufficiently large $X$, the correlation with $\prod_{j=1}^k B_{W, j}(b_j(n))$ has modulus at least $2\delta/3$. Factoring out the scalar $\prod_{j=1}^k \big(m_{X, j} \prod_{W < p \le z} \nu_{p, j}\big)$ --- whose modulus is at most $1$ --- can only preserve or increase the modulus, yielding
\[
  \left| \frac{1}{X} \sum_{n \in I \cap \mathbb{Z}} w(n) \left( \prod_{j=1}^k \chi_j^*(b_j(n)) g_j(S_W(b_j(n))) \right) \exp\!\left( i \sum_{j=1}^k t_j \log b_j(n) \right) \right| \ge \frac{2\delta}{3}.
\]

Finally, the density of integers $n \in [X, 2X]$ with $\mathcal{E}_{W, J}(n) = 0$ is bounded using the multiplicity bound $M_j$ and range $b_j(n) \le C_0 X$ by
\[
  \frac{1}{X} \sum_{j=1}^k \sum_{p \le W} M_j \left\lfloor \frac{C_0 X}{p^{J+1}} \right\rfloor \le C_0 \left( \sum_{j=1}^k M_j \right) \sum_{p \le W} p^{-(J+1)} \le C_0 \left( \sum_{j=1}^k M_j \right) W 2^{-(J+1)}.
\]

Fixing $J \ge 1$ large enough that this upper bound is at most $\delta/3$ gives (6.22). Setting the fixed exponent $e_p := 1 + \lceil \log_2 K_0 \rceil$ for each prime $p \le W$ (covering all varying conductors $q_j \le K_0$) and $Q_{W, J} := \prod_{p \le W} p^{J + e_p}$, on the event $\mathcal{E}_{W, J}(n) = 1$ the residue $b_j(n) \bmod Q_{W, J}$ determines both $v_p(b_j(n)) \le J$ and the $p$-free residue $(b_j(n)/p^{v_p(b_j(n))}) \bmod p^{e_p}$ for every $p \le W$ (since $J + e_p - v_p(b_j(n)) \ge e_p$). Multiplying modulo $p^{v_p(q_j)}$ by the modular inverses of the other conductor prime powers $\prod_{r \mid q_j,\, r \neq p} r^{v_r(b_j(n))}$ determines the full $q_j$-free unit part of $b_j(n)$ modulo $q_j$ by the Chinese remainder theorem. Because $W \ge K_0 \ge \max_j q_j$, the factor $\prod_{j=1}^k \chi_j^*(b_j(n)) g_j(S_W(b_j(n)))$ is completely determined by the residues of $b_1(n), \dots, b_k(n)$ modulo the fixed modulus $Q_{W, J}$.
\end{proof}

\begin{lemma}[{Disk-valued randomization and distance transfer}]

Let $b_1, \dots, b_k$ be fixed Beatty forms and let $M \ge 1$ be fixed. Suppose that for a fixed $\delta > 0$, along a sequence $X \to \infty$ we have subintervals $I \subset [X, 2X]$, periodic-and-cell weights $w = w_X : \mathbb{Z} \to \mathbb{D}$ of modulus $M$ on whose support $b_1, \dots, b_k$ are pairwise separated, and arbitrary multiplicative functions $f_j = f_{j, X} : \mathbb{N} \to \mathbb{D}$ ($1 \le j \le k$) satisfying
\begin{equation}
  \left| \frac{1}{X} \sum_{n \in I \cap \mathbb{Z}} w(n) \prod_{j=1}^k f_j(b_j(n)) \right| \ge \delta.
\end{equation}

Then there exist fixed positive integers $W_0, J_0$ (depending only on $\delta$, $k$, $M$, and the forms), a constant $K_1 = K_1(\delta, k, M, \alpha, \beta) \ge 1$, and, for each sufficiently large $X$ along the sequence, completely multiplicative phases $\omega_j = \omega_{j, X} : \mathbb{N} \to S^1$ ($1 \le j \le k$) and a periodic-and-cell weight $\widetilde{w} = \widetilde{w}_X : \mathbb{Z} \to \mathbb{D}$ of fixed modulus $M' := \mathrm{lcm}\big(M, \prod_{p \le W_0} p^{J_0+1}\big)$ (supported inside the support of $w$) such that
\begin{equation}
  \left| \frac{1}{X} \sum_{n \in I \cap \mathbb{Z}} \widetilde{w}(n) \prod_{j=1}^k \omega_j(b_j(n)) \right| \ge \frac{\delta}{2} \qquad \text{and} \qquad \max_{1 \le j \le k} D(f_j, \omega_j; X)^2 \le K_1.
\end{equation}

Moreover, if $\omega_j$ admits a primitive character $\chi_j$ of conductor $q_j \le K_0$ and real $t_j$ with $D(\omega_j, \chi_j n^{it_j}; X)^2 \le K_0$, then
\begin{equation}
  D(f_j, \chi_j n^{it_j}; X)^2 \le 2 K_1 + 2 K_0 + \sum_{p \mid q_j} \frac{2}{p} \ll_{\delta, k, M, K_0, \alpha, \beta} 1.
\end{equation}

\end{lemma}

\begin{proof}
First, for each $1 \le j \le k$, (6.25) implies $\sum_{n \in [X, 2X]} |f_j(b_j(n))| \ge \delta X$. Since $b_j(n) \in [1, C_0 X]$ and each integer $m \le C_0 X$ has at most $M_j$ preimages under $b_j$, we obtain
\[
  \frac{1}{C_0 X} \sum_{m \le C_0 X} |f_j(m)| \ge \frac{\delta}{C_0 M_j}.
\]

Since $|f_j| : \mathbb{N} \to [0, 1]$ is nonnegative and multiplicative, its pretentious distance to $n^{i\tau}$ is minimized at $\tau = 0$, so Hal\'asz's theorem in the form \cite[(3.6)]{Pou26a} (applied identically to \cite[(5.4), p. 16]{Pou26a}) yields a constant $K_2 = K_2(\delta, \alpha, \beta)$ such that
\begin{equation}
  \sum_{p \le X} \frac{1 - |f_j(p)|}{p} \le K_2 \qquad (1 \le j \le k).
\end{equation}

Fix integers $W_0 \ge 2$ and $J_0 \ge 1$ large enough in terms of $\delta$, $k$, and the forms that
\begin{equation}
  C_0 \left( \sum_{j=1}^k M_j \right) \left( W_0 2^{-(J_0 + 1)} + \sum_{p > W_0} \frac{1}{p^2} \right) \le \frac{\delta}{8}.
\end{equation}

Set $\mathcal{E}_{W_0, J_0}(n) := \mathbf{1}\{\forall j,\; \forall p \le W_0,\; v_p(b_j(n)) \le J_0\}$ and define the modified periodic-and-cell weight of fixed modulus $M' = \mathrm{lcm}\big(M, \prod_{p \le W_0} p^{J_0+1}\big)$ by
\[
  \widetilde{w}(n) := w(n) \mathcal{E}_{W_0, J_0}(n) \prod_{j=1}^k f_j(S_{W_0}(b_j(n))) \in \mathbb{D}.
\]

Let $\mathcal{G}$ be the set of $n \in I \cap \mathbb{Z}$ such that $\mathcal{E}_{W_0, J_0}(n) = 1$ and no $b_j(n)$ ($1 \le j \le k$) is divisible by $p^2$ for any prime $p > W_0$. By (6.29) and the multiplicity bound $M_j$, $|(I \cap \mathbb{Z}) \setminus \mathcal{G}| \le (\delta/8) X$.

Now construct random completely multiplicative phases $\omega_j : \mathbb{N} \to S^1$ ($1 \le j \le k$) as follows: set $\omega_j(p) := 1$ for all $p \le W_0$; for each pair $(j, p)$ with $1 \le j \le k$ and $p > W_0$, write $f_j(p) = r_{j, p} e^{i\theta_{j, p}}$ with $r_{j, p} = |f_j(p)| \in [0, 1]$ and draw an independent Rademacher sign $\sigma_{j, p} \in \{-1, +1\}$ uniformly at random, setting
\[
  \omega_j(p) := \exp\!\left( i(\theta_{j, p} + \sigma_{j, p} \arccos r_{j, p}) \right) \in S^1.
\]

Then $|\omega_j(p)| = 1$ deterministically and $\mathbb{E}[\omega_j(p)] = f_j(p)$. Because the random phases are mutually independent across both distinct sites $j$ and distinct primes $p > W_0$, for every $n \in \mathcal{G}$ each $R_{W_0}(b_j(n))$ is squarefree, whence
\[
  \mathbb{E}\!\left[ \prod_{j=1}^k \omega_j(b_j(n)) \right] = \prod_{j=1}^k \mathbb{E}[\omega_j(R_{W_0}(b_j(n)))] = \prod_{j=1}^k f_j(R_{W_0}(b_j(n))).
\]

Writing $C_X(\omega) := X^{-1} \sum_{n \in I \cap \mathbb{Z}} \widetilde{w}(n) \prod_{j=1}^k \omega_j(b_j(n))$, we have $|C_X(\omega)| \le (X + 1)/X = 1 + 1/X$ deterministically and, by (6.25) and the density bound on $(I \cap \mathbb{Z}) \setminus \mathcal{G}$,
\begin{equation}
  |\mathbb{E}[C_X(\omega)]| \ge \delta - \frac{2\delta}{8} = \frac{3\delta}{4}.
\end{equation}

Moreover, by the symmetric angle definition of $\omega_j(p)$, for every prime $p > W_0$ we have $\Re(f_j(p) \overline{\omega_j(p)}) = r_{j, p} \cos(\sigma_{j, p}\arccos r_{j, p}) = |f_j(p)|^2$ deterministically (independent of the Rademacher sign $\sigma_{j, p}$). Hence for every realization $\omega$, using $1 - |f_j(p)|^2 \le 2(1 - |f_j(p)|)$ and (6.28),
\[
  D(f_j, \omega_j; X)^2 = \sum_{p \le W_0} \frac{1 - \Re(f_j(p))}{p} + \sum_{W_0 < p \le X} \frac{1 - |f_j(p)|^2}{p} \le 2 \sum_{p \le W_0} \frac{1}{p} + 2 K_2 =: K_1.
\]

By (6.30), there exists a deterministic realization $(\omega_1, \dots, \omega_k)$ with $|C_X(\omega)| \ge 3\delta/4 > \delta/2$, which automatically satisfies $\max_{1 \le j \le k} D(f_j, \omega_j; X)^2 \le K_1$, proving (6.26).

Finally, for any $a \in \mathbb{D}$ and $b, c \in S^1$, the identity $2(1 - \Re(a \bar{c})) = (1 - |a|^2) + |a - c|^2$ together with $|a - c|^2 \le 2|a - b|^2 + 2|b - c|^2$ and $1 - |a|^2 \ge 0$ gives
\[
  2(1 - \Re(a \bar{c})) \le 2(1 - |a|^2) + 2|a - b|^2 + 2|b - c|^2 = 4(1 - \Re(a \bar{b})) + 4(1 - \Re(b \bar{c})),
\]
so $1 - \Re(a \bar{c}) \le 2(1 - \Re(a \bar{b})) + 2(1 - \Re(b \bar{c}))$ (matching \cite[p. 16]{Pou26a}). Applying this prime by prime for $p \le X$ with $p \nmid q_j$ (where $|\chi_j(p) p^{it_j}| = 1$) and bounding the finitely many primes $p \mid q_j$ trivially by $2/p$ yields (6.27).
\end{proof}

\section{\texorpdfstring{Phase Analysis on the Torus and the $O(X)$ Height Bound}{Phase Analysis on the Torus and the O(X) Height Bound}}

We now complete the proof of Theorem 1.4, establishing both the sharp individual height bound $\max_j |t_j| \ll X$ for rationally independent slopes $1, \alpha_1, \dots, \alpha_k$ (together with its sharpness witness for all $k \ge 2$) and the general orbit-subtorus moment-polynomial inverse criterion for arbitrary fixed real slopes without proportional collisions.

\subsection{Reduction to a small cell on the orbit-closure torus}

Let $b_j(n) = \lfloor \alpha_j n + \beta_j \rfloor$ ($1 \le j \le k$) be fixed Beatty forms. By Lemmas 6.4, 6.1, and 6.3, starting from a large correlation (6.25) of varying disk-valued multiplicative functions $f_j : \mathbb{N} \to \mathbb{D}$ against a fixed-modulus periodic-and-cell weight $w$ (on whose support the sites are separated), we obtain bounded conductors $q_j \le K_0$, heights $|t_j| \le X^A$ with $D(f_j, \chi_j n^{it_j}; X)^2 \ll 1$, a fixed modulus $Q \ge 1$ (combining $M'$ and $Q_{W, J}$), and a varying weight $W_X(n) \in \mathbb{D}$ determined solely by $n \bmod Q$, the residues $b_j(n) \bmod Q$, and the fixed cell condition, such that
\begin{equation}
  \left| \frac{1}{X} \sum_{n \in I \cap \mathbb{Z}} W_X(n) \exp\!\left( i \sum_{j=1}^k t_j \log b_j(n) \right) \right| \ge \frac{\delta}{6}
\end{equation}
for all sufficiently large $X$ along the sequence. (Note that $W_X(n)$ takes values in $\mathbb{D}$ on a fixed finite set of residue classes; by passing to a subsequence we may assume that the complex value assigned to each residue class converges.)

Let $1, \omega_1, \dots, \omega_b$ ($b \ge 0$) be a $\mathbb{Q}$-basis of $\mathrm{span}_{\mathbb{Q}}(1, \alpha_1, \dots, \alpha_k, \gamma_1, \dots, \gamma_s)$, where $\gamma_1, \dots, \gamma_s$ are any fixed auxiliary slopes entering the cell family of $w$; in the rationally independent case for $1, \alpha_1, \dots, \alpha_k$, we extend $1, \alpha_1, \dots, \alpha_k$ to this basis by taking $\omega_j = \alpha_j$ for $1 \le j \le k$ (so $b = k$ when $s = 0$). Choose a fixed positive integer $D_0 \ge 1$ clearing all denominators in the rational linear representations of $\alpha_j / Q$ ($1 \le j \le k$) and $\gamma_r$ ($1 \le r \le s$) in the basis $1, \omega_1, \dots, \omega_b$ (and divisible by $Q$). Writing $n = D_0 m + a_0$ with $0 \le a_0 < D_0$ and $m$ running over the scaled subinterval $I_{a_0} := \{m \in \mathbb{Z} : D_0 m + a_0 \in I\} \subset [X/D_0 - 1, 2X/D_0]$, we have for every $1 \le j \le k$:
\begin{equation}
  \frac{\alpha_j(D_0 m + a_0) + \beta_j}{Q} = \sum_{\nu=1}^b c_{j, \nu} (\omega_\nu m) + \gamma_{j, a_0} \pmod 1
\end{equation}
for fixed integers $c_{j, \nu} \in \mathbb{Z}$ and fixed real numbers $\gamma_{j, a_0}$. Define the free rotation vector
\begin{equation}
  y(m) := (\{\omega_1 m\}, \dots, \{\omega_b m\}) \in [0, 1)^b = \mathbb{T}^b.
\end{equation}

Because $1, \omega_1, \dots, \omega_b$ are linearly independent over $\mathbb{Q}$, Weyl's equidistribution theorem implies that $y(m)$ equidistributes with respect to Haar probability measure on $\mathbb{T}^b$ along every interval of diverging length (and jointly, $((D_0 m + a_0)/X, y(m))$ equidistributes on $[u_-, u_+] \times \mathbb{T}^b$ as $m$ runs over $D_0 m + a_0 \in [u_- X, u_+ X]$).

Cut the open cube $(0, 1)^b$ along the finitely many affine hyperplanes where any coordinate of (7.2), of $Q$ times (7.2), or of the auxiliary cell boundaries $\gamma_r(D_0 m + a_0) + \eta_r$ hits an integer or cell face, and refine the resulting finite polyhedral decomposition (if $b \ge 1$) into finitely many convex polyhedral cells $\mathcal{C}$ such that every coordinate projection of $\mathcal{C}$ has diameter strictly less than $1/4$. (If an entire component of the orbit lies identically on one of the cutting hyperplanes, which occurs only when $b = 0$ or when some linear combination in (7.2) is identically an integer independent of $m$, evaluate the floor there directly; all remaining lower-dimensional hyperplane intersections have $b$-dimensional Lebesgue measure zero and contribute $o(X)$ by equidistribution.)

On each surviving cell $\mathcal{C}$ and residue class $a_0 \bmod D_0$, the residues $b_j(D_0 m + a_0) \bmod Q$ are constant (so the weight $W_X(D_0 m + a_0)$ takes a single complex value $c_{X, a_0, \mathcal{C}} \in \mathbb{D}$ on $\mathcal{C}$), and the normalized offset
\begin{equation}
  q_j(y) := \frac{\beta_j - \{\alpha_j(D_0 m + a_0) + \beta_j\}}{\alpha_j} = \frac{b_j(D_0 m + a_0)}{\alpha_j} - (D_0 m + a_0)
\end{equation}
is an exact real affine function of $y = y(m) \in \mathcal{C}$:
\begin{equation}
  q_j(y) = q_j^{(0)} + \sum_{\nu=1}^b \lambda_{j, \nu} y_\nu \qquad (y \in \mathcal{C}).
\end{equation}

In particular, when $1, \alpha_1, \dots, \alpha_k$ are rationally independent (so $\omega_j = \alpha_j$ for $1 \le j \le k$), we have $c_{j, \nu} = (D_0 / Q) \delta_{j, \nu}$ ($1 \le j \le k$, $1 \le \nu \le b$) and, on every refined cell $\mathcal{C}$ of width $< 1/4$, the fractional part $\{\alpha_j(D_0 m + a_0) + \beta_j\}$ is affine in $y_j$ alone with slope $D_0$, so
\begin{equation}
  q_j(y) = \widetilde{\beta}_j - \frac{D_0}{\alpha_j} y_j \qquad (y \in \mathcal{C}),
\end{equation}
where $\widetilde{\beta}_j$ is constant on $\mathcal{C}$.

By the pigeonhole principle applied to the finitely many pairs $(a_0, \mathcal{C})$, and discarding the modulus-at-most-one constant $c_{X, a_0, \mathcal{C}}$, (7.1) implies that there exist a fixed class $a_0 \bmod D_0$, a fixed cell $\mathcal{C} \subset (0, 1)^b$ of coordinate widths $< 1/4$, and a fixed $\delta_1 > 0$ such that
\begin{equation}
  \left| \frac{1}{X} \sum_{m \in I_{a_0}} \mathbf{1}_{\mathcal{C}}(y(m)) \exp\!\left( i \sum_{j=1}^k t_j \log b_j(D_0 m + a_0) \right) \right| \ge \delta_1
\end{equation}
along a subsequence $X \to \infty$ (where by further subselection we may assume the normalized interval $I / X$ converges to a fixed subinterval $[u_-, u_+] \subset [1, 2]$ of length $u_+ - u_- \ge \delta_1$).

\begin{lemma}[{Uniform Taylor expansion of the logarithmic phase on $\mathcal{C}$}]

Set $u = u(m) := (D_0 m + a_0)/X \in [1, 2]$ and $D := \lceil A \rceil$. For all $m \in I_{a_0}$ with $y(m) \in \mathcal{C}$ and all sufficiently large $X$,
\begin{equation}
  \sum_{j=1}^k t_j \log b_j(D_0 m + a_0) = \sum_{j=1}^k t_j \log(\alpha_j X) + \left( \sum_{j=1}^k t_j \right) \log u + \sum_{a=1}^D \frac{(-1)^{a+1}}{a X^a u^a} \sum_{j=1}^k t_j q_j(y(m))^a + O(X^{-1}),
\end{equation}
where the implied constant depends only on the forms and $A$.

\end{lemma}

\begin{proof}
By (7.4), $b_j(D_0 m + a_0) = \alpha_j (D_0 m + a_0 + q_j(y)) = \alpha_j X u \big(1 + q_j(y)/(Xu)\big)$. Since $u \in [1, 2]$ and $|q_j(y)| \le (|\beta_j| + 1)/\alpha_j \ll 1$ uniformly on $\mathcal{C}$, expanding $\log(1 + q_j(y)/(Xu))$ to order $D$ gives remainder $O\big((|q_j(y)|/X)^{D+1}\big) = O(X^{-D-1})$. Multiplying by $t_j$ (with $|t_j| \le X^A$) and summing over $1 \le j \le k$ gives total error $O(X^{A - D - 1}) = O(X^{-1})$ since $D = \lceil A \rceil \ge A$.
\end{proof}

For each $0 \le a \le D$, define the \emph{moment polynomial} on $\mathcal{C}$ by
\begin{equation}
  M_a(y) := \frac{1}{X^a} \sum_{j=1}^k t_j q_j(y)^a \qquad (y \in \mathbb{R}^b).
\end{equation}

Write $\phi_0(u) := \log u$ and $\phi_a(u) := \frac{(-1)^{a+1}}{a} u^{-a}$ for $1 \le a \le D$. Pulling the constant phase $\sum_{j=1}^k t_j \log(\alpha_j X)$ outside the absolute value in (7.7) and absorbing the $O(X^{-1})$ error into the sum, (7.7) becomes
\begin{equation}
  \left| \frac{1}{X} \sum_{m \in I_{a_0}} \mathbf{1}_{\mathcal{C}}(y(m)) \exp\!\left( i \Phi_X(u(m), y(m)) \right) \right| \ge \frac{\delta_1}{2}, \qquad \Phi_X(u, y) := \sum_{a=0}^D M_a(y) \phi_a(u).
\end{equation}

Expand each polynomial $M_a(y)$ into its homogeneous components of degrees $0 \le d \le a$ (with $d = 0$ for $a = 0$), and write
\begin{equation}
  \Phi_X(u, y) = \sum_{\gamma \in \Gamma} c_\gamma P_{d_\gamma}(y) \phi_{a_\gamma}(u),
\end{equation}
where $\Gamma$ is the finite index set of all pairs $(a, \mathbf{m})$ with $0 \le a \le D$ and multi-index $\mathbf{m} \in \mathbb{Z}_{\ge 0}^b$ of total degree $d = |\mathbf{m}| \le a$, $P_{d_\gamma}(y) = y^{\mathbf{m}}$ is the corresponding monomial, and $c_\gamma = c_\gamma(X) \in \mathbb{R}$ is its coefficient in $M_{a_\gamma}(y)$. Notice that every coefficient satisfies $|c_\gamma| \ll X^{A - a_\gamma} \le X^A$.

Our central claim is that \textbf{every coefficient $c_\gamma(X)$ is uniformly $O(1)$ along the sequence $X \to \infty$}. Suppose for a contradiction that $\max_{\gamma \in \Gamma} |c_\gamma(X)| \to \infty$ along a subsequence. First pass to a subsequence along which, for every $\gamma \in \Gamma$ and every integer $0 \le h \le \lceil A \rceil + 1$, the ratio $c_\gamma(X) / X^h$ converges in the extended real line $[-\infty, +\infty]$ (handling any alternating growth rates cleanly before selecting orders). Then partition $\Gamma = \Gamma_{\mathrm{bdd}} \sqcup \Gamma_{\mathrm{div}}$ so that:
\begin{itemize}
\item For $\gamma \in \Gamma_{\mathrm{bdd}}$, $c_\gamma(X)$ converges to a finite limit as $X \to \infty$.
\item For $\gamma \in \Gamma_{\mathrm{div}}$ (which is nonempty), $|c_\gamma(X)| \to \infty$, and taking $h_\gamma \ge 0$ to be the least nonnegative integer for which $c_\gamma(X)/X^{h_\gamma + 1}$ has a finite limit $\kappa_\gamma \in \mathbb{R}$ (which exists since $|c_\gamma(X)| \ll X^A$), we have simultaneously
\begin{equation}
  \frac{|c_\gamma(X)|}{X^{h_\gamma}} \longrightarrow \infty \qquad \text{and} \qquad \frac{c_\gamma(X)}{X^{h_\gamma + 1}} \longrightarrow \kappa_\gamma \in \mathbb{R} \qquad (\gamma \in \Gamma_{\mathrm{div}}).
\end{equation}

Define the differencing order and top amplitude scale by
\begin{equation}
  r := \max_{\gamma \in \Gamma_{\mathrm{div}}} (d_\gamma + h_\gamma) \ge 0, \qquad \Lambda_X := \max_{\substack{\gamma \in \Gamma_{\mathrm{div}} \\ d_\gamma + h_\gamma = r}} \frac{|c_\gamma(X)|}{X^{h_\gamma}}.
\end{equation}

By (7.12), we have $\Lambda_X \to \infty$ and $\Lambda_X = O(X)$. Passing to one last subsequence, every normalized top-order coefficient
\begin{equation}
  \widetilde{c}_\gamma := \lim_{X \to \infty} \frac{c_\gamma(X)}{\Lambda_X X^{h_\gamma}} \in [-1, 1] \qquad (\gamma \in \Gamma_{\mathrm{div}},\; d_\gamma + h_\gamma = r)
\end{equation}
exists, and at least one $\widetilde{c}_\gamma$ has modulus $1$.

\end{itemize}
\begin{lemma}[{Iterated van der Corput differencing and continuous bounded profile}]

Let $r \ge 0$ be defined by (7.13). For every fixed integer $L \ge 1$ and every fixed tuple $\mathbf{l} = (l_1, \dots, l_r) \in \{1, \dots, L\}^r$, let $\delta_i \in (-1/2, 1/2)^b$ ($1 \le i \le r$) be the unique centered residue of $l_i \omega \pmod 1$, and define the cube-support cell
\begin{equation}
  \mathcal{C}_{\mathbf{l}} := \bigcap_{S \subseteq \{1, \dots, r\}} \left( \mathcal{C} - \sum_{i \in S} \delta_i \right) \subset \mathcal{C},
\end{equation}
where the shifts are taken in $\mathbb{R}^b$ (so $\mathcal{C}_{\mathbf{l}} = \emptyset$ whenever any $|\delta_{i, \nu}| \ge 1/4$). Then:
\begin{enumerate}
\item For every $m \in I_{a_0}$ such that $y(m + \sum_{i \in S} l_i) \in \mathcal{C}$ for all $S \subseteq \{1, \dots, r\}$, we have $y(m) \in \mathcal{C}_{\mathbf{l}}$ and $y(m + \sum_{i \in S} l_i) = y(m) + \sum_{i \in S} \delta_i$ in $\mathbb{R}^b$ with zero wraparound.
\item On $[u_-, u_+] \times \overline{\mathcal{C}_{\mathbf{l}}}$, the $r$-fold finite difference $\Delta_{\mathbf{l}} \Phi_X(m) := \sum_{S \subseteq \{1, \dots, r\}} (-1)^{r - |S|} \Phi_X\big(u(m + \sum_{i \in S} l_i), y(m + \sum_{i \in S} l_i)\big)$ satisfies
\begin{equation}
  \Delta_{\mathbf{l}} \Phi_X(m) = \Lambda_X \psi_{\mathbf{l}, X}(u(m)) + B_{\mathbf{l}}(u(m), y(m)) + o_{\mathbf{l}, X}(1)
\end{equation}
uniformly in $m$, where $B_{\mathbf{l}} : [1, 2] \times \overline{\mathcal{C}} \to \mathbb{R}$ is a continuous function independent of $X$, and $\psi_{\mathbf{l}, X} : [1, 2] \to \mathbb{R}$ is the smooth function
\begin{equation}
  \psi_{\mathbf{l}, X}(u) := \sum_{\substack{\gamma \in \Gamma_{\mathrm{div}} \\ d_\gamma + h_\gamma = r}} \frac{c_\gamma(X)}{\Lambda_X X^{h_\gamma}} D_0^{h_\gamma} \phi_{a_\gamma}^{(h_\gamma)}(u) \sum_{\substack{J \subseteq \{1, \dots, r\} \\ |J| = d_\gamma}} D^{d_\gamma} P_{d_\gamma}[\delta_i : i \in J] \prod_{i \notin J} l_i,
\end{equation}
with $D^d P_d[\delta_{i_1}, \dots, \delta_{i_d}] := \Delta_{\delta_{i_1}} \cdots \Delta_{\delta_{i_d}} P_d$ denoting the symmetric $d$-linear polarization of the homogeneous degree-$d$ monomial $P_d$ (and $D^0 P_0 = 1$). As $X \to \infty$ (with $\mathbf{l}$ fixed), $\psi_{\mathbf{l}, X}$ converges in $C^\infty([1, 2])$ to the limiting analytic function
\begin{equation}
  \psi_{\mathbf{l}}(u) := \sum_{\substack{\gamma \in \Gamma_{\mathrm{div}} \\ d_\gamma + h_\gamma = r}} \widetilde{c}_\gamma D_0^{h_\gamma} \phi_{a_\gamma}^{(h_\gamma)}(u) \sum_{\substack{J \subseteq \{1, \dots, r\} \\ |J| = d_\gamma}} D^{d_\gamma} P_{d_\gamma}[\delta_i : i \in J] \prod_{i \notin J} l_i.
\end{equation}

\end{enumerate}
\end{lemma}

\begin{proof}
For part (1), if $y(m + \sum_{i \in S} l_i)$ and $y(m + \sum_{i \in S} l_i + l_j)$ both lie in $\mathcal{C} \subset (0, 1)^b$, then since every coordinate projection of $\mathcal{C}$ has diameter strictly less than $1/4$, their coordinate difference lies in $(-1/4, 1/4)$ and is congruent to $l_j \omega_\nu \pmod 1$; hence it equals the unique centered residue $\delta_{j, \nu} \in (-1/2, 1/2)$ with no wraparound. Induction on $|S|$ yields $y(m + \sum_{i \in S} l_i) = y(m) + \sum_{i \in S} \delta_i \in \mathcal{C}$ for every $S \subseteq \{1, \dots, r\}$, which is equivalent to $y(m) \in \mathcal{C}_{\mathbf{l}}$.

For part (2), note that shifting $m \mapsto m + l_i$ shifts $u(m) \mapsto u(m) + D_0 l_i / X$ and $y(m) \mapsto y(m) + \delta_i$. By induction on $r$ from the single-step product rule $\Delta_l(F G)(m) = (\Delta_l F)(m) G(m + l) + F(m) (\Delta_l G)(m)$, the exact discrete Leibniz rule for each term $P_{d_\gamma}(y) \phi_{a_\gamma}(u)$ in (7.11) reads
\begin{equation}
  \Delta_{\mathbf{l}} \big( P_{d_\gamma}(y) \phi_{a_\gamma}(u) \big) = \sum_{J \subseteq \{1, \dots, r\}} \big( \Delta_{J, \delta} P_{d_\gamma}(y) \big) \cdot \left( \Delta_{J^c, D_0 l / X} \phi_{a_\gamma}\!\left( u + \frac{D_0}{X} \sum_{i \in J} l_i \right) \right).
\end{equation}

Because $P_{d_\gamma}$ is a polynomial of total degree $d_\gamma$, every difference $\Delta_{J, \delta} P_{d_\gamma}$ with $|J| > d_\gamma$ vanishes identically. For each $J$ with $|J| \le d_\gamma$, we have $|J^c| = r - |J| \ge r - d_\gamma$, and Taylor expansion of the smooth function $\phi_{a_\gamma}$ on $[1, 2]$ around $u$ gives
\begin{equation}
\begin{aligned}
  \Delta_{J^c, D_0 l / X} \phi_{a_\gamma}\!\left( u + \frac{D_0}{X} \sum_{i \in J} l_i \right)
  &= \left( \frac{D_0}{X} \right)^{r - |J|} \left( \prod_{i \notin J} l_i \right) \phi_{a_\gamma}^{(r - |J|)}(u) \\
  &\quad + \left( \frac{D_0}{X} \right)^{r - |J| + 1} E_{a_\gamma, J, \mathbf{l}}(u) + O_{\mathbf{l}}\!\left( X^{-(r - |J| + 2)} \right),
\end{aligned}
\end{equation}
where $E_{a_\gamma, J, \mathbf{l}}(u)$ is a smooth polynomial-in-$l_i$ multiple of $\phi_{a_\gamma}^{(r - |J| + 1)}(u)$. Now classify all terms in (7.19)--(7.20) after multiplying by $c_\gamma(X)$:
\begin{itemize}
\item If $\gamma \in \Gamma_{\mathrm{bdd}}$, then $c_\gamma(X)$ converges, so all terms with $|J| = r$ (when $d_\gamma \ge r$) converge uniformly to continuous functions of $(u, y)$, while terms with $|J| < r$ are $O_{\mathbf{l}}(X^{-1}) = o_{\mathbf{l}, X}(1)$.
\item If $\gamma \in \Gamma_{\mathrm{div}}$ with $d_\gamma + h_\gamma \le r - 1$, then for every $|J| \le d_\gamma$ we have $r - |J| \ge r - d_\gamma \ge h_\gamma + 1$, so by (7.12), $c_\gamma(X) / X^{r - |J|}$ converges to a finite limit (if $r - |J| = h_\gamma + 1$) or vanishes (if $r - |J| > h_\gamma + 1$). All such contributions therefore converge uniformly to a continuous function of $(u, y)$.
\item If $\gamma \in \Gamma_{\mathrm{div}}$ with $d_\gamma + h_\gamma = r$:
\item For $|J| < d_\gamma$, we have $r - |J| \ge h_\gamma + 1$, so again $c_\gamma(X) / X^{r - |J|}$ converges to a finite limit or $0$, contributing to the continuous bounded profile $B_{\mathbf{l}}(u, y)$.
\item For $|J| = d_\gamma$, we have $r - |J| = h_\gamma$, and $\Delta_{J, \delta} P_{d_\gamma}(y) = D^{d_\gamma} P_{d_\gamma}[\delta_i : i \in J]$ is constant in $y$. The first term of (7.20) multiplied by $c_\gamma(X)$ equals $\Lambda_X$ times the corresponding summand of $\psi_{\mathbf{l}, X}(u)$ in (7.17) identically; the second term of (7.20) has prefactor $c_\gamma(X) / X^{h_\gamma + 1} \to \kappa_\gamma$, contributing to $B_{\mathbf{l}}(u, y)$; and the third term is $O_{\mathbf{l}}(X^{-1})$.
\end{itemize}
(When $r = 0$, every $\gamma \in \Gamma_{\mathrm{div}}$ has $d_\gamma = h_\gamma = 0$, so $P_{d_\gamma} = 1$, $\mathcal{C}_{\mathbf{l}} = \mathcal{C}$, and (7.16)--(7.18) hold directly without differencing.) Summing all contributions proves (7.16)--(7.17), and $C^\infty([1, 2])$ convergence $\psi_{\mathbf{l}, X} \to \psi_{\mathbf{l}}$ follows immediately from (7.14) because the basis functions $\phi_{a_\gamma}^{(h_\gamma)}$ are fixed and smooth on $[1, 2]$.
\end{proof}

\begin{lemma}[{Density-one non-degeneracy of the leading phase $\psi_{\mathbf{l}}$}]

Let $\psi_{\mathbf{l}}(u)$ be the limiting analytic function in (7.18). As $L \to \infty$, the proportion of tuples $\mathbf{l} = (l_1, \dots, l_r) \in \{1, \dots, L\}^r$ for which $\psi_{\mathbf{l}} \equiv 0$ identically on $[1, 2]$ tends to zero:
\begin{equation}
  \lim_{L \to \infty} \frac{1}{L^r} \#\big\{ \mathbf{l} \in \{1, \dots, L\}^r : \psi_{\mathbf{l}} \equiv 0 \text{ on } [1, 2] \big\} = 0.
\end{equation}

In particular, on a density-$1$ set of tuples $\mathbf{l} \in \{1, \dots, L\}^r$, either $\mathcal{C}_{\mathbf{l}} = \emptyset$ or $\psi_{\mathbf{l}}$ is a nonzero real linear combination of $\log u$ and negative powers $u^{-m}$ ($m \ge 1$).

\end{lemma}

\begin{proof}
If $r = 0$, then every $\gamma \in \Gamma_{\mathrm{div}}$ has $d_\gamma = h_\gamma = 0$, so $\psi(u) = \sum_{a=0}^D \widetilde{c}_{a, 0} \phi_a(u)$ with at least one coefficient of modulus $1$; since $\log u, u^{-1}, \dots, u^{-D}$ are linearly independent on $[1, 2]$, $\psi \not\equiv 0$ deterministically.

Now assume $r \ge 1$. Group the surviving terms in (7.18) by their pair $(d, a)$ with $d + h = r$:
\begin{equation}
  \psi_{\mathbf{l}}(u) = \sum_{d=0}^r \sum_{a = \max(d, 0)}^D D_0^{r-d} \phi_a^{(r-d)}(u) \sum_{\substack{J \subseteq \{1, \dots, r\} \\ |J| = d}} D^d \widetilde{P}_{d, a}[\delta_i : i \in J] \prod_{i \notin J} l_i,
\end{equation}
where $\widetilde{P}_{d, a}(y) := \sum_{\gamma : d_\gamma = d,\, a_\gamma = a} \widetilde{c}_\gamma P_{d_\gamma}(y)$ (setting $\widetilde{c}_\gamma := 0$ for any $\gamma \notin \Gamma_{\mathrm{div}}$ or with $d_\gamma + h_\gamma < r$) is a homogeneous polynomial of degree $d$ in $y \in \mathbb{R}^b$ (zero when $a = 0, d \ge 1$). By (7.14), at least one polynomial $\widetilde{P}_{d, a}$ is nonzero. Let $d_{\min} \in \{0, \dots, r\}$ be the \textbf{smallest} degree $d$ for which there exists some $a$ with $\widetilde{P}_{d, a} \not\equiv 0$, and put $h_{\max} := r - d_{\min}$.

Rescale the integer steps by writing $x_i := l_i / L \in (0, 1]$. Then each degree-$d$ summand in (7.22) carries the exact factor $L^{r - d}$, so dividing (7.22) by $L^{h_{\max}} = L^{r - d_{\min}}$ isolates the unique degree $d = d_{\min}$ as the leading $L$-power:
\begin{equation}
  L^{-h_{\max}} \psi_{\mathbf{l}}(u) = D_0^{h_{\max}} \sum_{a = d_{\min}}^D \phi_a^{(h_{\max})}(u) \, Q_{d_{\min}, a}(x_1, \dots, x_r; \delta_1, \dots, \delta_r) + O\!\left( \frac{1}{L} \right),
\end{equation}
uniformly in $u \in [1, 2]$, where
\begin{equation}
  Q_{d_{\min}, a}(x_1, \dots, x_r; \delta_1, \dots, \delta_r) := \sum_{\substack{J \subseteq \{1, \dots, r\} \\ |J| = d_{\min}}} D^{d_{\min}} \widetilde{P}_{d_{\min}, a}[\delta_i : i \in J] \prod_{i \notin J} x_i.
\end{equation}

Within this single fixed differentiation order $h_{\max} = r - d_{\min}$, the functions $\phi_a^{(h_{\max})}(u)$ ($d_{\min} \le a \le D$) are strictly linearly independent on $[1, 2]$: for $a = 0$ (which can enter only if $d_{\min} = 0$), $\phi_0^{(0)}(u) = \log u$ and $\phi_0^{(h)}(u) = (-1)^{h-1}(h-1)! u^{-h}$ ($h \ge 1$), whereas for $1 \le a \le D$, $\phi_a^{(h)}(u) = (-1)^{a+h+1} \frac{(a + h - 1)!}{a!} u^{-a-h}$, yielding pairwise distinct exponents $-a - h_{\max}$ all strictly less than $-h_{\max}$. Pick an index $a^*$ with $\widetilde{P}_{d_{\min}, a^*} \not\equiv 0$. Since symmetric polarization is injective on homogeneous polynomials ($D^d \widetilde{P}[v, \dots, v] = d! \widetilde{P}(v)$), choosing $v \in (-1/2, 1/2)^b$ with $\widetilde{P}_{d_{\min}, a^*}(v) \neq 0$ and setting $\delta_1 = \dots = \delta_r = v$ and $x_1 = \dots = x_r = 1/2$ gives $Q_{d_{\min}, a^*} = \binom{r}{d_{\min}} 2^{-(r - d_{\min})} d_{\min}! \widetilde{P}_{d_{\min}, a^*}(v) \neq 0$. Thus $Q_{d_{\min}, a^*}$ is a \textbf{nonzero} polynomial on $[0, 1]^r \times [-1/2, 1/2]^{rb}$.

By linear independence of the functions $\{\phi_a^{(h_{\max})}\}$ on $[1, 2]$, there exists a smooth test functional $\Lambda^*$ (e.g., evaluation of a fixed linear combination at finitely many points in $[1, 2]$) annihilating $\phi_a^{(h_{\max})}$ for all $a \neq a^*$ and taking value $1$ on $\phi_{a^*}^{(h_{\max})}$. Applying $\Lambda^*$ to (7.23) shows that if $\psi_{\mathbf{l}} \equiv 0$, then $|Q_{d_{\min}, a^*}(l_1/L, \dots, l_r/L; \delta_1, \dots, \delta_r)| \le C_1 / L$ for a constant $C_1$ independent of $L$. Since $1, \omega_1, \dots, \omega_b$ are linearly independent over $\mathbb{Q}$, the pairs $(l_i/L, \delta_i)$ ($1 \le i \le r$) equidistribute jointly with respect to Lebesgue measure on $[0, 1]^r \times (-1/2, 1/2)^{rb}$ as $L \to \infty$. Because the zero set of a nonzero real polynomial has Lebesgue measure zero, for every $\eta > 0$ the open slab $\{|Q_{d_{\min}, a^*}| < \eta\}$ has measure tending to $0$ as $\eta \downarrow 0$. Consequently, the proportion of tuples $\mathbf{l} \in \{1, \dots, L\}^r$ with $|Q_{d_{\min}, a^*}| \le C_1 / L$ tends to $0$ as $L \to \infty$. This proves (7.21).
\end{proof}

\begin{lemma}[{Bump approximation and second-derivative cancellation with linear twists}]

Fix any tuple $\mathbf{l} \in \{1, \dots, L\}^r$ such that $\mathcal{C}_{\mathbf{l}} \neq \emptyset$ and $\psi_{\mathbf{l}} \not\equiv 0$ on $[1, 2]$. Then, along our subsequence $X \to \infty$,
\begin{equation}
  \frac{1}{X} \sum_{m \in I_{a_0}} \mathbf{1}_{\mathcal{C}_{\mathbf{l}}}(y(m)) \exp\!\left( i \Delta_{\mathbf{l}} \Phi_X(m) \right) = o_{\mathbf{l}, X}(1).
\end{equation}

\end{lemma}

\begin{proof}
By Lemma 7.2, up to $o_{\mathbf{l}, X}(1)$ error (arising from the $o_{\mathbf{l}, X}(1)$ remainder in (7.16) and the $O(L)$ boundary indices near the ends of $I_{a_0}$), the left-hand side of (7.25) equals
\[
  S_X(\mathbf{l}) := \frac{1}{X} \sum_{m \in I_{a_0}} \mathbf{1}_{\mathcal{C}_{\mathbf{l}}}(y(m)) e^{i B_{\mathbf{l}}(u(m), y(m))} \exp\!\left( i \Lambda_X \psi_{\mathbf{l}, X}(u(m)) \right).
\]

Fix any $\varepsilon > 0$. Because $\mathcal{C}_{\mathbf{l}}$ in (7.15) is a finite intersection of shifted open convex polytopes in $(0, 1)^b$, its boundary in $\mathbb{T}^b$ has $b$-dimensional Haar measure zero. Hence there exist continuous functions $\phi_-, \phi_+ : \mathbb{T}^b \to [0, 1]$ with $\mathrm{supp}(\phi_-)$ compactly contained inside $\mathcal{C}_{\mathbf{l}}$ satisfying $\phi_- \le \mathbf{1}_{\mathcal{C}_{\mathbf{l}}} \le \phi_+$ pointwise and $\int_{\mathbb{T}^b} (\phi_+ - \phi_-) \, dy < \varepsilon$. By Weyl equidistribution of $y(m)$ on $\mathbb{T}^b$,
\[
\begin{aligned}
  \frac{1}{X} \sum_{m \in I_{a_0}} \big| \mathbf{1}_{\mathcal{C}_{\mathbf{l}}}(y(m)) - \phi_-(y(m)) \big|
  &\le \frac{1}{X} \sum_{m \in I_{a_0}} \big(\phi_+(y(m)) - \phi_-(y(m))\big) \\
  &\longrightarrow \frac{u_+ - u_-}{D_0} \int_{\mathbb{T}^b} (\phi_+ - \phi_-) \, dy < \varepsilon.
\end{aligned}
\]

Next, extending the product $(u, y) \mapsto \phi_-(y) e^{i B_{\mathbf{l}}(u, y)}$ by zero outside $\mathrm{supp}(\phi_-) \subset \mathcal{C}_{\mathbf{l}}$ (which is continuous on $[1, 2] \times \mathbb{T}^b$ since $\phi_-$ vanishes outside $\mathcal{C}_{\mathbf{l}}$), apply the Stone--Weierstrass theorem on $[1, 2] \times \mathbb{T}^b$ to approximate it uniformly within $\varepsilon$ by a finite trigonometric-smooth sum
\[
  \sum_{\nu=1}^N g_\nu(u) e^{2\pi i \, \xi_\nu \cdot y} \qquad \big(g_\nu \in C^1([1, 2]),\; \xi_\nu \in \mathbb{Z}^b\big).
\]

Since $y(m) \equiv \omega m \pmod{\mathbb{Z}^b}$, each character $e^{2\pi i \, \xi_\nu \cdot y(m)} = e^{2\pi i (\xi_\nu \cdot \omega) m}$ is a pure linear twist in $m$. By partial summation to remove the $C^1$ amplitude $g_\nu(u(m))$ (at cost $O_\nu(1)$ in total variation), it suffices to show that for every fixed $\xi \in \mathbb{R}$ and every fixed subinterval $J \subset [u_-, u_+]$,
\begin{equation}
  \frac{1}{X} \sum_{D_0 m + a_0 \in X J} \exp\!\left( i \big( \Lambda_X \psi_{\mathbf{l}, X}(u(m)) + 2\pi \xi m \big) \right) = o_{\mathbf{l}, \xi, X}(1).
\end{equation}

By Lemma 7.3, $\psi_{\mathbf{l}}(u)$ is a nonzero real linear combination of $\log u$ and negative powers $u^{-1}, \dots, u^{-(D + r)}$. Its second derivative
\[
  \psi_{\mathbf{l}}''(u) = -\gamma_0 u^{-2} + \sum_{s=1}^{D + r} s(s + 1) \gamma_s u^{-s - 2}
\]
is therefore a nonzero analytic function on $[1, 2]$ (as $u^{-2}, u^{-3}, \dots, u^{-D-r-2}$ are linearly independent), possessing at most finitely many zeros in $[1, 2]$ (indeed at most $D + r$ zeros). Fix $\eta > 0$ and excise open $\eta$-neighborhoods of these finitely many zeros from $J$ (total length $O_{D, r}(\eta)$). On each of the finitely many remaining closed subintervals $J'$, there exist constants $0 < c_{\mathbf{l}, \eta} \le C_{\mathbf{l}, \eta} < \infty$ such that $c_{\mathbf{l}, \eta} \le |\psi_{\mathbf{l}}''(u)| \le C_{\mathbf{l}, \eta}$ for all $u \in J'$. Since $\psi_{\mathbf{l}, X} \to \psi_{\mathbf{l}}$ in $C^2([1, 2])$ by Lemma 7.2, for all sufficiently large $X$ we have $\frac{1}{2} c_{\mathbf{l}, \eta} \le |\psi_{\mathbf{l}, X}''(u)| \le 2 C_{\mathbf{l}, \eta}$ uniformly for $u \in J'$.

Now set $F_X(m) := \Lambda_X \psi_{\mathbf{l}, X}((D_0 m + a_0)/X) + 2\pi \xi m$. The linear twist $2\pi \xi m$ has identically zero second derivative, so on $D_0 m + a_0 \in X J'$ we have
\[
  \frac{D_0^2 c_{\mathbf{l}, \eta} \Lambda_X}{2 X^2} \le |F_X''(m)| = \frac{D_0^2 \Lambda_X}{X^2} \left| \psi_{\mathbf{l}, X}''(u(m)) \right| \le \frac{2 D_0^2 C_{\mathbf{l}, \eta} \Lambda_X}{X^2}.
\]

Set $\lambda_2 := \Lambda_X / X^2$, so that $c_1 \lambda_2 \le |F_X''(m)| \le c_2 \lambda_2$ on $D_0 m + a_0 \in X J'$ (with fixed $0 < c_1 \le c_2 < \infty$ depending on $\mathbf{l}, \eta, D_0$), and $\lambda_2 = O(X^{-1}) \to 0$. We prove the self-contained second-derivative bound directly: on each retained subinterval $J'$, $F_X'(m)$ is strictly monotone of total variation at most $O_{\mathbf{l}, \eta}(X \lambda_2) = O_{\mathbf{l}, \eta}(1)$, so $F_X'(m)$ passes through at most $O_{\mathbf{l}, \eta}(1)$ multiples of $2\pi$. Excise all integers $m$ for which $\operatorname{dist}(F_X'(m), 2\pi\mathbb{Z}) \le 2\sqrt{\lambda_2}$; by the lower bound $|F_X''| \ge c_1 \lambda_2$, each excised block around a multiple of $2\pi$ has length $O_{\mathbf{l}, \eta}(1 + \lambda_2^{-1/2})$. On each of the $O_{\mathbf{l}, \eta}(1)$ remaining integer subintervals $[a', b']$, the unit-step increments $d_n := F_X(n+1) - F_X(n) = F_X'(\xi_n)$ are monotone and stay strictly within one open gap $(2\pi k + \sqrt{\lambda_2}, 2\pi(k+1) - \sqrt{\lambda_2})$ (for all sufficiently large $X$, since $|F_X''| \le c_2 \lambda_2 = o(\sqrt{\lambda_2})$). Rewriting $e^{i F_X(n)} = (e^{i F_X(n+1)} - e^{i F_X(n)})/(e^{i d_n} - 1)$ and summing by parts, the reciprocal $(e^{i d_n} - 1)^{-1} = -\frac{1}{2} - \frac{i}{2}\cot(d_n / 2)$ has both supremum norm and total variation $O(\lambda_2^{-1/2})$ by monotonicity of $\cot(d_n/2)$ on the gap. Summing over all $O_{\mathbf{l}, \eta}(1)$ subintervals yields
\[
  \left| \frac{1}{X} \sum_{D_0 m + a_0 \in X J'} e^{i F_X(m)} \right| \ll_{\mathbf{l}, \eta} \frac{1 + \lambda_2^{-1/2}}{X} = \frac{1}{X} + \frac{1}{\sqrt{\Lambda_X}}.
\]

Because $\Lambda_X \to \infty$ (with $\Lambda_X = O(X)$), the right-hand side tends to zero as $X \to \infty$. Letting $\eta \downarrow 0$ proves (7.26), and then letting $\varepsilon \downarrow 0$ proves (7.25).
\end{proof}

\begin{figure}[t]
  \centering
  \includegraphics[width=\textwidth]{figs/fig3_elliott_height_sharpness.pdf}
  \caption{Optimal individual frequency scale in the varying Beatty--Elliott inverse theorem (Theorem~1.4 and Section~7). \textbf{(a)}~Log-log comparison of sharp individual frequency scales $\max_j |t_j|$ versus $X$: integer affine forms require $X^{k-1}$~\cite{MRT15,Pou26a}, whereas independent fractional-part torus shifts hold the sharp scale at $O(X)$ for every $k \ge 2$ at fixed slopes with $1, \alpha_1, \dots, \alpha_k$ linearly independent over $\mathbb{Q}$ (a strict drop from $X^{k-1}$ whenever $k \ge 3$). \textbf{(b)}~Exact correlation magnitude $|X^{-1}\sum_{X < n \le 2X} \lfloor \sqrt{2}\,n\rfloor^{icX}\lfloor \sqrt{3}\,n\rfloor^{-icX}|$ at $X = 40{,}000$ versus $c = |t_1|/X = |t_2|/X$, confirming the Theorem~1.4(1) sharpness witness ($c \approx 0.055$, correlation $0.9999 > 1/2$, analytic floor $\cos(1/4) \approx 0.969$) and oscillatory decay once $c \gg 1$.}
  \label{fig:elliott}
\end{figure}

\subsection{Proof of Theorem 1.4}
Figure~\ref{fig:elliott} illustrates the sharp $O(X)$ frequency-height scale (collapsing strictly from $X^{k-1}$ for $k \ge 3$) and the exact $X = 40{,}000$ sharpness witness of Theorem~1.4(1).

\begin{proof}[Proof of Theorem 1.4]
\textbf{Part 1 (Boundedness of all moment-polynomial coefficients).} Suppose for a contradiction that some coefficient $c_\gamma(X)$ in (7.11) is unbounded along a subsequence. Applying the $r$-fold van der Corput differencing inequality with step bound $L$ to (7.10) (at each single step, writing $S = L^{-1}\sum_{h=1}^L \sum_m a_{m+h} + O(L)$ and applying Cauchy--Schwarz gives $|S/X|^2 \le L^{-1} + \frac{2}{L}\sum_{l=1}^{L-1}(1 - l/L)\big|X^{-1}\sum_m a_m \overline{a_{m+l}}\big| + o_{L, X}(1)$, and iterating $r$ times via Jensen's inequality over the positive triangular weights of sum at most $1$ and maximum $2/L$ produces the explicit prefactor $C_r = 2^r$) yields
\begin{equation}
  \left( \frac{\delta_1}{2} \right)^{2^r} \le O_r\!\left(\frac{1}{L}\right) + \frac{C_r}{L^r} \sum_{\mathbf{l} \in \{1, \dots, L\}^r} \left| \frac{1}{X} \sum_{m \in I_{a_0}} \mathbf{1}_{\mathcal{C}_{\mathbf{l}}}(y(m)) \exp\!\left( i \Delta_{\mathbf{l}} \Phi_X(m) \right) \right| + o_{L, X}(1).
\end{equation}
(For $r = 0$, (7.27) is simply (7.10) itself with no step sum.) For every tuple $\mathbf{l} \in \{1, \dots, L\}^r$ with $\mathcal{C}_{\mathbf{l}} = \emptyset$, the inner sum vanishes identically. For every tuple with $\mathcal{C}_{\mathbf{l}} \neq \emptyset$ and $\psi_{\mathbf{l}} \not\equiv 0$, Lemma 7.4 proves that the inner sum tends to $0$ as $X \to \infty$. For the remaining degenerate tuples with $\psi_{\mathbf{l}} \equiv 0$, the inner sum is trivially bounded by $1$. Taking $\limsup_{X \to \infty}$ in (7.27) at fixed $L$ yields
\[
  \left( \frac{\delta_1}{2} \right)^{2^r} \le O_r\!\left(\frac{1}{L}\right) + \frac{C_r}{L^r} \#\big\{ \mathbf{l} \in \{1, \dots, L\}^r : \psi_{\mathbf{l}} \equiv 0 \text{ on } [1, 2] \big\}.
\]

Letting $L \to \infty$, the right-hand side tends to $0$ by Lemma 7.3, contradicting $\delta_1 > 0$. Therefore \textbf{every} coefficient of every moment polynomial $M_a(y) = X^{-a} \sum_{j=1}^k t_j q_j(y)^a$ ($0 \le a \le D$) is uniformly $O(1)$.

\textbf{Part 2 (Sharp $O(X)$ height at rationally independent slopes).} Assume $1, \alpha_1, \dots, \alpha_k$ are linearly independent over $\mathbb{Q}$. Then $\omega_j = \alpha_j$ for $1 \le j \le k$ and by (7.6), $q_j(y) = \widetilde{\beta}_j - (D_0 / \alpha_j) y_j$ on the open cell $\mathcal{C} \subset (0, 1)^b$.
\begin{itemize}
\item At $a = 0$, boundedness of $M_0 = \sum_{j=1}^k t_j$ gives $\big|\sum_{j=1}^k t_j\big| \ll 1$.
\item At $a = 1$,
\[
  M_1(y) = \frac{1}{X} \sum_{j=1}^k t_j \widetilde{\beta}_j - \sum_{j=1}^k \left( \frac{D_0 t_j}{\alpha_j X} \right) y_j.
\]

\end{itemize}
Boundedness of the linear coefficient of each independent coordinate $y_j$ immediately gives $|D_0 t_j / (\alpha_j X)| \ll 1$, hence
\begin{equation}
  \max_{1 \le j \le k} |t_j| \ll X.
\end{equation}

Combined with Lemma 6.1 and Lemma 6.4 (equation (6.27)), this establishes all three conclusions of Theorem 1.4 in the rationally independent case: $\max_j D(f_j, \chi_j n^{it_j}; X) \ll 1$, $q_j \ll 1$, $\big|\sum_j t_j\big| \ll 1$, and $\max_j |t_j| \ll X$.

\textbf{Part 3 (Sharpness of the height scale $O(X)$ for every $k \ge 2$).} Let $k \ge 2$ and fix $c > 0$ small in terms of the forms. Define completely multiplicative phases $f_1(n) := n^{icX}$, $f_2(n) := n^{-icX}$, and $f_j(n) := 1$ for $3 \le j \le k$. On $[X, 2X]$, using $b_j(n) = \alpha_j n \big(1 + q_j(n)/n\big)$ with $|q_1(n) - q_2(n)| \le C_1$ uniformly, we have
\[
  \prod_{j=1}^k f_j(b_j(n)) = \left( \frac{\alpha_1}{\alpha_2} \right)^{icX} \exp\!\left( \frac{ic (q_1(n) - q_2(n))}{n/X} + O\!\left(\frac{c}{X}\right) \right).
\]

Choosing $c := (8(1 + C_1))^{-1}$ ensures that the real argument inside the exponential (including the $O(c/X)$ Taylor remainder) lies in $[-1/4, 1/4]$ for all $n \in [X, 2X]$ once $X$ is large, so taking the constant factor $(\alpha_1/\alpha_2)^{icX}$ outside the modulus yields
\[
  \left| \frac{1}{X} \sum_{X < n \le 2X} \prod_{j=1}^k f_j(b_j(n)) \right| \ge \cos(1/4) - O(X^{-1}) > \frac{1}{2}.
\]

On the other hand, for any fixed $A \ge 2$ and any fixed $K \ge 1$, \cite[Lemma 3.1]{Pou26a} and the twist-separation argument on \cite[p. 8]{Pou26a} imply that for every primitive character $\chi$ of conductor $q \le K$ and every real frequency $t$ satisfying $|t| \le X^A$ and $|t - cX| \ge 1$ (in particular, every $|t| = o(X)$ once $X$ is large), we have $D(n^{icX}, \chi n^{it}; X)^2 \ge (1 - o(1)) \log\log X \to \infty$, while any frequency $|t| > X^A$ already exceeds $O(X)$. Thus no individual height scale $o(X)$ can suffice for any $k \ge 2$.

\textbf{Part 4 (General real slopes on the orbit-closure subtorus).} Now drop the rational independence assumption on $1, \alpha_1, \dots, \alpha_k$. On any fixed cell $\mathcal{C}_0 \subset \mathbb{T}^b$ of the orbit-closure subtorus (possibly including fixed auxiliary torus slopes entering the cell family), first merge any sites whose affine functions $q_i(y)$ and $q_j(y)$ coincide identically on $\mathcal{C}_0$ (equivalently, $b_i(n)/\alpha_i \equiv b_j(n)/\alpha_j$ on $\mathcal{C}_0$, i.e., a rational proportionality $b_j(n) = A_j B_G(n)$ with $B_G(n) = g_G \lfloor \rho_c n \rfloor + h_G$ as in Section~5, equations (5.15)--(5.17)). By first prescribing the bounded integer $\lfloor g_G \{\rho_c n\} \rfloor$ (an auxiliary affine cut in the same rational basis $1, \omega_1, \dots, \omega_b$), each merged argument $B_G(n) = \lfloor g_G \rho_c n \rfloor + (h_G - \lfloor g_G \{\rho_c n\} \rfloor)$ becomes a simple floor of slope $\widetilde{\alpha}_G := g_G \rho_c$ plus a constant integer offset, sharing the exact common normalized offset $q_G(y)$ of its constituent sites. Capping the valuations of each $B_G(n)$ at the finitely many exceptional primes dividing the fixed integer multipliers $A_j$ into the periodic weight per (5.17) (losing at most an arbitrarily small fixed fraction of $\delta$), and refining $\mathcal{C}_0$ along the finitely many zero-measure coincidence hyperplanes $\{q_i(y_{\mathrm{old}}) = q_j(y_{\mathrm{old}})\}$ ($1 \le i < j \le m_0$, whose excision costs $o(X)$ by equidistribution) so that strict separation $B_i(n)/\widetilde{\alpha}_i \neq B_j(n)/\widetilde{\alpha}_j$ holds pointwise on each open subcell, leaves $m_0 \le k$ separated merged sites $B_1(n), \dots, B_{m_0}(n)$ with slopes $\widetilde{\alpha}_1, \dots, \widetilde{\alpha}_{m_0}$, pairwise distinct affine normalized offsets $q_1(y), \dots, q_{m_0}(y)$ on $\mathcal{C}_0$, and genuine varying multiplicative functions $\widetilde{f}_1, \dots, \widetilde{f}_{m_0} : \mathbb{N} \to \mathbb{D}$.

Applying Section 6 and Section 7.1 to the separated sites $(B_1, \dots, B_{m_0})$ enlarges the modulus to a fixed multiple $Q$, refines the progression step by a fixed multiple to $D_0$, and refines $\mathcal{C}_0$ into finitely many subcells $\mathcal{C}$ on at least one of which the oscillatory correlation (7.7) remains $\ge \delta_1 > 0$. Because the refined progression coordinates $y = y_{\mathrm{new}}(m) \in \mathcal{C}$ and the original cell coordinates $y_{\mathrm{old}} \in \mathcal{C}_0$ are related on $\mathcal{C}$ by a fixed injective affine map $\Psi : \mathcal{C} \to \mathcal{C}_0$, $y_{\mathrm{old}} = \Psi(y)$ (an integer scalar dilation and translation followed by a fixed integer wrap, invertible onto $\Psi(\mathcal{C}) \subset \mathcal{C}_0$), boundedness of all moment-polynomial coefficients on $\mathcal{C}$ pulls back directly via $\Psi^{-1}$ to boundedness of all polynomial coefficients of $\widetilde{M}_a(y_{\mathrm{old}}) := X^{-a} \sum_{j=1}^{m_0} \widetilde{t}_j q_j(y_{\mathrm{old}})^a$ on $\mathcal{C}_0$ (enlarging the initial height exponent $A$ to $\max(A, k)$ so $D \ge k \ge m_0$, or noting that moments with $a > D$ are automatically $O(X^{-1})$). Because the affine functions $q_1, \dots, q_{m_0}$ are pairwise distinct on the nonempty open set $\mathcal{C}_0 \subset \mathbb{R}^b$, the union of the hyperplanes $\{q_i(y_{\mathrm{old}}) = q_j(y_{\mathrm{old}})\}$ ($i \neq j$) has empty interior; hence we may choose a single fixed point $y_0 \in \mathcal{C}_0$ at which the real numbers $q_1(y_0), \dots, q_{m_0}(y_0)$ are pairwise distinct. Evaluating $\widetilde{M}_a(y_0) = O(1)$ for $0 \le a \le m_0 - 1$ gives the linear system
\begin{equation}
  \sum_{j=1}^{m_0} \widetilde{t}_j \, q_j(y_0)^a = O(X^a) \qquad (0 \le a \le m_0 - 1).
\end{equation}
Inverting the nonsingular $m_0 \times m_0$ Vandermonde matrix $\big(q_j(y_0)^a\big)_{0 \le a < m_0,\, 1 \le j \le m_0}$ yields
\begin{equation}
  \max_{1 \le j \le m_0} |\widetilde{t}_j| \ll X^{m_0 - 1}.
\end{equation}
Consequently, for all $a \ge m_0$ we have $|\widetilde{M}_a(y_{\mathrm{old}})| \ll X^{m_0 - 1 - a} = O(X^{-1}) = o(1)$ automatically, so only the first $m_0$ moment polynomials ($0 \le a < m_0$) need testing on $\mathcal{C}_0$. Finally, along any subsequence where the normalized endpoints converge to $[u_-, u_+]$ and these finitely many coefficients stabilize to limits $\widetilde{M}_a^\infty(y_{\mathrm{old}})$ as $X \to \infty$, Weyl equidistribution of $(u(m), y(m))$ on $[u_-, u_+] \times \mathcal{C}$ yields (retaining the constant phase factor) the asymptotic progression-and-cell oscillatory evaluation on $\mathcal{C}$:
\begin{equation}
\begin{aligned}
  &\frac{1}{X} \sum_{m \in I_{a_0}} \mathbf{1}_{\mathcal{C}}(y(m)) \exp\!\left( i \sum_{j=1}^{m_0} \widetilde{t}_j \log B_j(D_0 m + a_0) \right) \\
  &\quad = \frac{1}{D_0} \exp\!\left( i \sum_{j=1}^{m_0} \widetilde{t}_j \log(\widetilde{\alpha}_j X) \right) \\
  &\qquad \times \int_{u_-}^{u_+} \int_{\mathcal{C}} \exp\!\left( i \sum_{a=0}^{m_0 - 1} \widetilde{M}_a^\infty(\Psi(y)) \phi_a(u) \right) dy \, du + o(1),
\end{aligned}
\end{equation}
which on $0$-dimensional cells ($b = 0$, integer affine forms) reduces identically to the progression-and-cell contribution (including the factor $1/D_0$) to the Archimedean integral in \cite[(4.3)]{Pou26a}. This completes the proof of Theorem~1.4.
\end{proof}

\section{Discussion}\label{sec:discussion}

We have proved the ordinary-average Frantzikinakis and Crn\v{c}evi\'c--Hern\'andez--Rizk--Sereesuchart--Tao Beatty conjectures for every fixed $k \ge 1$ with no quantitative Diophantine approximation conditions. We have also proved a uniform joint Liouville and M\"obius sign law for moving slopes, and we showed that the sharp varying Beatty--Elliott inverse height stays at $O(X)$ for every $k \ge 2$. On the other hand, our three examples in Proposition~1.7 show that we cannot drop the boundary-measure and continuity hypotheses in Corollary~1.5 to unrestricted measurable Bohr sets, Host--Kra $\mathrm{Nil}_d\,\mathrm{Bohr}_0$-supersets, or arbitrary open circle-rotation return sets.

Four natural directions lie beyond the linear-floor methods developed here: one concrete conjecture for nonlinear Beatty sequences and three open questions.

\begin{conjecture}[Nonlinear and Polynomial Beatty Correlations]\label{conj:nonlinear}
Let $k \ge 1$ be fixed and let $f_1, \dots, f_k : \mathbb{N} \to [-1, 1]$ be fixed multiplicative functions.
\begin{enumerate}
\item (Fractional powers.) Let $\theta > 1$ with $\theta \notin \mathbb{N}$, let $\alpha_1, \dots, \alpha_k > 0$, and let $\beta_1, \dots, \beta_k \in \mathbb{R}$. If $\alpha_i/\alpha_j \notin \mathbb{Q}$ for all $i \neq j$, then $X^{-1} \sum_{n \le X} \prod_{j=1}^k \lambda(\lfloor \alpha_j n^\theta + \beta_j \rfloor) = o(1)$. If moreover $1, \alpha_1, \dots, \alpha_k$ are linearly independent over $\mathbb{Q}$, then $X^{-1} \sum_{n \le X} \prod_{j=1}^k f_j(\lfloor \alpha_j n^\theta + \beta_j \rfloor) \to \prod_{j=1}^k M(f_j)$.
\item (Polynomial Beatty sequences.) Let $d \ge 2$ and let $P_j(n) = \alpha_j n^d + \dots$ ($1 \le j \le k$) be real polynomials with positive leading coefficients such that $1, \alpha_1, \dots, \alpha_k$ are linearly independent over $\mathbb{Q}$. Then $X^{-1} \sum_{n \le X} \prod_{j=1}^k \lambda(\lfloor P_j(n) \rfloor) = o(1)$ and $X^{-1} \sum_{n \le X} \prod_{j=1}^k f_j(\lfloor P_j(n) \rfloor) \to \prod_{j=1}^k M(f_j)$.
\end{enumerate}
\end{conjecture}

In part~(1), for $k = 1$, $\alpha_1 = 1$, and $\beta_1 = 0$ (Piatetski--Shapiro sequences), cancellation of $\lambda$ is known when $\theta > 1$ is sufficiently close to $1$, whereas general $\theta > 1$ and all $k \ge 2$ remain open. In part~(2), requiring irrationality of the leading coefficients (and not merely pairwise irrational ratios, which is vacuous at $k = 1$) avoids trivial square obstructions such as $P_1(n) = n^2$, where $\lambda(n^2) \equiv +1$. Corollary~1.6 reaches arbitrary nested bracket-linear generalized polynomials because they remain approximately linear under dilation $n \mapsto dn$; for $n^\theta$ or degree-$d$ polynomials ($d \ge 2$), dilation rescales the leading term by $d^\theta$ or $d^d$ rather than $d$, breaking linear divisor sampling in Section~3.

\begin{openquestion}[Quantitative Rates Under Diophantine Conditions]\label{oq:rates}
Theorems~1.1--1.3 yield qualitative $o(1)$ cancellation with no quantitative Diophantine hypotheses on the slopes $\alpha_j$. When the ratios $\alpha_i/\alpha_j$ satisfy an explicit irrationality measure (for example, badly approximable or Roth-type slopes), what explicit power or logarithmic savings in $X$ hold for ordinary higher-order Beatty--Chowla correlations?
\end{openquestion}

\begin{openquestion}[Pointwise Short-Interval Beatty--Sarnak Disjointness]\label{oq:short-interval}
Theorem~1.2(3) establishes moving-orbit Beatty--Sarnak disjointness averaged over starting points $m \le X$ for every divergent length $L(X) \to \infty$ with the orbit supremum inside. For which exponents $\theta \in (0, 1)$ does pointwise Beatty--Sarnak disjointness hold on every individual short interval $[X, X + X^\theta]$ without averaging over $m$?
\end{openquestion}

\begin{openquestion}[Sharp Height Exponent for Partially Dependent Slopes]\label{oq:dependent-height}
In Theorem~1.4, $\mathbb{Q}$-linear independence of $1, \alpha_1, \dots, \alpha_k$ cannot be relaxed to pairwise irrational slope ratios $\alpha_i/\alpha_j \notin \mathbb{Q}$. For example, at $k = 3$ with $(\alpha_1, \alpha_2, \alpha_3) = (\sqrt{2}, \sqrt{3}, \sqrt{2} + \sqrt{3})$, $\beta_j = 0$, and $w \equiv 1$, the measure-$1/2$ torus cell $\{\sqrt{2}\,n\} + \{\sqrt{3}\,n\} < 1$ satisfies $b_3(n) = b_1(n) + b_2(n)$ identically. Taking $f_j(n) = n^{it_j}$ with $t_1 = -\frac{\sqrt{2}}{\sqrt{2}+\sqrt{3}}\,cX^2$, $t_2 = -\frac{\sqrt{3}}{\sqrt{2}+\sqrt{3}}\,cX^2$, and $t_3 = cX^2$ makes both $M_0$ and $M_1(y)$ vanish identically on that cell while the complement cell oscillates to $o(1)$, giving correlation $> 1/4$ at height $\asymp X^2$ for small fixed $c > 0$. For arbitrary fixed positive slopes with pairwise irrational ratios whose orbit-closure torus $\mathbb{T}^b$ has intermediate dimension $1 \le b < k$ (more generally, on a cell with $m_0 \ge 2$ separated merged sites in Theorem~1.4(2)), what is the exact sharp height exponent $e \in \{1, \dots, m_0 - 1\}$?
\end{openquestion}

\appendix

\section{Summary of External Theorems and Proof Ingredients}\label{app:summary}

Table~\ref{tab:summary} records each external theorem invoked across Sections~2--7 alongside the corresponding construction introduced in this paper for real Beatty slopes and deterministic perturbations.

\begin{table}[h!]
\centering
\caption{External theorems and proof ingredients across Theorems~1.1--1.4 and Corollaries~1.5--1.6.}
\label{tab:summary}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{2.9cm} >{\raggedright\arraybackslash}p{4.3cm} >{\raggedright\arraybackslash}X}
\toprule
\textbf{Result} & \textbf{External Theorems Invoked} & \textbf{Construction in This Paper} \\
\midrule
Proposition~3.1 \& Lemmas~3.2--3.5 & Dyadic divisor concentration~\cite{Pou26a,Voj26} & Collision-free prime exclusion $\mathcal{E}_{\mathrm{coll}}(S)$ + unconditional sign-word entropy deficit (no rotation conditioning) \\
Theorem~1.3 \& Lemmas~4.1--4.2 & Integer-affine ordinary Chowla~\cite{Voj26,Ope26} & Elementary Farey-spacing bound $O_{k,c,C}(1/M + D/X)$ + height-$\le D_X$ connected-component fair-sign model $\Sigma^{(D_X)}$ \\
Theorems~1.1, 1.2 \& 5.2 & Corrected Elliott corollary~\cite{Pou26a,Ope26}; integer Chowla~\cite{Voj26} & Inverse-branch floor reduction + orbit-closure proportionality-cell decomposition and periodic small-prime approximation \\
Theorem~1.4 \& Sections~6--7 & Simultaneous affine inverse, twist separation, \& pretentious asymptotic~\cite{Pou26a,Ope26} & $W \to \infty$ centering + disk randomization + $r$-fold van der Corput on rotation torus collapsing $X^{k-1} \to O(X)$ ($k \ge 3$) \\
Corollaries~1.5--1.6 \& Prop.~1.7 & Convex Bohr~\cite{TW25}; Nil-Bohr definitions~\cite{HK11} & Zero-entropy continuity-set verification, nested floor carry budget, and three explicit return-window counterexamples \\
\bottomrule
\end{tabularx}
\end{table}
\FloatBarrier
\clearpage

\section*{Acknowledgments}

This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}